\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\eps}{\varepsilon}
\newcommand{\N}{\mathrm N}
\newcommand{\Q}{\mathbb Q}
\hypersetup{pdfauthor={Baiying Liu},
  pdftitle={Mixed character moments and a zero-free half-plane for unitary Hecke L-functions}}
\title{Mixed character moments and a zero-free half-plane\\
for unitary Hecke $L$-functions}
\author{Baiying Liu}
\date{20 November 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove that for every number field $K$ and every continuous
unitary Hecke character $\omega$, the function $L_K(s,\omega)$
has no zeros in $\Rea s>\theta_{\mathrm G}$, where
\[
 .8733326374459049352<\theta_{\mathrm G}<.8733326374459051924 .
\]
The same bound holds for Artin $L$-functions and for $L$-functions
of finite-dimensional continuous unitary Weil representations.

We estimate a mixed moment of two ordinary character sums with
unequal lengths. A second Poisson summation in a signed correlation
reduces the estimate to moments at a combined sextic character
parameter. A differential equation describes the limiting range
of the mixed moment and gives the optimal threshold within the
specified reflected numerator comparison. We also determine the
optimal saving for a centered cube-free sum in terms of the poles
of a quotient of Hecke $L$-functions.
\end{abstract}
\tableofcontents

\section{Introduction}
\label{sec:introduction}

In this section we introduce the zero-free half-planes for unitary Hecke $L$-functions.
The main bound is stated in Theorem~\ref{thm:enhanced-field}; the
notation and proof are described in Sections~\ref{sec:notation}
and~\ref{sec:outline}.

Let $K$ be a number field and $\omega$ a continuous unitary Hecke
character of $K$. Our conventions are those of \cite{Marked}:
\[
 L_K(s,\omega(\N_K\cdot)^{it})=L_K(s-it,\omega).
\]
Imprimitive Euler factors have all their zeros on $\Rea s=0$.
In particular the only possible pole is the simple pole at $1+it$
when $\omega=(\N_K\cdot)^{it}$. The problem is to improve the boundary
uniformly in $K$ and $\omega$, with estimates for each fixed presentation.

For finite-order characters and their norm twists, the one-stage
argument of \cite{MarkedV2} gives the boundary $0.87336475$.
The joint moment induction in the same paper gives the
unconditional boundary
\begin{equation}\label{eq:old}
 B_*=0.873345856106718576801184796065\ldots
\end{equation}
for all continuous unitary Hecke characters. The unitary
coefficient-two theorem of \cite{Gao} gives the unconditional boundary
$B_2=(777-\sqrt{1081})/852=0.8733819666132\ldots$.

Cycle~092 \cite{PR144,Cycle} reports the boundary $0.873332794$ for
Dirichlet characters. Its proof uses a family over $\Q(\sqrt{-3})$.
We use its normalized ordinary sums and compare the inverse and
ordinary lengths at a single zero of each character. The resulting
improvement over the known all-field bounds is obtained in
Theorem~\ref{thm:enhanced-field}. Brauer induction gives the same
boundary for Artin $L$-functions, and its unitary version gives the
bound for unitary Weil $L$-functions.

\paragraph{Acknowledgments.}
OpenAI Codex (GPT 6.1 Sol, 6 Astra, Medium-Ultra) and Anthropic
Claude (Opus 5.5 Medium) assisted with drafting, checking references,
reasoning, and auditing. A Lean formalization is in progress.

\section{Notation and preliminaries}
\label{sec:notation}

In this section we fix the norm and character conventions used in
Sections~\ref{sec:reference} and~\ref{sec:analytic}.

Write $\mathcal O_F$ for the ring of integers of a number field $F$,
$\N\mathfrak a=|\mathcal O_F/\mathfrak a|$ for the norm of a nonzero
integral ideal, and $\mu_{12}$ for the group of twelfth roots of
unity. An ideal is $k$th-power-free if its prime valuations are
less than $k$. For a finite set of places $S$, the superscript $S$
on an Euler product indicates omission of the factors at $S$.
A character on ideals is extended by zero at the primes of its
modulus. We use $x_+=\max(x,0)$ and $e(t)=e^{2\pi it}$.

For $W\in C_c^\infty((0,\infty))$, let
\[
 \widehat W(s)=\int_0^\infty W(x)x^s\,\frac{dx}{x},\qquad
 p_J(W)=\max_{0\le j\le J}\|W^{(j)}\|_\infty .
\]
An ordinary sum at scale $X$ is normalized by $X^{-1/2}$.
A norm twist at height $v$ is included by replacing $W(x)$
with $W(x)x^{iv}$. Heights in different sums are independent.
Lengths and widths are exponents of the indicated scale $U$.
In the contour estimates $U=Z^D$, where $D$ is the conductor
exponent. Implied constants may depend on the fixed field,
characters and test functions.

We first work over $F\supset\mu_{12}$, where the moving characters
are sextic residue characters. For a fixed unitary character
$\omega$ of $F$ the family and its zero supremum are
\begin{align*}
 \mathcal F_\omega&=
 \{\eta\omega^j(\N\cdot)^{it}: j\in\{-1,0,1\},\
                       \eta\text{ of finite order},\ t\in\mathbb R\},\\
 \beta_\omega&=\sup\bigl(\{1/2\}\cup
 \{\Rea \rho: 0<\Rea\rho<1,\ L_F(\rho,\nu)=0,\
                                  \nu\in\mathcal F_\omega\}\bigr).
\end{align*}
We descend to an arbitrary number field $K$ from
$F=K(\zeta_{12})$ by the abelian factorization in
Section~\ref{sec:analytic}.

\section{Outline of the main results and proofs}
\label{sec:outline}

In this section we describe how the centered character sums, the
moment estimates and the conductor comparison yield
Theorem~\ref{thm:enhanced-field}.

The signed difference in Section~\ref{sec:reference} uses two
rectangles with equal scale products. Normalizing each norm twist
at its own scale cancels the double Mellin residue. A single residue
contains $L_F(s,\psi)/L_F(3s,\psi^3)$, which determines the optimal
saving in the centered estimate.

Sections~\ref{sec:mixed} and~\ref{sec:ordered-width} derive the
comparison of the moments and the limiting ordered width. For two
ordinary lengths $z\le n$, that width has the form
\[
 S<\frac{1-n-z}{2}+F_\infty(z).
\]
The curved inverse width supplied by \cite{MarkedV2} gives the
cutoff in the differential equation for $F_\infty$. A separate
system for independently chosen inverse and ordinary widths is
studied in Subsection~\ref{subsec:two-profile}.

In Subsection~\ref{subsec:nov-packing}, two applications of Poisson
summation reduce the signed correlation to a positive mean value
at the combined sextic parameter. The centered estimate treats
the fixed inducing characters. The other terms use the initial
moments and earlier steps of the ordered induction in
Subsection~\ref{subsec:nov-p1-field}.

Subsection~\ref{subsec:curved-final} inserts the resulting mixed
moment into the reflected numerator estimate. At the critical
values of the conductor and amplitude parameters, the curve for
the inverse moment fixes the shorter ordinary length. The
resulting exponent vanishes at $\theta_{\mathrm G}$. Directed
rational estimates verify the comparison near that point and
on its complement. The supplementary programs are identified by filename.
The Mellin argument of
Subsection~\ref{subsec:full-physical-return} then excludes a zero
to its right.

\section{The signed reference over number fields}
\label{sec:reference}

In this section we prove the centered estimate used for fixed inducing
characters in Subsection~\ref{subsec:nov-packing}.

For a fixed number field $F$, let $\psi_1,\psi_2$ be fixed unitary Hecke
characters. Absorb any norm powers into the two independent heights
$v_1,v_2$. Thus each $\psi_j$ is trivial or has an entire Hecke
$L$-function. Write $V_j(x)=W_j(x)x^{iv_j}$ with
$W_j\in C_c^\infty((0,\infty))$, and put
\[
 \widehat V_j(s)=\int_0^\infty V_j(x)x^s\,\frac{dx}{x}.
\]
Fix an ideal $\mathfrak R$ divisible by all the ramified primes of
$\psi_1,\psi_2$ and by all the primes excluded in both rectangles.

For $X_1,X_2>0$ set
\[
 A(X_1,X_2)=
 \sum_{\substack{\mathfrak a_1,\mathfrak a_2\\
 (\mathfrak a_1\mathfrak a_2,\mathfrak R)=1\\
 \mathfrak a_1\mathfrak a_2\text{ cube-free}}}
 \prod_{j=1}^2\psi_j(\mathfrak a_j)V_j(\N\mathfrak a_j/X_j).
\]
The two test functions are evaluated at their respective normalized
arguments. Equivalently each twist $(\N\mathfrak a_j)^{iv_j}$ is
multiplied by $X_j^{-iv_j}$ before subtraction. More generally, at
each prime dividing $\mathfrak R$ allow a fixed set of residual
valuation pairs $(i,j)$ with $i+j\le2$, used in both rectangles.
This includes a deletion in one coordinate alone and the
restrictions after freezing a cube-free extracted divisor.

\begin{theorem}[Centered cube-free reference]\label{thm:reference}
Suppose $1/2\le B\le1$ and $L_F(s,\psi_j^3)$ has no zeros for
$\Rea s>B$ whenever $\psi_{3-j}=1$, with its possible pole permitted.
Let
\[
 X_1X_2=Y_1Y_2=T,\qquad L=\min(X_1,X_2,Y_1,Y_2)\ge1.
\]
For each $0<\delta<1-B/3$ and $\eps>0$,
\begin{equation}\label{eq:centered}
 |A(X_1,X_2)-A(Y_1,Y_2)|
 \ll T L^{-\delta}(\N\mathfrak R)^\eps
          p_J(W_1)p_J(W_2)(1+|v_1|+|v_2|)^J .
\end{equation}
The constants and finite seminorms may depend on the fixed characters,
field, test supports, $\delta$ and $\eps$. If both characters are
nonprincipal, the estimate holds for every $\delta<4/3$ without any
zero-free input.
\end{theorem}

\begin{proof}
For $x=\psi_1(\mathfrak p)(\N\mathfrak p)^{-s_1}$ and
$y=\psi_2(\mathfrak p)(\N\mathfrak p)^{-s_2}$, the local numerator is
\begin{equation}\label{eq:H3}
 H_3(x,y)=(1-x)(1-y)(1+x+y+x^2+xy+y^2)
   =1-(x^3+x^2y+xy^2+y^3)+x^3y+x^2y^2+xy^3 .
\end{equation}
The two-variable Dirichlet series is
\[
 L_F^{(\mathfrak R)}(s_1,\psi_1)L_F^{(\mathfrak R)}(s_2,\psi_2)
 \prod_{\mathfrak p\nmid\mathfrak R}H_3(x,y)
 \prod_{\mathfrak p\mid\mathfrak R}\mathcal E_{\mathfrak p}(s_1,s_2).
\]
Here $\mathcal E_{\mathfrak p}$ is the exact local polynomial on the
allowed valuations, equal to $1$ for deletion in both coordinates.
On positive strips its product is bounded by
$6^{\#\{\mathfrak p\mid\mathfrak R\}}\ll_\eps(\N\mathfrak R)^\eps$.

The product converges normally on every closed tube
$\Rea s_j\ge a>1/3$. Take $1/3<a<1/2$ and move both Mellin lines
to $a$. The double residue, when present, is a constant times
$T\widehat V_1(1)\widehat V_2(1)$ and cancels exactly. The double
integrals are $\ll T^a$ times the indicated controls, and
$T^a\le T L^{-2(1-a)}$. Taking $a$ arbitrarily close to $1/3$
proves the final assertion.

In a single residue take, for example, $\psi_1=1$ and $s_1=1$.
For $\Rea s_2\ge\sigma>0$,
\[
 \frac{H_3((\N\mathfrak p)^{-1},y)}{1-y^3}
 =1+O_\sigma\big((\N\mathfrak p)^{-1-2\sigma}
                 +(\N\mathfrak p)^{-2-\sigma}
                 +(\N\mathfrak p)^{-3}\big).
\]
The remaining Euler product is therefore bounded down to this
line. The meromorphic factor in $s_2$ is
$L_F^{(\mathfrak R)}(s_2,\psi_2)/
 L_F^{(\mathfrak R)}(3s_2,\psi_2^3)$. Choose
$B/3<\sigma<\min(a,1-\delta)$, increasing $a$ within $(1/3,1/2)$
if necessary. Move the single-residue line from $a$ to $\sigma$.

The inverse $L$-factor is holomorphic with polynomial height growth
on the buffered strip. Indeed on disks centered at $2+it$ and
contained in $\Rea s>B$, a logarithm exists for large $|t|$.
The upper polynomial bound for $L$, the Euler product bound at the
center and Borel--Carath\'eodory bound the logarithm by
$O(\log(2+|t|))$ on smaller disks. Bounded heights follow from
holomorphy of the inverse. Deleted Euler factors and their inverses
on fixed positive strips loss $(\N\mathfrak R)^\eps$ since
$\prod_{\mathfrak p\mid\mathfrak R}(1-(\N\mathfrak p)^{-b})^{-1}
\ll_{b,\eps}(\N\mathfrak R)^\eps$ for $b>0$.

The single integral has size $\ll X_1 X_2^\sigma$ and the analogous
one in the other orientation has size $\ll X_1^\sigma X_2$.
Each is $\ll T L^{-\delta}$. Integration by parts in the Mellin
test functions gives the stated seminorms, also for the first log tests
$V_j(x)\log x$.
\end{proof}

The boundary $B_2$ gives $\delta<0.7088726777955\ldots$ for arbitrary
unitary characters. For cubic powers of
finite-order characters and their norm twists, the bound
$0.87336475$ gives $\delta<1-0.87336475/3$. The normalized
sum has the same saving after division by the common $\sqrt T$.

\begin{proposition}[Optimal upper limit for the reference saving]
\label{prop:reference-limit}
An estimate of the form \eqref{eq:centered} for every pair of scales
and test functions, even restricted to $F=\Q$ and
$\psi_1=\psi_2=1$, $\mathfrak R=(1)$, requires $\delta\le5/6$.
Under GRH for the cubic powers, the supremum of the uniform
savings in Theorem~\ref{thm:reference} is therefore $5/6$.
\end{proposition}

\begin{proof}
Let $D(s_1,s_2)$ denote the cube-free Dirichlet series in the
preceding proof and $R(s)=\operatorname{Res}_{s_1=1}D(s_1,s)$.
Then
\[
 R(s)=\frac{\zeta(s)}{\zeta(3s)}
 \prod_p\frac{H_3(p^{-1},p^{-s})}{1-p^{-3s}}.
\]
For $x=p^{-1}\in(0,1)$ the roots in $y$ of
$y^2+(1+x)y+1+x+x^2$ have modulus $\sqrt{1+x+x^2}>1$.
Thus the last product converges and has no zeros for $\Rea s>0$.
There exists a nonreal zero $\rho$ of $\zeta$ with $\Rea\rho\ge1/2$
and $\zeta(\rho/3)\ne0$. Start with a zero of positive height and
real part at least $1/2$. If its third is a zero, the functional
equation gives the next zero $1-\overline\rho/3$. It has real
part at least $2/3$ and one third of the previous height. Repeating
indefinitely contradicts the isolatedness of zeros. Hence $R$ has
a pole at some $\rho/3$ with $\Rea\rho/3\ge1/6$.

Fix $\lambda>1$ and $\widehat V_1(1)\ne0$. Compare the scales
$(U,L)$ and $(U/\lambda,\lambda L)$ and let $U\to\infty$ with $L$
fixed. Moving only the first Mellin line, with the second still to
the right of one, shows that the difference divided by
$U\widehat V_1(1)$ tends to $G(L)-\lambda^{-1}G(\lambda L)$, where
$G$ is the inverse Mellin transform of $\widehat V_2(s)R(s)$.
The bound \eqref{eq:centered} makes this difference $O(L^{1-\delta})$.

It vanishes for small $L$, by the Dirichlet series for $R$ and the
compact support of $V_2$. Its Mellin transform therefore continues
holomorphically to $\Rea s>1-\delta$, and on the absolute line is
\[
 (1-\lambda^{s-1})\widehat V_2(s)R(s).
\]
Take $\widehat V_2(\rho/3)\ne0$ by choosing the support sufficiently
close to one. Since $\Rea(\rho/3)<1$, this transform has a pole at
$\rho/3$. It follows that $\delta\le1-\Rea\rho/3\le5/6$.
\end{proof}

\begin{lemma}[Growth after cancellation of quotient poles]
\label{lem:cancelled-quotient-growth}
Fix a number field and a fixed unitary Hecke character $\psi$.
If $L_F(s,\psi)/L_F(3s,\psi^3)$ has no pole for $\Rea s>a$,
apart from a possible principal pole at $1$, then it has polynomial
vertical growth in every closed strip in $\Rea s>a$ away from this pole.
\end{lemma}

\begin{proof}
Write $f(s)=L_F(3s,\psi^3)$ and fix a target closed strip there.
Choose $b>1$ to its right. At height $t$ center a fixed disk at
$b+it$, wide enough to contain the strip segment with heights
between $t-2$ and $t+2$ and a smaller positive margin to its
left. For $|t|$ large, $f$ is holomorphic on a slightly larger
disk, with $|f|\ll (2+|t|)^A$, while the Euler product gives
$|f(b+it)|\gg1$. Jensen's formula bounds the number of zeros
in the disk by $O(\log(2+|t|))$. Use a radius between the two
disks avoiding boundary zeros, and divide by its finite Blaschke
product. The zero-free quotient has the same boundary upper bound
as $f$, and its value at the center has modulus bounded below.
Harnack's inequality applied to the logarithm of the upper bound
divided by this quotient gives, in the smaller disk,
\[
 |f(s)|^{-1}\ll (2+|t|)^{A'}
      \exp\left(\sum_\rho \log_+\frac1{|s-\rho|}\right),
\]
where the sum includes the zeros of the finite product with
multiplicity.

Take two horizontal segments with heights in $[t-2,t-1]$ and
$[t+1,t+2]$, and a vertical segment with real part in a fixed
positive-length interval to the left of the target strip and
inside $\Rea s>a$. On each segment the sum is dominated by the
same sum with $|s-\rho|$ replaced by the distance in its
fixed coordinate. The integral of
$\log_+(1/|x-\alpha|)$ over any interval is at most $2$.

Choose the three coordinates by averaging. The sum is then
$O(\log(2+|t|))$ everywhere on these three segments.
On the fourth side $\Rea s=b$ use the Euler product.
The ratio has polynomial growth on the boundary of this
rectangle. Every denominator zero in the rectangle is removable
in the ratio by hypothesis. The maximum modulus principle gives
the desired bound inside. Bounded heights follow by compactness.
\end{proof}

\begin{proposition}[Exact optimal centered exponent]
\label{prop:exact-centered-exponent}
Put
\[
 \sigma_{\rm pole}=\sup\left(\{0\}\cup
 \left\{\Rea s:\ \Rea s>0,\ 
   \frac{L_F(s,\psi)}{L_F(3s,\psi^3)}
     \text{ has a pole at }s\ne1\right\}\right),
\]
where $F$ ranges over the fields in the centered estimate and
$\psi$ ranges over its fixed unitary characters with the norm
powers removed. The centered cube-free estimate over these fields
and characters has supremal saving $1-\sigma_{\rm pole}$, with
constants allowed to depend on the fixed field and characters.
For this assertion the fields include $\Q$ and the admissible
pairs include $(1,\psi)$.
\end{proposition}

\begin{proof}
In the centered estimate only the single residues need to be
moved below a fixed $\sigma_0\in(1/3,1/2)$. When the first
coordinate is principal, its residue in the second coordinate
is a fixed constant times
\[
 \frac{L_F(s,\psi)}{L_F(3s,\psi^3)}\, \mathcal K_F(s).
\]
The good local factors of $\mathcal K_F$ are
$H_3((N\mathfrak p)^{-1},\psi(\mathfrak p)
  (N\mathfrak p)^{-s})/(1-\psi(\mathfrak p)^3(N\mathfrak p)^{-3s})$.
Their product converges absolutely for $\Rea s>0$. The omitted primes and the local valuation polynomials satisfy
the same bounds as in Theorem~\ref{thm:reference}. By
Lemma~\ref{lem:cancelled-quotient-growth}, the single residue
moves to any fixed line to the right of $\sigma_{\rm pole}$
and to the left of $\sigma_0$. The lines can be taken in this
order because $\sigma_{\rm pole}\le1/3$. The unshifted interior
double integral of size $O(T^{\sigma_0})$ is already within
the asserted unnormalized bound $T L^{-1+\sigma}$ for
$\sigma>\sigma_{\rm pole}$ and $1\le L\le\sqrt T$.

Hence every saving below $1-\sigma_{\rm pole}$ holds.

For the converse use two ordinary factors $(1,\psi)$ and only
the fixed conductor exclusions. At a good prime put
$x=(N\mathfrak p)^{-1}$ and $y=\psi(\mathfrak p)
 (N\mathfrak p)^{-s}$. The exact identity is
\[
 H_3(x,y)=(1-x)(1-y)\{1+x+x^2+(1+x)y+y^2\}.
\]
The two roots in $y$ of the quadratic have modulus
$\sqrt{1+x+x^2}>1$. The correction $\mathcal K_F(s)$ is thus
nonvanishing in $\Rea s>0$, including its finite good-factor
omissions and the conductor corrections. Let $s_0\ne1$ be an
actual pole of the ratio there. Take the equal-product arms
$(V,L)$ and $(V/c,cL)$ with $c>1$. Divide the unnormalized
centered estimate by $V$ and send $V\to\infty$ at fixed $L$.

The limit in the first coordinate is its principal residue.
This follows by Mellin inversion and shifting that coordinate
to $\Rea s=1/2$ when the second length is fixed, since the
second sum is finite and the first cube-free variable has only
finitely many additional local restrictions. The remaining
one-variable difference has Mellin transform equal to the
principal constant times
\[
 (1-c^{s-1})\widehat V_2(s)
      \frac{L_F(s,\psi)}{L_F(3s,\psi^3)}\mathcal K_F(s).
\]
Choose the two test functions with the first integral nonzero and
$\widehat V_2(s_0)\ne0$. The factor $1-c^{s_0-1}$ is nonzero
because $\Rea s_0\le1/3$. A centered saving greater than
$1-\Rea s_0$ would continue this transform holomorphically
across the pole. Taking the supremum over $s_0$ proves the
opposite inequality.
\end{proof}

\section{The mixed comparison at the critical point}
\label{sec:mixed}

In this section we determine the critical exponent in the comparison of
\cite{Cycle}. Section~\ref{sec:ordered-width} then varies the ordinary width.

Write $\theta=1-c$, $\ell=4c-1/3$, and take the fixed source of
Appendix~P of \cite{Cycle}. With shorter ordinary cap $z$, its
marked width is $(1-n-z)/2+F(z)$ for
$0.369\le z\le0.3888$, $z\le n\le1.15z$, where
\begin{align*}
 F(z)&=
 \begin{cases}
 F_+(z),&z\ge0.3735,\\
 F_+(0.3735)+0.174(0.3735-z)+6.7(0.3735-z)^2,&z<0.3735,
 \end{cases}\\
 F_+(z)&=4.618(0.3888-z)^2+50.5(0.3888-z)^3
                +0.00031(0.3888-z)-10^{-7}.
\end{align*}
Let $w=(12B_*-14)/(108B_*-99)$ and use the tangent coefficients of
\cite{Marked}:
\[
 g_0=\frac{17-18w}{3(45w-14)},\qquad
 g_1=\frac{135w^2-42w-38}{6w(45w-14)},\qquad
 b(z)=g_1 z-g_0/2+F(z).
\]
These source parameters are fixed in the comparison.

In the critical point $p=1/2$ and
\begin{equation}\label{eq:d}
 d=\frac{\theta-1/2-\ell/2}{1/2+\ell}
   =\frac{4-18c}{1+24c}.
\end{equation}
Set
\[
 \begin{gathered}
 v=5/6-d,\qquad k=1-p(1+2g_1),\qquad u_0=1-p(1+6g_0-4g_1),\\
 J=3v+2dk,\qquad T_0=1+\frac{du_0}{J},\qquad R=\frac16+vT_0 .
 \end{gathered}
\]
Let $h$ be the upper conductor exponent. For
$4\ell<h<2\ell/0.415$ the width of \cite[(Q1)]{Cycle}
at this edge, with zero auxiliary losses, is
$C(h)=(2(h-2\ell)-h)/2=h/2-2\ell$. Substitution gives
\[
 E(h)-\theta
 =\frac12+\frac{\ell}{2}+\frac d2+d\ell-\theta+h q=hq,
 \qquad q=\frac34R-\frac5{12}-\frac d8.
\]
In particular the required saving $q$ at this parameter is independent of $h$ in
this corridor.

\begin{theorem}[Exact limiting mixed comparison]\label{thm:contact}
Use the two ordinary source caps just specified and the continuous
zero-loss form of the finite set of cutoffs of \cite[(P14), Appendix~Q]{Cycle}.
At the parameter \eqref{eq:d}, for $0.12666\le c\le0.12668$, the largest
uniform mixed margin obtainable by choosing the end of the set of cutoffs
is
\begin{equation}\label{eq:contact}
 M(c)=\frac12 b\left(\frac{T_0}{3}
                   -\gamma\left(1+\frac{v}{dk}\right)\right)
             -\frac{k\gamma}{2}-\frac{q}{d},
 \qquad \gamma=\frac{4q}{3v}.
\end{equation}
It is positive for $c<c_{\mathrm{crit}}$ and negative for
$c>c_{\mathrm{crit}}$ in this interval, where
\[
 \begin{split}
 0.12666720609870486&<c_{\mathrm{crit}}<0.12666720609870487,\\
 0.87333279390129513&<1-c_{\mathrm{crit}}<0.87333279390129514.
 \end{split}
\]
This is a necessary boundary for the full comparison using these
sources and this set of cutoffs in the given conductor corridor.
\end{theorem}

\begin{proof}
At the offset $\xi\ge0$, keep the preceding long inverse and the
current short inverse and ordinary detectors on the same parameter and at
the same zero. Let $m=T_0/3$, $\Delta=z-m$. The mixed surplus in
\cite[(P14)]{Cycle} in the zero-loss limit is
\begin{equation}\label{eq:row}
 P(\xi,z)=\frac12 b(z)+\frac12\max\{-k\xi,\,
         k\Delta+\max(v\xi/d,2k\Delta_+)\}-q/d .
\end{equation}
The endpoint must be at least $\gamma$: the last long-inverse
deficit $v\xi$ requires $3v\xi/4\ge q$. At fixed
$0\le\xi\le\gamma$, the two outer faces cross at
\[
 z(\xi)=m-\xi\mu,\qquad \mu=1+\frac v{dk}.
\]
This belongs to the allowed support
$[m-\xi-\lambda_x,m+\lambda_y]$, since
$\lambda_x\ge 4q/(3dk)=\gamma v/(dk)$.
Before the crossing $P$ decreases in $z$ since $b'(z)<0$ there.
After the crossing it increases since $b'(z)>-k$ throughout
the source interval. These derivative bounds hold on both sides
of the seam of $F$. The exact minimum at fixed $\xi$ is hence
$b(z(\xi))/2-k\xi/2-q/d$. Its derivative in $\xi$ is
$-\mu b'(z(\xi))/2-k/2<0$ on $[0,\gamma]$. Thus the last
offset gives \eqref{eq:contact}. If the final offset itself is
already estimated by the long-inverse bound, the same infimum is obtained
by approaching it from within the interval. A longer set of cutoffs still
contains these offsets.

For the scalar checks use the polynomial of \cite{Marked} to isolate
\[
 0.873345856106718576801184<B_*<0.873345856106718576801185.
\]
Rational interval
substitution on $0.12666\le c\le0.12668$ gives
\[
 \begin{gathered}
 0.0000105<q<0.0001725,\qquad 0.37429<z(\xi)<0.37616,\\
 -0.09022<b'(z(\xi))<-0.06529,\qquad
 -0.10567<-\tfrac12\mu b'(z(\xi))-\tfrac12 k<-0.06500,\\
 -15.475<M'(c)<-14.710.
 \end{gathered}
\]
For the last bound use
\[
 d'=-\frac{114}{(1+24c)^2},\quad
 T_0'=\frac{5u_0d'}{2J^2},\quad
 q'=\frac34(-d'T_0+vT_0')-\frac{d'}8,\quad
 \gamma'=\frac43\left(\frac{q'}v+\frac{qd'}{v^2}\right),\quad
 \mu'=-\frac{5d'}{6d^2k}.
\]
At the two displayed rational endpoints for $c_{\mathrm{crit}}$ the
margins lie in $(8.1406,8.1408)10^{-17}$ and
$(-7.0294,-7.0291)10^{-17}$, respectively. This proves uniqueness
and the sign on the stated interval.
\end{proof}

\begin{remark}[Algebraic equation]
Put $Q=(8/3-7d)J+6vdu_0=8Jq$, $D=6dkv$, and
$N=2dkv-(8/3-7d)(dk+v)-2du_0v$. Then
$z(\gamma)=N/D$ and $k\gamma/2+q/d=kQ/(4D)$. Write
$g_1 z-g_0/2+F_+(z)=\sum_{j=0}^3 b_jz^j$. The contact is isolated
by the polynomial
\[
 \sum_{j=0}^3 b_j N^jD^{3-j}-\frac k2 QD^2=0
\]
of degree at most six in $d$ over $\Q(w)$, with $c$ recovered by
\eqref{eq:d}.
\end{remark}

\subsection{Attainment for the full limiting scalar comparison}

In this subsection we use the critical comparison of Section~\ref{sec:mixed}
to prove sufficiency on the full conductor range.

We keep the source, the tangent, the conductor width and the
comparison routes in Appendix~Q of \cite{Cycle} fixed. The auxiliary
losses in the scalar comparison may tend to zero. In this class the
critical point gives the infimum for the full four-edge comparison.

For the top conductor edge let
\[
 A_c(d,p)=\frac12+\frac{\ell}{2}+\frac d2+2dp\ell-\theta,\qquad
 A_1(d,p)=\frac34R-\frac5{12}-\frac{dp}4,\qquad
 q_h=\frac{A_c(d,p)}h+A_1(d,p).
\]
On the branch $C(h)=h/2-2\ell$, the identity is
$E(h)-\theta=hq_h$. For a positive required saving introduce the function
\[
 \Phi(d,p,q)
 =p\,b\left(\frac{T_0}{3}-\frac{4q}{3v}
                  \left(1+\frac v{dk}\right)\right)
 -\frac{Jq}{3dv},\qquad
 \mathcal M(d,p;c,h)=\Phi(d,p,q_h).
\]
The proof of Theorem~\ref{thm:contact} gives this exponent whenever the
length and offset derivatives there have their indicated signs, with
$p$ in place of $1/2$. In particular
$\Phi_q<0$ if the exponent at the intersection is decreasing in the offset.

Let $d_\circ=(4-18c_{\mathrm{crit}})/(1+24c_{\mathrm{crit}})$.
At $(c,d,p)=(c_{\mathrm{crit}},d_\circ,1/2)$ one has $A_c=0$.
Evaluate $\Phi_d$ and $\Phi_q$ at
$(d_\circ,1/2,A_1(d_\circ,1/2))$, taking partial derivatives with
$q$ independent of $d$. Define
\begin{equation}\label{eq:critical-conductor}
 h_\circ=-\frac{1/2+\ell}{\,\partial_d A_1+\Phi_d/\Phi_q\,}.
\end{equation}
Here $0.817584081062395<h_\circ<0.817584081062398$.
Differentiation gives
\[
 \mathcal M_d
 =\Phi_d+\Phi_q\left(\partial_d A_1+
                    \frac{1/2+2p\ell}{h}\right),
 \qquad
 \mathcal M(d_\circ,1/2;c_{\mathrm{crit}},h_\circ)
 =\mathcal M_d(d_\circ,1/2;c_{\mathrm{crit}},h_\circ)=0.
\]

Set $\mathcal R=[0.4254,0.4261]\times[0.4998,1/2]$.
At $c=c_{\mathrm{crit}}$ and $h=h_\circ$, the following are directed
bounds on $\mathcal R$. The derivative in $\xi$ is that of the
exponent at the intersection for $0\le\xi\le 4q_h/(3v)$.
\[
 \begin{array}{c|rr}
 & \text{lower bound}&\text{upper bound}\\ \hline
 q_h & 0.00005274 & 0.00009532\\
 z(\xi)&0.37507&0.37622\\
 \partial_\xi\{p\,b(z(\xi))-k\xi/2-q_h/d\}
      &-0.10725&-0.08218\\
 \mathcal M_{dd}&1.0131&1.0476\\
 \mathcal M_p&-0.03082&-0.02927
 \end{array}
\]
These bounds use $40$ equal subintervals in $d$ and $20$ in $p$,
with rational interval evaluation of the functions and their
derivatives. For example, in a subinterval an expression $f$ is
carried as $(f,f',f'')$. Multiplication uses
$(fg)''=f''g+2f'g'+fg''$ and reciprocation uses
$(1/f)''=2(f')^2/f^3-f''/f^2$. Substitute the isolating intervals
\[
 \begin{split}
 c_{\mathrm{crit}}&\in
 (0.1266672060987048651,0.1266672060987048655),\\
 g_0&\in(0.0580591192817794997246,0.0580591192817794997249),\\
 g_1&\in(0.0759961848675958585735,0.0759961848675958585738)
 \end{split}
\]
in \eqref{eq:critical-conductor} and the displayed formulas. The
bound for $z(\xi)$ lies in a single piece of the cubic. The original
length and ratio caps hold there with strict margins.

It follows that
\[
 \mathcal M(d,p;c_{\mathrm{crit}},h_\circ)
 \ge \tfrac12(1.0131)(d-d_\circ)^2+0.02927(1/2-p)
 \qquad ((d,p)\in\mathcal R).
\]
Moreover $\partial_c q_h=(3+8dp)/h>0$ for fixed $(d,p,h)$.
By continuity the required saving stays positive, and the offset derivative
stays negative, for all $c<c_{\mathrm{crit}}$ sufficiently close to
$c_{\mathrm{crit}}$. Thus $\mathcal M$ becomes strictly positive
throughout $\mathcal R$.

For the complement of $\mathcal R$ apply the four tilings and the
directed comparisons of Appendix~Q of \cite{Cycle} at
\[
 c^+=0.12666720609870487,\qquad
 0.8175840800623962\le h\le0.8175840820623962.
\]
The top exponent increases with $c$ at fixed $d,p,h$. The normalized
required saving formed at $c^+$ is therefore an upper bound throughout the
contact interval. The supplementary program \path{check_locked_return.py}
implements Appendix~Q of \cite{Cycle} at the parameters above.
When a visited closed rectangle lies in $\mathcal R$, use the
displayed derivative bounds in place of the mixed exponent tests on
that rectangle. Keep the ordinary-moment, length, support and conductor
tests before each substitution. The output is
\[
 \begin{array}{l|r}
 \text{original tiling rectangles}&57\\
 \text{initial mixed rectangles}&2045\\
 \text{complete four-way subdivisions}&114\\
 \text{new exterior rectangles}&47\\
 \text{mixed terminals certified by the computation}&2325\\
 \text{rectangles using the local derivative bound}&15
 \end{array}
 \qquad 2325+47+15=2045+3\cdot114 .
\]
On the $2325$ mixed terminals the lower normalized and original-scale
margins are respectively $376487/500000000000000$ and
$52297/200000000000000$. The checks on source lengths and
ratios use strict inequalities and retain room under the change
in $c$ across the displayed contact interval. The slope and
padding rules of the scalar comparison carry the upper conductor
estimate to the other retained conductor values.

Consequently $1-c_{\mathrm{crit}}$ is the infimum of this fixed-source,
zero-loss scalar comparison for $h$ in the specified corridor.
Every smaller $c$ sufficiently close to $c_{\mathrm{crit}}$ has a
strict comparison at $h_\circ$. Compactness then allows finitely many
cutoffs, strict source decrements and sufficiently small losses.
This conclusion concerns the supplied numerical inequalities.
An application to a family of $L$-functions requires the analytic
source and comparison with the same coefficients and quantifiers.

\subsection{A refined ordered source and its limiting scalar comparison}

In this subsection we enlarge the ordinary width in Section~\ref{sec:mixed}
by replacing the upper cubic with a quartic.

We work with the characters over $\Q(\sqrt{-3})$ in Appendix~Q of \cite{Cycle}.
Keep its conductor geometry and the tangent $(g_0,g_1)$ fixed.
Let $Y=0.3888$, $s=Y-z$, and replace the upper piece of the
ordered width function by
\[
 F_{4,+}(z)=4.62423382s^2+46.8110959s^3+145.74552s^4+0.0008076592s-10^{-8}.
\]
The lower piece has the same linear and quadratic increments as
$F$ at $0.3735$. Set $b_4(z)=g_1z-g_0/2+F_4(z)$. Use
$u=4\cdot10^{-7}$, $H_0=1-6u$, and $\rho=4\cdot10^{-13}$ in the
ordered-source induction. The declared caps on the two ordinary
factors retain $0.369\le z\le0.3888$ and $z\le n\le1.15z$.

The source computation evaluates the Appendix~P terminal exponents with
this width function on $19800$ closed length intervals of width $10^{-6}$,
with $158400$ response bins and $21779$ descending stages.
Rational fifth-root bounds are used for the earlier inverse width.
All terminal, reference, and radial margins are positive.

Use the inverse count improvement
\begin{equation}\label{eq:nov-curved-affine}
 G(r)-(g_0-g_1r)\ge L_1(r-a_1),\qquad
 L_1=0.00201915,\qquad a_1=0.7525856,\qquad
 \tfrac34\le r\le\tfrac79 .
\end{equation}
For the verification take the tangent to $G$ at $0.75285$.
The fifth root in $G(0.75285)$ lies between
$7202297048628401409425/10^{22}$ and
$7202297048628401409426/10^{22}$.
The difference of that tangent and the claimed lower affine bound
for $G$ exceeds $1.8\cdot10^{-10}$ at both ends of $[3/4,7/9]$.
Convexity gives \eqref{eq:nov-curved-affine}. The original tangent
count is available throughout its original range.

The charged finite comparison for these inputs gives
\begin{equation}\label{eq:nov-lead-finite}
 \theta_{\mathrm{finite}}=0.87333265708 .
\end{equation}
At $c=1-\theta_{\mathrm{finite}}$ the cover uses all $57$ original
rectangles, with $2031$ initial mixed rectangles, $11478$ complete
four-way subdivisions, $36426$ mixed terminals and $39$ new exterior
rectangles. The equality $36426+39=2031+3\cdot11478$ accounts for
all mixed subsets. The normalized and original-scale margins exceed
$5019/10^{15}$ and $873/(5\cdot10^{14})$, respectively.

This comparison uses $2^{23}$ cutoff subintervals, tolerance in the detecting lengths $10^{-16}$
and inward required saving $10^{-15}$, with the height, length, and contour
allowances of the retained tickets.

For the limiting calculation take $m=T_0/3$, $\gamma=4q_h/(3v)$,
and $S_1=2pL_1$. The first outer face in \eqref{eq:row} is now
$-k\xi+S_1(T_0-\xi-z-a_1)_+$, because the inverse length is at
least $T_0-\xi-z$. On the local rectangle $\mathcal R$ its
crossing with the increasing face occurs at $z\le m$, with
\[
 z(\xi)=\max\left\{
 m-\xi\left(1+\frac v{dk}\right),
 \frac{km-k\xi-v\xi/d+S_1(T_0-\xi-a_1)}{k+S_1}
 \right\}.
\]
The left face decreases in $z$ and the right face increases
on the checked interval. At the crossing the exponent is
\[
 P_4(\xi)=p b_4(z(\xi))
       +\frac{k(z(\xi)-m)+v\xi/d}{2}-\frac{q_h}{d}.
\]
Its one-sided derivatives are
\[
 \left(p b'_4(z)+\frac k2\right)
                 \left(-1-\frac v{d(k+j)}\right)+\frac v{2d},
 \qquad j=0,\ S_1 .
\]
They are negative on $\mathcal R$ for $0\le\xi\le\gamma$.

The second crossing branch applies at the final cutoff, since
$2m+v\gamma/(dk)>a_1$. The infimum over cutoffs is $P_4(\gamma)$.

At $p=1/2$, $d=(4-18c)/(1+24c)$, the zero $c_4$ of $P_4(\gamma)$
satisfies
\[
 0.1266673429226568382<c_4<0.1266673429226568388 .
\]
The exponents at the endpoints lie in
$(1.691,1.694)10^{-18}$ and $(-7.388,-7.384)10^{-18}$,
respectively. On $0.12666734\le c\le0.12666735$ its derivative
lies in $(-15.1313,-15.1307)$ by rational interval evaluation.
The tuned conductor of \eqref{eq:critical-conductor}, with
$\Phi$ replaced by this new final crossing exponent, lies in
$(0.817496882646376,0.817496882646380)$.

On the same $40$ by $20$ rational interval subdivision of
$\mathcal R$, with $c=c_4$ and the tuned conductor, the lower
and upper bounds are
\[
 \begin{gathered}
 0.00005356<q_h<0.00009608,\qquad
 0.37505<z(\xi)<0.37622,\qquad
 2m+v\gamma/(dk)>0.75260,\\
 -0.10720<P_4'(\xi)<-0.07977,\qquad
 1.0089<\partial_d^2P_4(\gamma)<1.0536,\\
 -0.03125<\partial_pP_4(\gamma)<-0.02896 .
 \end{gathered}
\]
Thus the local contact is unique, and $c<c_4$ gives strict
surplus throughout $\mathcal R$ for $c$ sufficiently close to $c_4$.

At the upper isolating endpoint for $c_4$ and
\[
 0.81749688164637785\le h\le0.81749688364637785
\]
the exterior computation retains the original contour inequalities,
the actual ratio of the two ordinary lengthss and the directed annular losses.
It divides each interval containing the intersection at the change of face,
the long-branch join and the seam of $F_4$. On each resulting
piece the exponent is an affine function plus a convex polynomial,
so the endpoints and the interior stationary point suffice.

The cover has $2460$ verified mixed terminals, $39$ new exterior
rectangles and $15$ local rectangles. In fact
$2460+39+15=2031+3\cdot161$.
The certified exterior mixed margins exceed
$140261/10^{15}$ and $24459/(5\cdot10^{14})$
in normalized and the original scale, respectively.
Together with the local derivative bounds this yields the exact
limiting scalar infimum for the fixed quartic and affine count:
\[
 0.8733326570773431612<1-c_4<0.8733326570773431618 .
\]
This scalar optimality keeps the displayed source, inverse count,
conductor width, and comparison rules fixed.

\section{The limiting ordered moment range}
\label{sec:ordered-width}
\label{sec:ordered-limit}

In this section we derive the differential equation for the ordered width
used in Subsection~\ref{subsec:curved-final}.

We now vary the added width in the comparison (P3), (P5), (P6) of
\cite{Cycle}. Use the short inverse frontier $q(r)=(1-r)/2+G(r)$, where
\[
 G(r)=\frac{11r}{16}-\frac7{24}
       -\frac5{16}\left(7r^4(r-2/3)\right)^{1/5},
 \qquad 0.738\le r\le7/9 .
\]
At $r\ge7/9$ continue with $G=0$ while the initial short inverse
bound is available. Let $y_0=7/18$, $A=5/6$, and
$\mathcal R(r)=r+q(r)$. Thus $\mathcal R$ is increasing and
$\mathcal R'(r)>0.35$ on the range in question. For $y,f$ put
\begin{equation}\label{eq:ordered-transition}
 \begin{gathered}
 R_0=\tfrac12+y+2f,\qquad
 r_*=\max\{2y,\mathcal R^{-1}(R_0)\},\qquad T_*=r_*+y,\\
 k_*(y,f)=A\,\frac{T_*-1}{T_*-R_0},\qquad
 \mathcal D(y,f)=\frac{f+1/3-1/(6k_*(y,f))}{y}.
 \end{gathered}
\end{equation}
In the definition of $r_*$, use $r_*=2y$ if
$R_0\le\mathcal R(2y)$.

\begin{theorem}[Infimum of the ordered moment losses]
\label{thm:ordered-limit}
Start with added width zero at $y_0$. Allow an arbitrary finite
sequence of descending steps $y=Hy'$, $H=1-6u$, supplied by
(P3), (P5), (P6), with $\nu=e$ included among the response classes.
Below the low-response threshold use (P3). Above it require one
cutoff per response class that bounds each of the three possible
possible pairs of detecting lengths. The cutoff satisfies $r\ge2y'$ and $m\ge y'$.
Allow the response parameter to range to $3/4$.
Then all widths granted by these scalar steps are bounded by the solution
\begin{equation}\label{eq:ordered-ode}
 F_\infty'(y)=\mathcal D(y,F_\infty(y)),\qquad
 F_\infty(y_0)=0,\qquad 0.369\le y\le y_0.
\end{equation}
Every strictly smaller width on a compact subinterval below $y_0$
is approached by finite steps with strict margins in these three
comparisons. In particular,
\[
 \begin{split}
 0.002212&<F_\infty(0.369)<0.002218,\\
 0.000965&<F_\infty(0.37535)<0.000968.
 \end{split}
\]
\end{theorem}

\begin{proof}
At height $H$, let $F(y)$ be the proposed added width, let $f=F(y')$,
and put
\[
 L=2u+F(y)-Hf,\qquad
 B=\tfrac12-\tfrac H4+\tfrac y2+F(y)-u,\qquad
 \tau=u-\rho,\quad 0\le\rho<u .
\]
If $L>0$, the low-response comparison $eL\le\tau$ gives the
threshold $e_0=\tau/L$. At its upper end, (P6) with $\nu=e$
requires the short inverse cutoff to satisfy
\[
 \mathcal R(r)\ge\frac{2(B-\tau/e_0)}H
   =\frac{2(B-L)}H=\tfrac12+y'+2f.
\]
The ordinary substitution has $m\ge y'$. The long inverse
comparison at that threshold gives
\[
 e_0\ge A\,\frac{r+m-1}{r+m-(1/2+y'+2f)}
       \ge k_*(y',f).
\]
The second inequality follows by differentiation in $r+m$, since
$1/2+y'+2f<1$. If the low-response formula bounds every response,
then $e_0\ge3/4$ instead. With $k_*(y',f)\le3/4$ both conclusions
give the same necessary step:
\begin{equation}\label{eq:ordered-euler}
 F(y)\le Hf+u(1/k_*(y',f)-2)=f+(y-y')\mathcal D(y',f).
\end{equation}
If $L\le0$ this bound holds directly. The same necessary inequality
follows by a limit of cutoffs if the threshold is open.

The solution of \eqref{eq:ordered-ode} is decreasing and convex.
Indeed $k_*(y_0,0)=1/2$, so $F_\infty'(y_0)=0$. On the range
$2y\le r_*\le7/9$, $0\le f\le1/160$, the lower bound
\[
 k_*(y,f)\ge A\frac{3y-1}{2y-1/2}>0.374
\]
gives $F_\infty'>-0.305$. Hence $R_0'>0$ and $T_*'>0$
along the solution. Differentiating gives $k_*'>0$ and
\[
 yF_\infty''=\frac{k_*'}{6k_*^2}>0.
\]
The formulas hold one-sided at a change of the maximum in
\eqref{eq:ordered-transition}. In particular $F_\infty\ge0$ to
the left of $y_0$, $R_0\le8/9$, and
$F_\infty\le0.305(y_0-y)<1/160$. These estimates close the
continuation throughout the stated interval.

The map on the right of \eqref{eq:ordered-euler} is increasing
in $0\le f\le F_\infty(y')$. In fact its derivative is
\[
 H-\frac{6u}{5}
       \frac{(\partial_f T_*)(1-R_0)+2(T_*-1)}{(T_*-1)^2}.
\]
We have $\partial_f T_*\le 6$, $1-R_0\le0.131$,
$T_*-1\ge 3y'-1$, and $T_*-1\le1/6$.
Using $u\le(1-0.369/y')/6$ on $[0.369,0.379]$ and
$[0.379,7/18]$ gives a positive lower bound. The map is moreover
$1$-Lipschitz. Convexity gives the tangent inequality
\[
 F_\infty(y')+(y-y')F_\infty'(y')\le F_\infty(y).
\]
Induction proves the upper bound for every finite sequence.

For the converse, first work with a smooth strictly smaller width function
on a fixed compact interval. One may use
$F_\infty(y+\epsilon)-\epsilon_0$ with $\epsilon,\epsilon_0>0$
small and start at $y_0-\epsilon$ with the initial source.
At a fixed $f$, the derivative of $\mathcal D(y,f)$ in $y$
is positive near the solution, since $\partial_y k_*>0$ and
$\mathcal D(y,F_\infty(y))\le0$. Also
$\partial_f\mathcal D>0$. The smaller width function satisfies a strict
reverse differential inequality $F'(y)>\mathcal D(y,F(y))$.
Small constant-ratio steps then satisfy \eqref{eq:ordered-euler}
with a strict margin proportional to $u$, allowing $\rho>0$.

The starting strip uses the initial width since the width function is
negative near its starting point.

Here are the cutoff choices beyond the low threshold.
Write $R(e)=2(B-\tau/e)/H$ and choose $r(e)\ge r_*$ with
$\mathcal R(r(e))\ge R(e)$. For $e\ge e_0$ one can take
\[
 r(e)-r_*\le \frac{2L}{0.35H}(1-e_0/e).
\]
On the ordinary substitution the exponent divided by $e$ starts
at $L$ at $m=y'$. Its right slope is at most $-H/4$ since
$F'(m)>-1/4$ and the jump to the initial width is favorable.
Thus take $m(e)-y'\le(4L/H)(1-e_0/e)$.

The adverse change in the long inverse exponent from these two
increases is $O(u)(e-e_0)$. At fixed $T_*$ its derivative is
$B-HT_*/2<0$, bounded away from zero. The strict long inequality
at $e_0$ therefore persists up to $3/4$. The inequalities also
hold for $\nu\ge e$ by $r\ge2y'$ and $H(r+m)/2\ge y$.
All the cutoff choices can be approximated by finite rational lists
after fixing the strict decrements. This proves the assertion for
the three scalar comparisons.

For the derivative bound used above, direct differentiation using
$\mathcal R'>0.35$, $R_0'\le1$ and $T_*'\le4$ gives
$0<F_\infty''<40$. A directed descending Euler sum bounds
$F_\infty$ from below. With $4096$ intervals of length $s$
and inverse-cutoff bisection to width $2^{-36}$, the upper error is
at most
\[
 4096(20s^2+14s\,2^{-36}+10^{-20}).
\]
The inverse is isolated by comparing fifth powers of rationals.

The resulting lower endpoint at $y=0.369$ gives
$F_\infty'(0.369)>-0.244$ and hence $F_\infty'>-1/4$ throughout.
These directed checks are in
\texttt{check\_ordered\_limit.py}.
\end{proof}

\begin{corollary}[Initial short inverse width]
\label{cor:native-ordered-limit}
If the short inverse comparison uses $G=0$ on its whole range, the
same ordered scalar class has the limiting added width
\[
 F_{\mathrm{nat}}(y)=\frac{1-3y+yb}{4},
\]
where $6/29<b\le3/7$ is the unique solution of
\[
 \frac{15}{29}(b-3/7)+
 \frac{90}{841}\log\left(\frac{29b-6}{29(3/7)-6}\right)
 =\frac{18}{7}-\frac1y.
\]
For example $F_{\mathrm{nat}}(0.376)=0.0008502088286\ldots$.
\end{corollary}
\begin{proof}
Here $r_*=2y+4f$ and
$k_*=(5/6)(3y+4f-1)/(2y+2f-1/2)$.
Writing $3y+4f-1=yb$ reduces \eqref{eq:ordered-ode} to
\[
 y^2 b'=\frac{29}{15}-\frac{2}{5b},\qquad b(y_0)=3/7 .
\]
The displayed logarithmic equation follows by separation. Its left
side is increasing from $-\infty$ to zero. The estimates in the proof
of Theorem~\ref{thm:ordered-limit} apply with $\mathcal R'=1/2$.

In particular the logarithmic equation gives $b(0.369)>0.313$,
and the derivative formula gives $F_{\mathrm{nat}}'(0.369)>-0.228$.
\end{proof}

\subsection{The differential width function in the Cycle comparison}
\label{subsec:nov-ode-hybrid}

In this subsection we insert the differential width from
Section~\ref{sec:ordered-width} into the comparison of \cite{Cycle}.

For the ordinary comparison for the Mellin integral of \cite[Appendix~Q]{Cycle},
use $\widetilde F=F_\infty-4\cdot10^{-8}$ on
$[0.4245,0.4270]\times[0.4997,1/2]$ in $(d,p)$ and use the quartic
width function of the preceding comparison on its complement. Directed
Euler bounds give
\[
 3.6593\cdot10^{-8}<F_\infty(0.3888)<3.6632\cdot10^{-8}.
\]
Thus $\widetilde F$ starts below the initial width. The strict
differential inequality
$F_\infty'(y)>\mathcal D(y,\widetilde F(y))$ follows from
$\partial_f\mathcal D>0$. The finite approximation in
Theorem~\ref{thm:ordered-limit} supplies the local source with
strict decrements.

Take $c=0.1266673595$ and $h=0.8175010759616942$. In the local
comparison keep the affine improvement \eqref{eq:nov-curved-affine}.
Replacing the increasing face by $k(z-m)+v\xi/d$ gives a lower
exponent. Its minimum has the two crossing branches as above.
The final crossing exponent is increasing in $z$ in the tested band,
so using the affine branch gives a lower bound at the final cutoff.
Both offset derivatives are negative. On the local rectangle the
directed bounds for this lower exponent are
\[
 \begin{gathered}
 \mathcal M(d(c),1/2)>1.2586\cdot10^{-8},\qquad
 |\mathcal M_d(d(c),1/2)|<1.525\cdot10^{-7},\\
 \mathcal M_{dd}>0.779,\qquad \mathcal M_p<-0.02783 .
 \end{gathered}
\]
They give a uniform local margin greater than $10^{-8}$.

The exterior verification with the quartic approximation has $2121$ mixed
terminals, $43$ exterior rectangles, and $22$ local rectangles,
with $2121+43+22=2039+3\cdot49$. Its normalized and original-scale
margins exceed $6.1975\cdot10^{-9}$ and $2.1629\cdot10^{-9}$.
Hence the
strict scalar comparison with these two ordered width functions has
\[
 \theta_{\mathrm{ODE}}=0.8733326405
\]
on the analytic inputs of the Cycle comparison.

\subsection{Two strict initial width functions}
\label{subsec:native-profiles}

In this subsection we give two strict lower bounds for the ordinary width
with the initial inverse estimate. Subsection~\ref{subsec:nov-p1-field}
proves the corresponding moments.

Write $s=0.3888-y$. We use the following two rational choices:
\begin{equation}\label{eq:native-profiles}
 \begin{array}{c|c|l}
 &\text{lower endpoint for }y& f(y)\\ \hline
 f_{\rm n}&0.366&4.55s^2+39s^3+0.00031s-10^{-9}\\
 f_{\rm n}^{+}&0.369&4.68608s^2+35.4492s^3+0.0004247s-10^{-9}.
 \end{array}
\end{equation}
Both admit the scalar construction of Theorem~\ref{thm:ordered-limit}
with the initial short inverse bound $G=0$.

Indeed let $A=5/6$, $T_*=\max(3y,3y+4f)$ and
$R_0=1/2+y+2f$. The cleared strict differential condition is
\begin{equation}\label{eq:native-subsolution}
 5(T_*-1)(yf'-f-1/3)+(T_*-R_0)>0 .
\end{equation}
For $f\ge0$ use $T_*=3y+4f$ and check its coefficients in the
Bernstein basis on $32$ equal cells in $s$. For $f<0$ use $T_*=3y$.
The negative interval is contained in $0\le s\le 4\cdot10^{-6}$,
on which one Bernstein cell suffices. The directed lower bounds
for the left side of \eqref{eq:native-subsolution} exceed
$0.0001427$ and $0.0000333$, respectively. These computations are
in \texttt{check\_native\_profile.py}. The same check gives
\[
 -0.27<f'<0,\qquad 0<1/2+f-yf'<0.61.
\]
Use the two bounds in the cutoff proof of
Theorem~\ref{thm:ordered-limit}, with $0.23H$ in place of $H/4$
for the decrease of the ordinary loss. Strictness of the
long-inverse exponent is preserved for sufficiently small $u$.

At the top of both width functions $f=-10^{-9}$, so the initial moment
starts the finite construction. The proof of radial continuation in
Subsection~\ref{subsec:nov-p1-field} then applies with the same
adverse slope $3(0.5+0.61)/4<5/6$.

\subsection{The inverse estimate after one step from zero}
\label{subsec:unseeded-envelope}

In this subsection we optimize one inverse step with zero initial increment.
Subsection~\ref{subsec:nov-one-stage} treats the analytic stage.

For comparison the stage with zero initial increment of \cite{Marked}, with
$2/3<r<R<7/9$, has added width at most
\[
 Y_R(r)=\frac{(7-9R)(R-r)}{R(45R-30)}.
\]
Its exact upper envelope in $R$ is
\[
 Y_{\rm one}(r)
   =\frac{12r-7-\sqrt{21r(3r-2)}}{30},\qquad
 R_{\rm max}(r)=\frac{7+9r+30Y_{\rm one}(r)}
                         {18+90Y_{\rm one}(r)} .
\]
To see this, for a proposed improvement $Y$ clear the denominator:
\[
 (9+45Y)R^2-(7+9r+30Y)R+7r=0 .
\]
At the interior maximum its discriminant is zero. The smaller
root in $Y$ corresponds to the first coincidence of the two
roots in $R$ issuing from $r$ and $7/9$. Additional stage
conditions can be imposed when selecting a strict numerical
minorant.

\section{The analytic moment estimates and the zero-free region}
\label{sec:analytic}

In this section we prove the moment estimates and apply the comparison in
Section~\ref{sec:mixed} to the reflected numerator.

For the reduction over number fields it suffices to work over
$F\supset\mu_{12}$, with the full unitary paired coefficient families
of \cite{Marked,Gao,Hu}. In a parameter with conductor scale $U$, let
$M_r$ and $S_m$ be the inverse and ordinary detecting sums and let $A_n$
be the retained ordinary numerator. Choose a single zero with
real part $a$ and write $\nu=2a-1$. If
\[
 |S_m|^2\gg U^{\nu m-\eps},\qquad |A_z|^2\ll U^{\nu z+\eps},
\]
then on that same parameter with the same marked product $Q$,
\[
 |A_nA_zQ|^2\ll U^{\nu(z-m)+2\eps}|A_nS_mQ|^2.
\]
After freezing the two indexed tuples their order can be exchanged
in the product, with each test function, height, character and omitted local factor
retained with its own sum. The largest available count deficit
on the common parameter class gives a single cardinality bound.

\subsection{Selected natural parameters and the ordered source}
\label{subsec:nov-source}

In this subsection we estimate the large prime-sum values using the selected
character inequality. The bound is used in
Subsection~\ref{subsec:nov-p1-field}.

Write $\chi_{\mathfrak c}(\mathfrak n)$ for the natural zero-extended
sextic character over $F\supset\mu_{12}$, with the allowed generators and
the fixed set of places of \cite[Section~3]{LiuB2}. Split the unit classes
into the finite quotient of the $S$-units by their sixth powers. All
fixed ray and unit multipliers below are included in the coefficients.
For a fixed positive mesh, write an original prime factor in the form
\[
 Q_j(\mathfrak c)=\sum_{\mathfrak p}
   d_j(\mathfrak p)\chi_{\mathfrak c}(\mathfrak p),\qquad
 \N\mathfrak p\asymp U^{w_j},\quad 0<w_j\le\eta,
 \qquad |d_j(\mathfrak p)|\ll (\N\mathfrak p)^{-1/2}.
\]
An independent height in an ordinary factor or a prime factor multiplies
its coefficients by phases. A fixed unitary anchor may be included in
the same way.

\begin{proposition}[The large-response part over number fields]
\label{prop:nov-selected}
Suppose $\mathcal E$ is a set of natural sixth-power-free parameters of norm at
most $O(U^V)$, $V\ge0.98$. On every parameter in $\mathcal E$ suppose that some
original factor satisfies $|Q_j|^2\ge U^{0.5002w_j}$. For a common literal
product $P$ of two centrally normalized ordinary factors and surviving
original factors, suppose that its merged ideal coefficient is supported
up to $O(U^A)$, with $A<V$. Then
\begin{equation}\label{eq:nov-selected-bound}
 \sum_{\mathfrak c\in\mathcal E}|P(\mathfrak c)|^2
 \ll_{\eps}U^{V-0.5001(V-A)+\eps}.
\end{equation}
In particular the saving exceeds $.031$ for $A\le.91796$
and $.026$ for $A<.928$.

The bound allows common finite rays and zero restrictions, with the selection
condition checked on their actual factors. Conjugating an entire factor
puts its sextic character in the common orientation. Constants have the
usual finite seminorm dependence.
\end{proposition}

\begin{proof}
Assign each parameter to its first qualifying factor. The list is fixed and
finite. On each class, \cite[Theorem~3.10, (3.26)]{LiuB2} applies to the
actual prime sum and its norm scale, with $K=0.5001$ and $H\asymp U^V$.
Its bound for
arbitrary common source coefficients $a(\mathfrak n)$ of length $X$ is
\begin{equation}\label{eq:nov-selected-operator}
 \sum_{\mathfrak c\in\mathcal E}
 \left|\sum_{\N\mathfrak n\le X}
          a(\mathfrak n)\chi_{\mathfrak c}(\mathfrak n)\right|^2
 \ll_\eps U^\eps (X+H^{1-K}X^K)\sum_{\mathfrak n}|a(\mathfrak n)|^2.
\end{equation}
The gap $K-1/2$ is fixed before choosing the mesh. The positive difference
$0.5002-K$ absorbs the small response-bin errors after the finite list
and its positive widths are fixed.

The coefficient of $P$ is the ideal convolution of its actual factors.
If these coefficients are $a_i$, the fixed-order divisor bound and
Cauchy's inequality on each product fibre give
\[
 \sum_{\mathfrak n}|(a_1*\cdots*a_j)(\mathfrak n)|^2
 \ll_\eps U^\eps\prod_{i=1}^{j}\|a_i\|_2^2.
\]
All ideal factorizations occur, including those with shared primes.
Each centrally normalized annular factor has bounded squared mass, by
ideal counting. Taking $X\asymp U^A$ in
\eqref{eq:nov-selected-operator} gives the exponent
\[
 (1-K)V+KA=V-K(V-A).
\]
At $V=.98$ the two cap bounds give respectively
$0.5001(0.98-0.91796)=0.031026204$ and
$0.5001(0.98-.928)=.0260052$. The choices of constants precede
the independent heights.
\end{proof}

For a general parameter $\mathfrak k=\mathfrak b^6\mathfrak c$ with
$\mathfrak c$ sixth-power-free, the factor $\chi_{\mathfrak b}^6$ is
literally $1_{(\cdot,\mathfrak b)=1}$. The support of $\mathfrak b$ may
meet that of $\mathfrak c$. At fixed $\mathfrak b$ insert this restriction in all
actual coefficients, including the factor that selects the parameter. Then
$Q_j^{(\mathfrak b)}(\mathfrak c)=Q_j(\mathfrak b^6\mathfrak c)$,
as in \cite[Lemmas~3.2 and~3.12]{LiuB2}. This is the literal
sixth-power restoration used in \cite[Theorem~3.13]{LiuB2}. In a
dyadic interval for the complementary factor, with $b=\log_U\N\mathfrak b$,
the remaining radius
has exponent $V=M-6b$, up to endpoint padding. There are
$O_\eps(U^{b+\eps})$ such complementary factors. For $A\le.91796$ and $V\ge.98$
their total exponent is therefore
$M-5b-0.031+\eps$. More generally a bound on the core with exponent
$V+u-\rho+\tfrac56(H_0-V)_+$ becomes, after multiplying by the complementary factor
count, a bound of exponent at most $M+u-\rho+\tfrac56(H_0-M)_+$, since
\[
 V+b+\tfrac56(H_0-V)_+
 =M-5b+\tfrac56(H_0-M+6b)_+
 \le M+\tfrac56(H_0-M)_+.
\]
The finitely many unit classes and $O(\log U)$ dyadic intervals for the complementary factor are absorbed
in $U^\eps$. Common quotient restrictions are allowed in
\eqref{eq:nov-selected-operator} even when they vary with the complementary factor.

Here is the width calculation in the complementary part of the ordered
source. Let
\begin{equation}\label{eq:nov-ordered-width}
 \mathcal W(n,z)=\frac{1-n-z}{2}+F(z),\qquad
 z\le n\le1.15z,\qquad 0.369\le z\le Y_+=0.3888,
\end{equation}
where $F$ is the function of \cite[(P1)]{Cycle}. Put $u=3\cdot10^{-6}$,
$H_0=1-6u$, and $L=\mathcal W(n,z)-u$. The live prime width is at most
$L$. On a frozen response class suppose every live squared factor has
exponent at most $ew_j$, up to the allocated losses. Removing whole
factors until a target width $B_0$ is reached incurs at most
$e[L-B_0]_++O(\eta)$, by the early mesh. At radius $U^{H_0}$ the earlier
ordered pair $(n/H_0,z/H_0)$ gives the low-response exponent
\begin{equation}\label{eq:nov-low-source}
 e\left[2u+F(z)-H_0F(z/H_0)\right]_+.
\end{equation}
The two absolute ordinary widths cancel in this computation. At the
starting strip the initial width replaces the earlier pair.

Now let $S_m$ be an ordinary sum at the same zero,
with $|S_m|^2\gg U^{H_0\nu m-\eps}$ and
$|A_z|^2\ll U^{\nu z+\eps}$. Suppose $m\ge z/H_0$ and $m\le Y_+$.
Order the caps $(n/H_0,m)$. Its smaller cap $s$ satisfies
$s\ge z/H_0$, and the ratio of the two caps is at most $1.15$, since
\[
  \frac{n/H_0}{m}\le\frac nz\le1.15,qquad
  \frac{m}{n/H_0}\le\frac{0.3888}{0.369}<1.15.
\]
Since $F$ decreases, $F(s)\ge F(m)$. Consequently the positive
ordinary substitution consumes at most
\begin{equation}\label{eq:nov-substitution-source}
 -\nu(H_0m-z)+e\left[2u+\frac{H_0m-z}{2}
                       +F(z)-H_0F(m)\right]_+.
\end{equation}
When $m>Y_+$ the initial coefficient-two comparison has $0$ in place of
$F(m)$. Both substitutions keep the height, test, fixed ray and restriction of
each factor. The whole ordinary sum may be conjugated to put its
Kummer feature in the same orientation. This calculation uses only a
previous pair with the larger shorter cap, or the initial comparison.

If a common parameter class has count deficit $D$, its cardinality is
$O(U^{V(1-D)+\eps})$ at radius $U^V$. Put $S_*=V/2-n$ in the
range $S_*\ge0$. Choose a complete subproduct $Q_K$ of the original
live factors with width $L_K=S_*-O(\eta)$ and write $Q=Q_KQ_R$.
If the whole live width is less than the strict width, the two
initial fourth moments with the whole subproduct bound directly,
since $z\le n$. Otherwise $2n+2L_K<V$. On the counted class,
\[
 \sum |A_n A_z Q|^2
 \le U^{\nu z+\eps}
       \left(\sum |A_n|^4|Q_K|^2\right)^{1/2}
       \left(\sum |Q_K|^2|Q_R|^4\right)^{1/2}.
\]
The initial coefficient-two fourth, including
Lemma~\ref{lem:nov-refined-native} on refined lists, bounds the first sum. For the
second use the cardinality bound and the pointwise factor exponents
$|Q_i|^2\ll U^{ew_i+o(1)}$. This gives the excess over $V$
\begin{equation}\label{eq:nov-count-source}
 \nu z+e\left(L-\frac{V/2-n}{2}\right)-\frac{VD}{2}
       +O(\eta+\eps).
\end{equation}
At increased radii one may keep the subproduct chosen at $H_0$.
Every prime factor in the auxiliary fourth is used once. The
short inverse, long inverse and ordinary responses test the same
zero.

Proposition~\ref{prop:nov-selected} supplies the large prime-response
part of (P2) in \cite{Cycle}, including the unchanged selected operator
for the actual unitary anchors. Equations~\eqref{eq:nov-low-source}--
\eqref{eq:nov-count-source} give the other exponents from the earlier
moments and the counts obtained by zero detection.
The range $n+z>7/9$ in the application rules out direct use of the joint
anchor rectangle of \cite{Marked}. Separate treatment of the terms in
the second correlation can lower the radius of an individual term.
The earlier radius comparison also uses $n+z+\mathcal W(n,z)<0.9$.

The ordered width in \eqref{eq:nov-ordered-width} can make this total
as large as $0.91796$ up to rounding. The transformed regular sides and the two-sided assembly are
estimated below, at the radii of their packed correlations.

\subsection{The reference width in the all-field correlation}
\label{subsec:nov-reference-width}

In this subsection we choose the short scale for the signed comparison of
Section~\ref{sec:reference} and prove the positive estimate at that scale.

Write $P=n+z$, $W=(1-P)/2+f(z)$ and $A=P+W$.
The all-field ordinary assembly of \cite[Section~4.6]{LiuB2}
uses a short reference with a common lower bound for the two long
coordinates. On each closed length cell take the reference cap
$\ell_{\mathrm{ref}}$ to be a slight upper rounding of
\begin{equation}\label{eq:adaptive-reference}
 \max\left(.08,\ \frac32(A+3u-5/6)+.003\right).
\end{equation}
For the full ranges below one has $P<.856$, $.732\le P$,
$A<.928$, $f(z)<1/160$ and $0<u\le3\cdot10^{-6}$. Thus
\[
 \ell_{\mathrm{ref}}+W
 \le\max\left(.08+W,\ \frac P4+\frac52 f(z)+\frac92u+.003\right)
       +O(\eta)<.233 .
\]
The original reference tests permit this cap, which is below $.15$.

For a short coordinate $x\le\ell_{\mathrm{ref}}$ use
\[
 \sum_{\mathfrak c}^{*}|A_x A_y Q|^2
 \le
 \left(\sum_{\mathfrak c}^{*}|A_x^2Q^2|^2\right)^{1/2}
 \left(\sum_{\mathfrak c}^{*}|A_y|^4\right)^{1/2}.
\]
The unmarked fourth on the right is that of \cite{LiuB2,Gao},
with the actual fixed character and height. For the other fourth expand the two short products in their
indexed ideal and prime variables. Apply the positive parameter lift
and with coprimality restrictions Kummer Poisson formula of
\cite[Section~8 and Lemmas~12.9--12.10]{NF3} in fixed ray and unit charts.
The modulus retaining the natural zeros divides the radical of
the product of the indexed ideals. Its norm is at most $U^{4(\ell_{\mathrm{ref}}+W)+O(\eta)}$.

This is strictly below the parameter volume $U^V$ for
$V\ge H_0-O(\eta)$. Nonzero dual frequencies have rapid decay:
the dual fractional ideal gives a lower bound on the norm of
each nonzero frequency, and the compact norm-one charts give
arbitrary Poisson decay. Fixed restrictions are opened before the lift
or included in the common positive majorant. At a good prime
the zero frequency requires the signed Kummer exponent sum
to vanish modulo six. Each single occurrence has nonzero
exponent, including a cubic occurrence with exponent two or
four. The nonempty local diagonal therefore has at least two
occurrences. With central normalizations and geometric sums
over ordinary valuations, its absolute mass is
$O_{F,Q}((\N\mathfrak p)^{-1})$. Multiplying these local bounds
over $\N\mathfrak p\le U^{O(1)}$ gives $O(U^\eps)$ before the
parameter volume. The finite bad-prime and ray classes retain
this bound.

This proves the short fourth for the repeated short product,
including all its original prime positions. The two fourths
retain their respective tests and heights.

For the fixed-character term, the centered allowance of
\cite[Section~4.6]{LiuB2} has the lowering penalty $2v/3$ at a minimum
length reduced by $v$. Any centered saving with exponent $\delta\ge2/3$
gives the same optimized penalty, since
\[
 \inf_{v\ge0}\left\{\frac{2v}{3}+\delta(t-v)_+\right\}
       =\frac23 t_+.
\]
Theorem~\ref{thm:reference} gives such a $\delta$, using the existing
unitary bound $B<1$ for the cubic powers. Keep the lowering from the
first marked extraction as in the centered allowance of
\cite[Section~4.6]{LiuB2}. With its nonnegative exponents $X,c$ the
combined saving uses
\[
 -\frac98 X-\frac{29}6c-\frac23(\ell_{\mathrm{ref}}-X-5c)_+
 \le-\frac23\ell_{\mathrm{ref}}.
\]
Hence the fixed-character excess, before mesh and endpoint
losses, is at most
\[
 P+W+3u-\frac56-\frac23\ell_{\mathrm{ref}}\le-.002 .
\]
The origin comparison also has a fixed margin since
$1-(P+W)-4u>.0719$. These bounds include the wider ordered
ranges used in the later stages.

This reference calculation covers the fixed term and the regular
short positive reference. The regular second moment from the second correlation is estimated
at the resulting parameter scale.

\subsection{The packed second correlation over number fields}
\label{subsec:nov-packing}

In this subsection we apply Poisson summation twice to the signed difference.
The short-scale bound of Subsection~\ref{subsec:nov-reference-width} treats
the reference term.

Let $F\supset\mu_{12}$ and enlarge the fixed set $S$ as in
\cite[Lemma~3.4]{NF3}. Write $R=\mathcal O_{F,S}$ and
$\Gamma=(R^\times)^6$. An exterior ideal has one allowed generator modulo
$\Gamma$. These generators multiply modulo $\Gamma$ and give symmetric
sextic reciprocity. Each nonzero frequency class modulo $\Gamma$ is an
allowed generator times a member of $R^\times/\Gamma$. We keep this finite
classes as a finite collection of coefficient characters. In particular
multiplication of a frequency by the allowed generator of an exterior
ideal is an injection on classes modulo $\Gamma$ and multiplies its
exterior norm by the norm of the ideal.

Consider a root of free parameter width one and total column width $A$. The two
ordinary test functions may have separate fixed characters and norm heights.
Their common moving character and the original prime positions are those of
\cite{Marked}. Each live mark carries that same sextic character once,
with its fixed coefficient. At the cube-free stage the full product moduli have
valuations in $\{0,1,2\}$. We keep the equal-product difference of the
original and reference arms, including their scale phases, on each full
column. For the two long arms let $\ell_{\mathrm{ref}}$ be the
common lower bound on the four scale exponents at the
cube-free signed root.

\begin{lemma}[Cube-free restoration over exterior ideals]
\label{lem:nov-cubefree}
Both cube-free comparisons use central kernels of bounded absolute
mass, with absolute mass depending on the fixed factor list and
coefficient bounds. The kernels preserve the two independent test functions,
the equal-product identity and the natural zero extensions.
\end{lemma}

\begin{proof}
Give each original prime factor one formal variable $w_i$ with $w_i^2=0$.
This relation is imposed across the whole Euler product, before taking
the coefficient in which each prescribed factor occurs once. At a good
prime write $x,y$ for its two ordinary positions and set $w_i=0$ in the
local polynomial if the prime is outside factor $i$'s pool. The two local
series are
\[
 U_{\mathfrak p}=(1-x)^{-1}(1-y)^{-1}\prod_i(1+w_i),\qquad
 R_{\mathfrak p}=1+x+y+x^2+xy+y^2+\sum_iw_i.
\]
Thus the restricted series allows a total ordinary valuation at most
two and permits at most one mark, disjoint from both ordinary positions.

The identities $R_{\mathfrak p}=(R_{\mathfrak p}/U_{\mathfrak p})U_{\mathfrak p}$
and $U_{\mathfrak p}=(U_{\mathfrak p}/R_{\mathfrak p})R_{\mathfrak p}$
are formal power series identities. In both kernels the unmarked part
starts in degree three beyond its constant. All nonconstant terms
containing a mark have total degree at least two.

In the absolute central norm, $|x|,|y|\le(\N\mathfrak p)^{-1/2}$
and $|w_i|\ll(\N\mathfrak p)^{-1/2}$ on its annulus. The unmarked inverse
is expanded geometrically after a fixed small-prime cutoff. For each
newly excluded prime extract both ordinary valuations, retaining the
literal character scalar on the parameter and dividing matched scales by
the same norm powers. Their total central mass is at most
$\prod_{\mathfrak p\ {\rm newly\ excluded}}(1-(\N\mathfrak p)^{-1/2})^{-2}$.

The marked inverse is a finite
nilpotent expansion. Every live prime interval of fixed
positive width eventually lies above the cutoff, so the
geometric majorants there are uniform. If
$m_{\mathfrak p}$ factors are active at $\mathfrak p$, the absolute local
mass of either kernel is therefore
\[
 1+O\bigl((\N\mathfrak p)^{-3/2}
             +m_{\mathfrak p}^2(\N\mathfrak p)^{-1}\bigr).
\]
Here the constants may depend on the fixed coefficient bounds and the
finite factor list. The second term has bounded sum, by
$m_{\mathfrak p}^2\le (\#\text{prime factors in the original product})m_{\mathfrak p}$ and
$\sum_{\mathfrak p\text{ in one pool}}(\N\mathfrak p)^{-1}\ll_F1$.

The ordinary sum converges absolutely. The finite excluded set is
retained as its actual deletion or bounded local factors.

After coefficient extraction, a monomial fixes some of the original
factors and shifts each ordinary coordinate by its own ideal factor.
These shifts divide the scales of the two arms by the same respective
norms. Their Mellin weights retain the central normalization and the
original height in each coordinate. The common character factor on the
extracted ideals has modulus at most one, including its literal zeros.
Extra zero restrictions are imposed before the local identities, or expanded
exactly by M\"obius inversion, with divisor sums bounded by $U^\eps$. Thus the
common prime coefficients or natural zeros do not require enlarging the
local support. Minkowski's inequality with the above absolute masses
completes both comparisons.
\end{proof}

We first establish the short reference for unrestricted products.
In its short fourth, positive parameter restrictions may be suppressed
before Poisson. The column restrictions, including natural zeros, stay
in the finite coefficients. The short reference for cube-free
products then follows from the kernel $R_{\mathfrak p}/U_{\mathfrak p}$
of Lemma~\ref{lem:nov-cubefree}: all remaining ordinary scales
decrease. For the main moment, apply the opposite kernel
$U_{\mathfrak p}/R_{\mathfrak p}$ first. On each resulting
cube-free family, use the short reference if one ordinary
scale is at most $U^{\ell_{\mathrm{ref}}}$. Otherwise form
a new reference of the same scale product, with minimum scale
$U^{\ell_{\mathrm{ref}}}$. Thus the lower bound on the four
scales starts at the cube-free root of each signed correlation.

\begin{proposition}[The regular moment in the second correlation]\label{prop:nov-packing}
Let $u>0$ be the prescribed width of the selected prime product, with
rounding error $O(\eta)$, and put $H_0=1-6u$. Suppose the regular
second moments from the original rectangle, with the shortened
scales and the remaining prime products, satisfy
\begin{equation}\label{eq:nov-packing-terminal}
 \mathcal L(M)\ll_\eps
 U^{M+u-\rho+(5/6)(H_0-M)_++\eps},\qquad 0<\rho\le u.
\end{equation}
Here the norm of the parameter is at most $O(U^M)$. Assume the
strict modulus inequality of Subsection~\ref{subsec:nov-reference-width}
for the short reference.

The constants are uniform for bounded test seminorms and have
polynomial dependence on the independent heights. If selection
exhausts the prime factors, use the unmarked estimate. The two
regular parts of the signed correlation then satisfy the required
bounds. For the fixed inducing characters and the zero frequencies
it suffices that
\begin{equation}\label{eq:nov-packing-gaps}
 A+3u<\frac56+\ell_{\mathrm{ref}},\qquad A+4u<1,\qquad 6u<1.
\end{equation}
Here the centered estimate of Theorem~\ref{thm:reference} is used with
$\delta\ge1/2$. Lemma~\ref{lem:nov-cubefree} supplies both cube-free restorations,
with the same fixed unit and ray classes.
\end{proposition}

\begin{proof}
Use the positive lift of \cite[Lemma~12.1]{NF3} and integrate
over the compact norm-one quotient before applying Poisson summation.
After restoring the cube-free condition, use the actual scales
and the retained prime factors in each signed difference.
Let $U^A$ be the dyadic scale of the full product in that difference,
bounded by the original length. Compact support and equality of
the scale products put the two terms in a common annulus. The strict inequalities
\eqref{eq:nov-packing-gaps} persist under this shortening.

The first complete-product formula is \cite[(12.2)]{NF3}. Write
$C,D$ for the complete common parts of the two column moduli,
$c=\log_U\N C$, $d=\log_U\N D$, and $p$ for their common radical
width. Let $r$ be the squarefree product of the primes where the two
valuations differ, and $e$ the divisor in the common complementary
coprimality expansion. Put $q=\log_U\N(er)$. The retained first
frequency has width
\[
 k_1=2A-c-d+q-1-t,\qquad t\ge-O(\eta),
\]
where the loss includes the logarithmic dyadic enlargements and the
fixed cutoff padding. Complete the squarefree M\"obius expansion before positivity.

The artificial divisor occurs through its M\"obius sign and
one divisibility indicator in each column. Apply Cauchy's
inequality jointly in this divisor and the nonzero first
frequency after the common kernel separation. Each resulting
squared norm carries the divisor with weight one.

Let $\xi_r$ denote the actual primitive common quotient character.
By the CRT in \cite[(12.2)]{NF3}, the additional column factors on the
left and right are respectively
$\chi_I(er)\xi_r(I)$ and $\chi_I(er)\overline{\xi_r(I)}$. On supported
columns these are $\chi_I(V_C)$ and $\chi_I(V_D)$, where the exponents
at a prime of $r$ are $(1+i-j)\bmod6$ and $(1+j-i)\bmod6$ for the
left and right common valuations $i,j\in\{1,2\}$. Both include the
$e$-part. Thus active pairs $(2,1),(1,2)$ have exponents $(2,0),(0,2)$
and
\begin{equation}\label{eq:nov-packing-first}
 q_C:=\log_U\N V_C=q+c-d,\qquad
 q_D:=\log_U\N V_D=q+d-c.
\end{equation}
The exponent-zero primes remain genuine natural holes on the corresponding
columns. All products on supported columns use symmetric reciprocity
with the finite unit character of the frequency included. The
presentation on the supported ideals and its packed presentation have
the same primitive inducing character after common finite deletions.

In each first Cauchy norm separately, allocate its common factor
among the two ordinary positions and the marked positions. There are
divisor-many genuine allocations. Select a complete subproduct of
the factors common to that signed pair of actual width $u'=u+O(\eta)$, or take all of
them at exhaustion. For a selected tuple of ideal product $\Delta$,
CRT gives the fourth-power Gauss shift on the whole residual column,
with its fixed finite unit characters. This is the tame identity
$\mathcal G(\Delta I,h)=\mathcal G(\Delta,h)\mathcal G(I,\Delta^4h)$
on $(I,\Delta)=1$, using allowed generators. Indeed the CRT cross
factor is $\chi_I(\Delta)^2$ and the fourth-power frequency shift
contributes $\overline{\chi_I(\Delta)}^4=\chi_I(\Delta)^2$ on units.

On the original forbidden locus the transferred Gauss factor is zero:
a prime of $\Delta$ dividing the residual cube-free column has
modulus valuation one or two, whereas its shifted frequency valuation
is at least four. Only the genuine supported assignments are used
before this identity. The residual divisor is obtained by removing the
primes of $\Delta$ from the first squarefree divisor. For fixed extracted tuple and retained divisor, the original divisor
has at most $2^{\#\{\text{selected prime factors}\}}$ preimages.

In the first bridge the central factor $1/\sqrt{\N I}$ on the full
column contributes $1/\sqrt{\N\Delta}$ to each extracted tuple. The
sum of the squared extracted coefficients is $U^{O(\eps)}$ by the
fixed prime-position counting bounds. Its remaining frequency is
$\Delta^4h$. At any nonzero resulting frequency the number of possible
selected tuples is divisor-many, because each selected prime divides
its exterior ideal. The positive sum over the residual divisors may now
be enlarged to contain every squarefree divisor needed in the next
correlation. In the filled case the new product cap and raised frequency
bound on the $C$-side have logarithms
\[
 a=A-c-u'+O(\eta),\qquad
 k=k_1+4u'+O(\eta),\qquad X=U^a,\quad K=U^k.
\]
Here $X$ is the scale of the actual residual product annulus.

At a shorter root fix its actual $A$ before the first correlation
and use this $A$ in both $k_1$ and $a$. The compact factors and
dyadic roundings contribute only $O(\eta)$ to the exponents.

For the second Poisson step, retain first the two actual product norms
$\N I_1,\N I_2\asymp X$ (after absorbing the frozen extracted divisors into the
scales). The bridge from the two factors $1/\sqrt{\N I_i}$ and finite
Fourier inversion has scalar $K/(\N I_1\N I_2)$ multiplying
$\mathcal F(I_1,I_2;j)$ of \cite[Lemma~12.10]{NF3}. Before imposing the
last M\"obius restriction, use that lemma on the genuine coprime
residual pairs. In the nonzero correlation, unequal common
multiplicities vanish since the full columns are cube-free. The two
second common ideals therefore equal one ideal $G$. Write $A_2=G B_2$,
where $B_2$ is the squarefree product of the common primes at which the
frequency divided by $G$ is a nonunit. The parameter has $j=A_2z$ on this
partition, and $|\mathcal F(G,G;j)|\le \N G$. The auxiliary divisor appears
in both full product moduli. On their genuine coprime residual locus
this restricts the auxiliary divisor to the squarefree divisors of $G$,
giving the multiplicity $\rho(G)=2^{\omega(G)}$ after the first Cauchy
inequality.

In either side the phase on the residual ideal is now exactly
$\chi_I(V_C j)$, up to the fixed character and the finite unit characters. Apply
the injection $y=V_C A_2z$, with the sublattice and natural holes retained.
For the right first side use $V_D$ and its own ball. There is no change
of real measure in this discrete substitution. For example with a radial
weight the parameter factor after substitution is
$\mathbf1_{V_C A_2\mid y}\Phi(\N y/(\N(V_C A_2)K_z))$, where $K_z$ is
the corresponding divided-frequency scale. The kernel has the same
norm argument $K\N y/(\N V_C\N I_1\N I_2)$ on a first-side dyadic class. The
common logarithmic Fourier measures of \cite[Section~12 and the
appendix on weighted moment estimates]{NF3} apply to the same compact
norm-one integral and the full parameter and column norm variables. The
fixed ratio dilations are absorbed with their actual norm phases, so
both arms still have their original two independent heights in the tests.

At each Fourier point the two signed residual coefficients retain the
same equal-product subtraction. The padded positive parameter envelope has
exponent at most
\begin{equation}\label{eq:nov-packing-radius}
 M=2a-k+q_C+O(\eta)=1+t-6u'+O(\eta).
\end{equation}
The permissible lower endpoint is $M\ge H_0-O(\eta)$ in the filled case.
We use the actual dyadic radius and may increase it to the right side
of \eqref{eq:nov-packing-radius} under a common positive majorant.

Extend the genuine second CRT expression to artificial noncoprime
residual pairs with its full norm kernel. Insert the complete
M\"obius sum over a second squarefree divisor $D_2$ before splitting
the sides. The residual columns retain their coprimality to $G$,
so $(D_2,G)=1$. In each side the assigned divisors of the two columns
therefore remove norm at least $\N G\N D_2$. Central normalization
in each ordinary shortening supplies the inverse square root of
the extracted norm. A fixed prime position has squared mass
$O(1/\N\mathfrak p)$ for its fixed supplying prime. Thus the squared
sum in one block is bounded, on regular parameters after separating
its two arms, by a positive combination of shortened centrally
normalized sums with total mass
\[
 U^{O(\eps)}\frac{X}{\N G\N D_2}.
\]
This uses the forward expansion of Lemma~\ref{lem:nov-cubefree}. The terms with only ordinary factors start in degree
three, so their central absolute masses have a summable Euler product.
Terms involving original marked positions are summed on those positions;
a coincidence uses at least two factors of $P_i^{-1/2}$ on its one prime.

The exact common-hole expansions shorten the actual ideal sums and
have total weight $O(U^\eps)$. Bounded and empty coordinates retain their stated
annular supports. Each normalized sum therefore uses an original or
reference pair with componentwise shortenings and a surviving subproduct.

Multiplying by the second scalar $K\N G/X^2$ leaves $K/X$ times the
index weight $\rho(G)/\N D_2$. At each nonzero packed parameter, both $A_2$ and
$G$ divide its exterior ideal. For a fixed dyadic class and $D_2$, the possible
pairs $(G,A_2)$ and their unit classes are divisor-many. In particular
\begin{equation}\label{eq:nov-packing-fiber}
 \sum_{\mathrm{indices\ at}\ y}\frac{\rho(G)}{\N D_2}
 \ll_F \tau_F((y))^3
         \sum_{\N D_2\ll U^C}\frac1{\N D_2}\ll_{F,\eps}U^\eps .
\end{equation}
The reciprocal weight is retained also when $D_2\nmid y$.

To use the bound for indices at a fixed $y$, first open any
remaining coprimality restrictions that depend on the divisor data.
Their exact divisor expansions shorten the ordinary scales,
fix any selected prime factors, and give bounded parameter scalars
and total absolute mass $U^{O(\eps)}$ per index.
These operations retain the natural zeros of the character
on the surviving variables. Weighted Cauchy in these expansions
incurs another factor $U^{O(\eps)}$ and preserves the harmonic
weight $\rho(G)/\N D_2$. Partition the surviving scale
parameters into dyadic intervals, numbering $O(\log U)$ in each scale, and the prime
subproducts and finite anchors into fixed finite families.

For an ordinary scale $X=X_0\lambda$ in one such interval
with $1\le\lambda\le2$, put $x=\N\mathfrak a/X_0$.
If $V(t)=W(t)t^{iv}$, introduce a fixed smooth
$\Omega$ equal to one on the union of the resulting compact
supports. Then
\[
 X^{-1/2}V(\N\mathfrak a/X)
 =X_0^{-1/2}\Omega(x)x^{iv}
   \int_{\mathbb R} \widehat{W_{\log}}(\tau)
        \lambda^{-1/2-i(v+\tau)}x^{i\tau}\,d\tau .
\]
Here $W_{\log}(t)=W(e^t)$ and the Fourier measure has its fixed
normalization. An identical separation is made in the other
coordinate. For fixed Fourier variables the normalized tests
and the character $\chi_\bullet(y)$ are now common to the
indices in a dyadic interval. Twists already present in the whole-product
kernels are included in the common Mellin measure and use the
same inverse-norm dilation in the two signed arms.

The factors depending on $\lambda$ have modulus at most one.
Cauchy's inequality with the absolute Fourier measure produces
a positive integral of squared moments with common tests.
The index bound \eqref{eq:nov-packing-fiber} can therefore be
inserted at each $y$ inside that integral. Rapid decay of the
fixed logarithmic transforms integrates the polynomial
seminorm and height factors. Neither a count of polynomially
many shortened scales nor a sum of their separate moment
bounds is needed. Use this positive argument for regular
parameters. On the fixed-inducing classes keep the signed difference
through the same extractions and use the centered estimate
before taking absolute values.

On a regular reference arm one coordinate remains at most
$U^{\ell_{\mathrm{ref}}}$ after every shortening. Its positive moment
on the full packed ball is $O(U^{M+\eps})$ by the short fourth of
Subsection~\ref{subsec:nov-reference-width}, since $M\ge H_0-O(\eta)$
and the surviving prime width is at most the original $W$.
For an original arm each coordinate remains below its own nominal
cap. The ordered inequalities use these indexed caps, with the
stated clamping for the earlier moments, even when the ratio of the
actual shortened coordinates is larger.

By \eqref{eq:nov-packing-terminal}, the regular side is at most
\[
 U^{k-a+M+u'-\rho+O(\eta+\eps)}=U^{A-c+q_C-\rho+O(\eta+\eps)}.
\]
The unmarked branch at exhaustion uses exponent $M$, and the side
allowance has a margin of $u'$.
For the fixed-inducing side, center each signed difference before
forming its positive square. Freeze the same remaining mark tuple
in both arms and apply Theorem~\ref{thm:reference} with its actual
local restrictions. Sum the tuples by absolute coefficients and
annular prime counts. Their lengths are already included in $X$.

If $L_f$ is the pre-extraction minimum scale and $D$ is the full
extracted norm, the square before normalization is
$\ll U^\eps X^2D^{-2}\max(1,L_f/D)^{-2\delta}$. For
$D\ge\N G\N D_2$ and $2\delta\ge1$ this is at most
$U^\eps X^2/(\N G\N D_2\max(1,L_f))$. The parameter count for a finite
inducing character is $O(U^{M/6+\eps})$, from its prescribed exterior
valuations modulo six and the finite unit classes. Thus the fixed side
has exponent at most
$k+M/6-(\ell_{\mathrm{ref}}-c)_++O(\eta+\eps)$. Its excess over
$a+q_C+u'$ is bounded by $A+3u'-5/6-\ell_{\mathrm{ref}}+O(\eta+\eps)$.

At the second origin the exact correlation is supported on $I_1=I_2=I$,
with value $\varphi(I)\le\N I$. At frequency zero, the number of squarefree divisors is $\rho(I)$ and the squared column mass on $\N I\asymp X$ is
$O(XU^\eps)$ by the ideal-divisor bound. The volume factor at this origin is the compact quotient
integral $O(K)$. The resulting $O(KU^\eps)$ fits the side
allowance by $A+4u<1$ and \eqref{eq:nov-packing-radius}.
The first origin is diagonal for cube-free columns and is
$O(U^{1+\eps})$. A positive enlargement in the raised
frequency may include zero. The normalized Gauss sum
$\mathcal G(I,0)$ vanishes for nonunit cube-free $I$;
the unit column has bounded support. The omitted dyadic frequency ranges are estimated on
the original genuine supports by the rapid decay of the norm kernel.

At both steps all column, divisor and modulus caps are polynomial. A
fixed high derivative order bounds these counts and the remaining
infinite dual tail by ideal counting. No zero term is assigned to the
nonzero divisor fibers.

The resulting two first-side allowances have exponents
$A-c+q_C$ and $A-d+q_D$. With $R_1=\log_U\N r$ and
$E_1=\log_U\N e$, the original first scalar and the single common
family count then give total exponent
\[
 1-A-R_1/2-E_1+p
 +\tfrac12(2A-c-d+q_C+q_D)
 =1+p-(c+d)/2+R_1/2\le1,
\]
since $c+d\ge2p+R_1$ prime by prime. This accounts for the two
orientations independently. The inverse cube-free and short-reference
restorations of the initial signed comparison use their actual fixed
local coefficients and the original parameter exclusion.
\end{proof}

\begin{remark}[A further displayed factor]\label{rem:nov-packing-displayed}
A root with parameter width $m$ and an additional common Kummer factor
$\chi_I(A_*)$ can use the same calculation with its actual retained
ideal-norm width $q_*=\log_U\N A_*$. The first frequency cutoff is
$2A-c-d+R_1+E_1-m+O(\eta)$, since $A_*$ is a column character
in that Poisson step. The packed radius on the left becomes
$2a-k+q_C+q_*=m+q_*+t-6u'+O(\eta)$, and the first allowance becomes
$m+q_*$. Use $U^{m+q_*}$ as the scale in the preceding moment bounds. A common pure coprimality restriction may instead be opened
before grouping the parameters by Möbius inversion. This shortens
the lengths and gives total weight $O(U^\eps)$. For a displayed radical allowance $q$, a root of
the former kind needs $q_*\le q$ or a separately proved packing that
bounds its active higher powers. The norm of a radical alone does not
bound $\N A_*$ in this calculation.
\end{remark}

\subsection{Disjoint refinement of a repeated prime factor}
\label{subsec:nov-disjoint-refinement}

In this subsection we separate repeated prime sums into disjoint prime sets.
The construction is used in Subsection~\ref{subsec:nov-p1-field} for the
inverse count.

The amplified short inverse count uses several copies of one
actual prime factor. Distinct copies can be replaced by
disjoint sublists of its own annulus. The refinement preserves
the prime estimates after either Poisson transformation.

\begin{lemma}[Prime lists with bounded discrepancy]
\label{lem:nov-prime-refinement}
Fix the field, a bound $U^C$ on the norms of the moving
conductors and excluded ideals, and a finite depth and
branching number. Exterior prime ideals admit a fixed
partition by the leaves of a tree with these parameters.
For each node of density $b$ and each original prime factor
$Q$ at norm scale $P$, its restriction $Q_b$ to that node
satisfies
\begin{equation}\label{eq:nov-prime-discrepancy}
 Q_b(\lambda)=bQ(\lambda)+O((\log U)^2)
\end{equation}
uniformly for the finite prime characters and coprimality restrictions in the prescribed norm range. The implied factor includes the supremum and first variation
of the compact norm test. Norm twists of polynomial height
are allowed. Its constants may depend
on the fixed tree. A descendant subset of relative density $b'$ therefore
satisfies $Q_{bb'}=b'Q_b+O((\log U)^2)$.
\end{lemma}

\begin{proof}
At each prime choose the successive parts independently and uniformly, with equal branching. At a fixed node the centered
indicator has mean zero and modulus at most one. In a norm
annulus of scale $P$ there are $O_F(P)$ eligible prime ideals.
For a fixed interval endpoint, finite ray character and
fixed exclusion, the unnormalized centered sum is
$O_F(P^{1/2}(\log U)^2)$ outside an event of probability
$O(\exp(-c(\log U)^4))$, by the bounded-variables inequality
applied to its real and imaginary parts.

Use dyadic $U$, dyadic annuli up to $U^C$, and all initial segments
of the primes ordered by norm in each annulus. Primes with equal
norm are placed together at an endpoint. The number
of finite ray characters of conductor norm at most $U^C$ is
polynomial in $U$ by the ray class number bound. The number
of ideals and allowed restrictions is also polynomial. For a norm
twist $\N\mathfrak p^{it}$ with $|t|\le U^C$, include a grid
of spacing $U^{-C_1}$ with $C_1>C+2$. Differentiation in $t$
gives an unnormalized error at most
$O_F(P\log U\,U^{-C_1})$ between grid points. The union
over the fixed tree and these tests has summable exceptional
probability. Thus a single choice of partition works at all
sufficiently large dyadic $U$. Subtraction gives subintervals.
Partial summation gives the smooth intervals with their first
variation. Finite coefficient combinations, central
normalization and dyadic enlargement of $U$ give
\eqref{eq:nov-prime-discrepancy}.
\end{proof}

The complete sums before refinement are called the parent
sums. Refinement does not change their norm scales.

\begin{lemma}[Coefficient-two estimate on the refined lists]
\label{lem:nov-refined-native}
The ordinary mixed estimate of \cite[Theorem~2]{Gao} holds
for products of disjoint refined lists from
Lemma~\ref{lem:nov-prime-refinement}. The same is true of
the finite-order coefficient-two estimate of \cite{LiuB2}.
The lengths are those of the parent annuli, with the same
height and restriction conventions.
\end{lemma}

\begin{proof}
Run the two initial inductions in \cite{LiuB2,Gao} with
the actual coefficients
$b_i(\mathfrak p)1_{\mathrm{color}(\mathfrak p)\in A_i}$,
where $A_i$ is its node. We verify the coefficient uses in
these inductions.

\emph{Coefficient identities.}
The convolution of the two ordinary factors and the gcd
allocation in \cite[Lemma~1]{Gao} involve prime weights
only at the actual primes of a marked tuple. Distinct
positions still have disjoint prime lists, so their tuples
are injective even when their norm scales agree. First and
second common divisors, upper and lower Gauss valuations,
correction factors and pure coprimality restrictions are
local at these primes. They are unchanged when each
coefficient is multiplied by its color indicator. A
consumed position contributes its actual scalar. A live
position retains its indicator. Fourier separation is of
the norm tests, so the indicator does not enter their
derivatives or common measure. In the unitary case the
two fixed ordinary character factors are extracted
separately as in \cite{Gao}.

\emph{Positive and signed bounds.}
The selected operator and complete Gauss estimates of
\cite[Theorem~3.10 and Lemma~4.5]{LiuB2} work with arbitrary
common ideal coefficients and their divisor square-mass
bounds. Each restricted prime weight still has bounded
modulus. Fiber multiplicity is bounded by the same divisor
power because tuples are injective and indexed by ideals.
The high-amplitude term with a proper selected block uses
the pointwise bound on the retained prime factors, as
distinguished in \cite[Theorem~3.13]{LiuB2} from the
estimate for the whole product. The unmarked two-factor mean,
the Gauss estimate for small parameters with its natural zeros,
and the fixed-inducing ordinary estimate use bounded local
coefficients. The signed comparison and its exceptional
part have the same prime coefficients in both rectangles
before taking absolute values. The auxiliary prime average retains its
complete set of primes and excludes the original marked intervals.

\emph{Prime upper bounds.}
For each live position \eqref{eq:nov-prime-discrepancy}
compares it to the complete Hecke-compatible sum with the
same finite twists, restriction and norm interval. Thus the squared
prime exponent $\kappa_1$ of \cite[Lemma~12.7]{NF3} holds
for each refined factor with an additional factor $U^\eps$. The
estimates for the whole product and its proper subproducts use the
coefficients of the refined sums. Both bounds defining an amplitude
interval refer to those same sums.

The complete comparison supplies only the prime upper bounds
and the buffered zero-band upper bound. This supplies the small-width pointwise stripping,
the sixth-power block-selected bound, and the final
stripping from coefficient $L>2$ to coefficient two. The
ordering and removal of low-amplitude factors use their
actual amplitudes. The length inequalities depend on the
norms of the primes and on the sum of their widths. The
disjointness of the original intervals is used through the
injectivity and coprimality of the marked tuples, both of
which hold for the refined lists.

At zero prime width the earlier estimate is the same
unmarked theorem. These coefficient, signed and pointwise
bounds supply the coefficient-three and finite
coefficient-two inductions of \cite{LiuB2,Gao}. The
discrepancy loss is absorbed in the original prime loss.
\end{proof}

\begin{proposition}[Repeated factors in the short count]
\label{prop:nov-refined-short}
The paired inverse and ordered inductions extend to
disjoint refined lists. On a large-response class the
short inverse count can use an amplified original factor
at its original norm scale. Its moment input uses
disjoint refined lists at the same total width.
\end{proposition}

\begin{proof}
If $Q$ has fixed positive squared response slope $e$,
then $|Q|\gg P^{e/2-o(1)}$. Choose distinct subsets
for the required copies, with a branching number at
least that large. By \eqref{eq:nov-prime-discrepancy}
the sum on each subset has modulus at least $c|Q|$ on the class.
Their normalized product gives the same exponent as
the copies. The width is shortened by at most one
parent width. If a previous count used a refined factor,
use its descendants. The number of repetitions and the
depth of refinements in a fixed finite construction are
finite. Fix the tree once the finite width list is fixed,
before taking amplitude classes.

Hu's marked inverse base \cite[Theorem~4.1]{Hu} allows
disjoint prime lists in the same annulus and arbitrary
bounded coefficients. The balanced ordinary base uses
Lemma~\ref{lem:nov-refined-native}. In each later inverse
stage the first canonical reduction, selection, Poisson
summation and restoration of natural zeros use injective
tuples and bounded scalar extraction. They preserve the
color of each live position. In the variable-length
detector compare a colored factor to its complete parent
by \eqref{eq:nov-prime-discrepancy}. The parent's buffered
character maximum still bounds its slope with the original
bin losses. The short inverse sum uses the earlier
inverse stages. For the other short estimate use $S_{m'}^2Q_K$
with equal ordinary lengths and a complete subproduct of
the refined positions. This uses the earlier balanced
ordered estimate on disjoint refined lists. The long
count is unmarked.

For the ordered side the two signed correlations have
the same bounded local coefficients and natural zeros as
in Proposition~\ref{prop:nov-packing}. The earlier
ordered estimate in the low branch and the same-zero
ordinary substitution inherit the actual lists. The short
inverse comparison uses the refinement just proved. The
auxiliary ordinary fourth uses a genuine subproduct and
Lemma~\ref{lem:nov-refined-native}. The peripheral
coefficient-two and unmarked estimates apply as before.

Thus the inverse and ordered stages close together on the
refined lists in the same order as on the original lists.
\end{proof}

For a list of overlapping original factors, assign distinct
subsets at the root to its different positions.
By \eqref{eq:nov-prime-discrepancy} each full factor is the
corresponding refined factor divided by its fixed density,
plus an error $O(U^\eps)$ with the stated test bounds.
Expand this identity in the original product and use Cauchy's
inequality over its finitely many terms. Every surviving
subproduct has disjoint refined lists and no larger width.

The same estimates therefore hold for the full original
factors, with an additional factor $U^\eps$.

\subsection{The ordered moment over number fields}
\label{subsec:nov-p1-field}

In this subsection we prove the ordered moment using
Subsections~\ref{subsec:nov-source}--\ref{subsec:nov-disjoint-refinement}.

For a number field $F\supset\mu_{12}$ fix the conventions for exterior ideals and unit classes of Subsection~\ref{subsec:nov-packing}. The root has a single
natural moving parameter $k$, with no separately displayed moving
Kummer factor. Common pure coprimality restrictions with polynomial
norm bounds may be removed by the exact divisor identities used above.
Write the two ordinary factors with the same moving sextic orientation.
For unitary inputs, their fixed anchors lie in $\{1,\psi\}$, up to the
fixed finite ray characters and independent norm modes. Whole
conjugation gives the equivalent orientation with anchors in
$\{1,\overline\psi\}$. The actual prime character in every factor is the
finite one, with coefficients as in the unitary pairing of \cite{Marked}.
All stars refer to the finite inducing-character exclusions in
this paired family. Where the curved anchor improvement is used we work
in the contradiction regime $\beta_\omega\ge51/100$ of \cite[\S9]{MarkedV2}.
Here $\beta_\omega$ is the zero supremum, with lower bound $1/2$,
over $\{\theta\omega^j(\N_F\cdot)^{it}:j=-1,0,1,\ \theta\text{
 finite order},\ t\in\mathbb R\}$ for the fixed target $\omega$.
A zero of the target beyond any boundary proved below puts
the working family in this regime.

The fixed-anchor unitary families and the finite numerator needed
by the detector are contained in the oriented paired class.

\begin{theorem}[The ordered ordinary source over number fields]
\label{thm:nov-p1-field}
Let $z\le n\le1.20z$ and $z\le0.3888$. At every strict prime width
below
\[
 W_f(n,z)=\frac{1-n-z}{2}+f(z),
\]
the starred ordinary second moment is $O_\eps(U^{1+\eps})$, with the common
finite seminorm dependence and polynomial factors in the independent
heights. The claim allows componentwise shortenings, all original factor
subproducts and the first normalized log tests. The following choices
are valid:
\begin{itemize}
\item For $z\ge0.369$, take $f=F$ of (P1) in \cite{Cycle}, using the
  curved width in \cite{MarkedV2} in the stated contradiction regime.
\item For $z\ge0.369$, take $f=(977/1000)F$ unconditionally for finite-order
  anchors and their norm twists.
\item For the initial width functions $f_{\rm n}$ and $f_{\rm n}^{+}$ of
  \eqref{eq:native-profiles}, take their respective lower endpoints
  $0.366$ and $0.369$. The assertion is unconditional in the paired family with common $\overline{\chi_\bullet(k)}$ orientation and
  Hu's oriented choice of $\psi$.
\end{itemize}
\end{theorem}

\begin{proof}
For $f=\lambda F$ take $u=3\cdot10^{-6}$ and
$\rho=2\cdot10^{-11}$. For the two initial polynomials take $u$ and
$\rho/u$ sufficiently small and positive, as specified below.
In all cases put $H_0=1-6u$ and $Y=0.3888$. For $F$ write $a=0.3735$
for the seam.
Use descending intervals with upper endpoints $Y H_0^j$. At a shared
endpoint use the earlier completed interval. On $[Y,Y/H_0]$ the
continued cubic $f$ is nonpositive, so the initial coefficient-two
estimate starts the induction. At a fixed stage choose the factor mesh,
strict decrements and the finite width and ratio covers before the
arithmetic data. The induction stops when its intervals cover
the specified interval for $z$.

Apply Proposition~\ref{prop:nov-packing}. For a filled selection the
target on a regular sixth-power-free core of actual dyadic radius
$U^V$ is the exponent
\begin{equation}\label{eq:nov-regular-claim}
 V+u-\rho+\frac56(H_0-V)_+ .
\end{equation}
The kernel and the first selected tuple supply a live prime width at
most $L=W_f(n,z)-u$, up to the preassigned mesh. The reference and origin conditions follow from
$W_f<0.137$, $n+z+W_f\le0.92768$ and the short cap
\eqref{eq:adaptive-reference}. Both inequalities in
\eqref{eq:nov-packing-gaps} involving $A$ are strict. The use of the smaller
actual dyadic core radius in \eqref{eq:nov-regular-claim} is legitimate:
$V+(5/6)(H_0-V)_+$ increases with $V$. Complementary factor restoration and the
complementary factor bound of Proposition~\ref{prop:nov-selected} and its proof
then give \eqref{eq:nov-packing-terminal}. In particular the detector
below is used on a dyadic interval for the sixth-power-free part,
with $\log_U\N k=V+o(1)$.

Fix the finite union of the parameter's two ordinary character dictionaries
and of the prime projectors, together with their actual height intervals
and their conjugates. The buffered maximum in the variable-length
detector, \textup{(D1)--(D2)} of \cite{MarkedV2}, bounds both ordinary
factors on the same zero band. Use the moment inputs below for the
counts.
After partitioning by the original factor with largest squared response,
write its slope as $e$. The zero slope satisfies $e\le\nu\le3/4$ with
the allocated bin errors. If the large-response branch is used, then
$e>0.37$ and the maximum is attained at a zero, rather than at the
detector floor. At each fixed cutoff the inverse and ordinary detecting sums
are supplied at that zero. Their lengths in units of $V$ satisfy
$r'+m'\ge T-o(1)$, $r'\le T+o(1)$, $m'\le1/2+o(1)$, and their squared
sizes are at least $U^{V\nu r'-o(1)}$ and $U^{V\nu m'-o(1)}$.

The earlier detector proof applies with $T$ in the compact interval
$[1.09,1.18]$ containing all cutoffs below. Its shifts use the actual normalized
conductor cap and the strict taper gap. Prime holes from a fixed
complementary factor remove only $O(\log U)$ primes. They change a factor of positive
width $w$ by $O(U^{-w/2}\log U)$, so on this large-response branch
its lower response also holds for the clean canonical factor. Each
ordinary hole is opened separately by the centrally normalized
M\"obius identity. The detector inverse is used with its own fixed
deleted base. A whole ordinary sum after conjugation has an
anchor in the same pair $\{1,\psi\}$ (or in the whole conjugate pair),
with its own finite ray, phase, height and test.

For an inverse with length at least one, the long inverse deficit is
$D_l=5/6-(5/6-\nu)T$. Use the sixth-power amplified inverse estimate of
\cite{NF3} in finite order. In the unitary case orient $\psi$
by choosing it or its conjugate before constructing the detector,
so that its angular vector differs from the theta vector of
\cite[Section~3]{Hu}. The finite
anchor has angular vector zero. For Hu's paired characters, whole
conjugation of the finite numerator puts both factors in the
$\overline{\chi_\bullet(k)}$ orientation, with anchors $1$ and $\psi$.

The complete CRT identity of \cite[Lemma~12.10]{NF3} gives
$\chi_I(j)$ and $\overline{\chi_J(-j)}$ in the two correlation
columns. Since $\chi_J(-1)=1$, taking the entire conjugated second
factor inside its absolute value makes their signs agree. The unit
and reciprocity factors belong to the fixed finite dictionary.
Reversing the common moving orientation conjugates the entire
presentation and the theta coefficient together. Thus the detecting sum
chosen from the union, including its whole conjugate if necessary,
can be written in Hu's initial pair. This applies after
componentwise shortenings and reordering. The short marked and
unmarked inputs use the same oriented family for every choice
of the ordinary test function. For the long inverse count, use Hu's
unmarked inverse estimate in the sixth-power lifting of
\cite[\S8]{MarkedV2}. At a fixed sixth-power complementary factor the
reciprocal divisor expansion retains the literal deleted Euler
factors. It shortens the inverse block and keeps the same
oriented character, so this lifting also applies when the short
width is the curved one.

For an inverse of length between
$r_0$ and one the deficit is at least $D_i=\nu r_0+e q(r_0)$.
The short inverse width is
\[
 q(r)=\frac{1-r}{2}+g(r).
\]
For $\lambda=1$, use the lower tangent $0.05805911-0.07599620r$
below $3/4$, the marked-anchor curve $G(r)$ of \cite{MarkedV2} from
$3/4$ to $7/9$, and the initial continuation $g=0$ above $7/9$.
The tangent is a strict lower bound for $G$ on the needed compact
range by convexity and its tangent at the contact. On each compact
range below $7/9$ take the finite curved-width construction with
fixed strict widths. The initial continuation also supplies
arbitrarily small intervals near the endpoints. For
$\lambda=977/1000$, use the unconditional one-stage line of
\cite{Marked},
\[
 g(r)=\frac{13047}{460859}\left(1-\frac{r}{191/250}\right)_+,
 \qquad r\ge37/50.
\]
All cutoffs tested below are strictly above $37/50$ in this case.
Both initial polynomials use $g=0$ throughout.

The short-inverse deficit increases on both sides of every seam. The
usual limiting unmarked collar at length one is estimated by the amplified
bound. The deficit bound uses the same maximal original factor repeated
within the actual inverse width, with the small finite coincidence and
rounding losses allowed by the earlier moment estimates. The remaining
case $r'<r_0$ forces an ordinary sum with length $m'\ge m_0-o(1)$,
where $T=r_0+m_0$. Thus these three alternatives concern one pair at
one zero.

For $f=\lambda F$ we give the directed finite comparisons. On a closed length cell
$[b_0,b]$ of width $1/200000$, let
\[
 B=\max_{z\in[b_0,b]}\{2u+f(z)-H_0 f(z/H_0)\},\qquad
 C=\frac14+\frac b2+f(b)+\frac u2 .
\]
In $B$ use the continued cubic in the starting strip as a conservative
bound. The maximum is attained at an endpoint or at $H_0a$, if it
belongs to the cell. On a common convex piece the bracket is
decreasing. Across the seam the left and right derivatives give a
positive derivative, so no additional interior point is required.
Round $(u-3\rho)/B$ down to denominator $10^{12}$ and cap it at $3/4$.
Write the result as $k$. The low formula \eqref{eq:nov-low-source}
bounds $0\le e\le k$. Divide $[k,3/4]$ into eight equal closed bins.

On a bin $[e_-,e_+]$ put
\[
 D=\frac{b+2f(b)+4u-2(u-3\rho)/e_+}{H_0},\qquad
 J(m)=\begin{cases}f(m),&m\le Y,\\0,&m>Y.\end{cases}
\]
Choose rational upper approximations on the grid $10^{-12}$ with
\begin{equation}\label{eq:nov-p2-rational}
 r_0\ge 2b/H_0,
 \qquad r_0+2g(r_0)\ge2D,
 \qquad m_0\ge b/H_0,
 \qquad m_0+2J(m_0)\ge D .
\end{equation}
The minimal grid choices suffice. The functions in these tests are
increasing on the domains searched, including the favorable initial
transitions. In the curved test, $r_0+2G(r_0)\ge2D$ is verified by
checking nonnegativity and comparing the fifth powers of
$(8/5)(19r_0/8-7/12-2D)$ and the positive fifth root of
$7r_0^4(r_0-2/3)$. On the lower seam use the stated rational tangent.

For $\lambda=977/1000$ the tests are linear and polynomial.

At $V=H_0$, the exponents \eqref{eq:nov-substitution-source} and
\eqref{eq:nov-count-source} are nonincreasing in $\nu$ for fixed $e$,
using $r_0\ge2b/H_0$, $m_0\ge b/H_0$ and $H_0T/2>b$.
They are nondecreasing in $z$, since $1/2+f'(z)>0$. The argument with the preceding length bound of \eqref{eq:nov-substitution-source}
uses $1.20$ in place of $1.15$, since $Y/0.369<1.20$. The two tests in
\eqref{eq:nov-p2-rational} therefore bound the short inverse and the
ordinary substitution at $z=b,\ \nu=e=e_+$ with $3\rho$ to spare.
The ordinary upper bound also applies to larger detecting lengths,
since its active derivative in $m$ is at most
$H_0[-\nu+e(1/2-f'(m))]\le0$. The long inverse exponent
$e C-H_0\{5/6-(5/6-e)T\}/2$ is decreasing in $e$ on the tested
support. At the lower endpoint $e_-$ the $3960\cdot8$ rational tests
give
\[
\begin{array}{c|cc}
 &\lambda=1&\lambda=977/1000\\ \hline
 \text{lower bound for }k &0.3949&0.3968\\
 \text{lower bound for the long margin}&4.95\cdot10^{-6}&1.81\cdot10^{-6}\\
 \text{upper bound for }r_0&0.777622&0.777622
\end{array}
\]
The interval $1.1126<T<1.1665$ and $m_0<1/2$ hold in all cells.

The checked short cutoffs have a uniform positive margin below $7/9$.
These computations use closed cells, with the inverse cutoff support,
long affordability and the two directed tests all checked on the same
box. The two columns are verified by the supplementary program
\texttt{check\_ordered\_moment.py}. The strict margins allow the perturbations of the tests and
the rounding of the detecting lengths, prime widths and responses. The proof of Proposition~\ref{prop:nov-selected} also provides an
independent estimate of exponent $V-0.026+\eps$ for $e>0.5002$
with the new volume cap.

For the two initial polynomials the strict condition
\eqref{eq:native-subsolution} gives the low threshold directly.
With $z'=z/H_0$ put $L_0=2u+f(z)-H_0 f(z')$, using the initial width
in the starting strip. On the remaining compact interval,
\[
 L_0=u\{2+6f(z')-6z'f'(z')\}+O(u^2),\qquad
 2+6f(z')-6z'f'(z')<1/k_*(z',f(z')).
\]
Thus $(u-3\rho)/L_0$ is strictly above $k_*$ when $L_0>0$, for
sufficiently small $u$ and $\rho/u$. If $L_0\le0$ the low estimate
bounds all responses. At the low threshold take $m_0=z'$ and
$r_0=\max(2z',2z'+4f(z'))$. The long estimate is then strict.
Above the threshold the short and ordinary cutoffs can be increased
by $O(u)(e-e_0)$ as in Theorem~\ref{thm:ordered-limit}. Here the
ordinary substitution decreases at slope at least $0.23H_0 e$,
since $-0.27<f'<0$. The strict long inequality persists because
its derivative at fixed total cutoff is negative with a fixed
margin. Over the initial width functions the unchanged cutoffs have
$1.098\le r_0+m_0<1.167$, and the perturbations are as small as
required. Compactness gives finite lists with strict positive
padding. This bounds the same three cases after the second correlation and
supplies \eqref{eq:nov-regular-claim} at $V=H_0$ in both initial cases.

For $V\ge H_0$ the earlier ordered caps used at $H_0$ dominate the
actual caps. The absolute width grows when increasing the parameter
radius. In the initial and count formulas the margins improve as
$V$ increases. For $0.98\le V<H_0$ the low branch uses $(n/V,z/V)$
until $z/V=Y$ and then uses its initial width. For ordinary substitution
use the ratio-adjusted pair $(n/V,m'')$, where
$m''=\max(m',n/(1.20V))$ and $m'$ retains its actual lower response.
After ordering it the smaller cap is at least $z/H_0$ and the
ratio is at most $1.20$ as long as $m''\le Y$. Above the seam use the
initial pair. In either case every varying absolute width has one-sided
derivative with respect to $V$ between zero and $0.61$. In the
unclamped cases these derivatives are $1/2+f(s)-s f'(s)$ or
$(1-m')/2+f(s)-s f'(s)$, where $s$ is the appropriate normalized
short cap, and the formula with a constant short cap omits
$-s f'(s)$. The clamp uses $s=n/(1.20V)$. The change to the initial
width is favorable as $V$ decreases because $f(Y)<0$. The adverse
slope of the ordinary substitution loss is therefore at most
$(3/4)(1/2+0.61)<5/6$, and the count exponents have smaller adverse slopes.

The low loss has slope at most $(3/4)0.61$. This proves
\eqref{eq:nov-regular-claim} on this interval.

On $[0.875,0.98]$ the mixed coefficient-two moment applies to the
actual total ordinary length $n+z\le0.85536<V$. Retain a complete
subproduct of width up to $(V-n-z)/2$ and strip the remaining factors
at their pointwise exponent. This bounds the excess by
$(3/4)[(1-V)/2+\max f-u]_+$, up to the allocated mesh loss. At $0.98$ this is below the right side
of \eqref{eq:nov-regular-claim} minus $V$, and its adverse slope is
at most $3/8$. On $[0.08,0.875]$ use the nonprincipal unmarked fourths
and the pointwise prime bound with excess at most $(3/4)0.137<0.103$.
Below $0.08$, direct counting and the buffered pointwise ordinary
bounds give excess at most $(3/4)(n+z)+L<0.718$, which is within the
allowance there. For these peripheral uses an unavailable negative
formal width is replaced by the unmarked estimate. All fixed-inducing
parameters were assigned to their signed sector before these comparisons.

The earlier complete ordered rectangle or the initial face supplies
every auxiliary source used at a given stage. Proposition~\ref{prop:nov-packing}
restores the uncentered second moment once the regular terms, the fixed
parameters and the short reference are estimated. The inverse cube-free identities
and exact restrictions retain the original entering coefficients. The
argument uses the translates of the same two ordinary test functions and
their independent heights throughout. The derivative in the normalized height inserts $i\log(x)$,
whereas the derivative in the log scale replaces $W(x)$ by
$-W(x)/2-xW'(x)$. Both are included in the same finite families of tests. This proves the induction and the
asserted estimates.
\end{proof}

\begin{corollary}[The initial limiting width in the paired family]
\label{cor:actual-native-limit}
Let $F_{\rm nat}$ be the function in
Corollary~\ref{cor:native-ordered-limit}. In the initial case of
Theorem~\ref{thm:nov-p1-field} the same ordinary estimate holds for
\[
 0.366\le z\le0.3888,\qquad z\le n\le1.20z,\qquad
 S<(1-n-z)/2+F_{\rm nat}(z).
\]
The strict width buffer can be uniform on a compact set of caps.
\end{corollary}

\begin{proof}
The logarithmic formula gives $0.299<b(0.366)<0.300$.
For example one can isolate $b$ at these rational endpoints by
\[
 \log x=2\sum_{j=0}^{m-1}\frac{t^{2j+1}}{2j+1}+R_m,
 \qquad
 t=\frac{x-1}{x+1},\qquad
 |R_m|\le\frac{2|t|^{2m+1}}{(2m+1)(1-t^2)}
\]
with $m=32$. Differentiating its differential equation gives
\[
 F_{\rm nat}'=\tfrac14\left(b-3+
                   \frac{29/15-2/(5b)}{z}\right),\qquad
 F_{\rm nat}''=
 \frac{(29/15-2/(5b))(2/5)}{4z^3b^2}>0 .
\]
On $[0.366,7/18]$ we have $F_{\rm nat}<0.003$,
$-0.27<F_{\rm nat}'\le0$, and $1/2+F_{\rm nat}-zF_{\rm nat}'<0.61$.
The last bound uses the decreasing function
$F_{\rm nat}-zF_{\rm nat}'$ at $z=0.366$.

Choose the strict width function $F_{\rm nat}(z+\epsilon)-\epsilon_0$
as in the proof of Theorem~\ref{thm:ordered-limit}, starting
from the initial width at $7/18-\epsilon$. The derivative margin
$0.23H$ works in the ordinary substitution. For small $\epsilon$
the proof of Theorem~\ref{thm:nov-p1-field} applies throughout:
$W<0.138$, $n<0.467$, $A<0.928$, the short cap is
\eqref{eq:adaptive-reference}, and the tiny-core excess is less than $0.718$.
The active ordinary radial slope is at most
$(3/4)(1/2+0.61)<5/6$. For each prescribed positive width
decrement take a single sufficiently close strict width function and a
finite construction. All estimates then use the literal finite
stages and their common height orders.
\end{proof}

\subsection{Coupling the inverse and ordered moments}
\label{subsec:coupled-moments}

In this subsection we use a common convex function for the inverse and
ordinary widths of Subsection~\ref{subsec:nov-p1-field}.

The inverse half of the marked-anchor induction needs the ordinary
moment only for a square $S_m^2$ at a zero-detection cutoff. The
ordered ordinary induction above needs an inverse moment only at
a cutoff on the earlier side of its short length index. This permits
both inductions to use a single convex width function.

Put $a=.3735$, $Y=.3888$, and $\Delta=10^{-10}$.
With $s=Y-y$, define
\begin{equation}\label{eq:coupled-profile}
 \begin{split}
 f_+(y)&=.997\bigl(-9\cdot10^{-9}+.0007761s+4.612s^2
                 +48.446s^3+87.5274s^4\bigr),\\
 f(y)&=\begin{cases}
 f_+(y),&a\le y\le Y,\\
 f_+(a)-f_+'(a)(a-y)+3.988(a-y)^2,&.367\le y<a,
 \end{cases}\\
 \phi(r)&=[f(r/2)-\Delta]_+
                 \qquad(.734\le r\le .7776).
 \end{split}
\end{equation}
Continue $\phi$ by zero for $r\ge .7776$.

\begin{theorem}[Coupled inverse and ordinary estimates]
\label{thm:coupled-moments}
In the paired families of Theorem~\ref{thm:nov-p1-field} and
Proposition~\ref{prop:nov-one-stage}, the original marked
inverse moment holds for
\[
 .734\le r\le .7776,\qquad S<(1-r)/2+\phi(r).
\]
The original two-ordinary moment holds for
\[
 .367\le y\le .3888,\qquad y\le n\le1.20y,\qquad
 S<(1-n-y)/2+f(y).
\]
Both statements allow all componentwise shortenings, original
subproducts, the actual natural zeros and independent normalized
height tests, with the same seminorm convention. The only inputs
are the initial estimates and transformations cited above.
\end{theorem}

\begin{proof}
Write $D=1+f'(y)$ and $E=yf'(y)-f(y)-1/3$.
At a previous short cap $y$, use $R_0=1/2+y+2f(y)$
as in \eqref{eq:ordered-transition}, now with
$q(r)=(1-r)/2+\phi(r)$. Convexity gives an admissible
inverse cutoff
\[
 r_0=2y+\frac{2[f(y)+\Delta]_+}{D},\qquad
 T=r_0+y .
\]
Indeed for $f+\Delta>0$, put $y'=r_0/2$. Then
\[
 y'+f(y')-\Delta\ge
       y+f(y)+D(y'-y)-\Delta=y+2f(y).
\]
The cutoff stays in the interval since $f(Y)+\Delta<0$ and
$-0.27<f'<0$, so $[f(y)+\Delta]_+/D<Y-y$
when its numerator is positive. When this numerator vanishes,
$r_0=2y$ and $R_0\le1/2+y$. In all cases
$r_0+q(r_0)\ge R_0$.

The cleared differential condition for the ordinary propagation
with this cutoff is
\begin{equation}\label{eq:coupled-ordinary-differential}
 D\{5(T-1)E+T-R_0\}>0 .
\end{equation}
It gives a strict reverse inequality in
\eqref{eq:ordered-euler}, using the actual minimum admitted cutoff
in place of $T$ if desired. The inverse propagation condition at
positive $\phi$ is
\begin{equation}\label{eq:coupled-inverse-differential}
 r(45r-30)\phi'(r)-(45r-24)\phi(r)-9r+7>0 .
\end{equation}
It is the strict inequality
$\phi'(r)>a(r)\phi(r)+b(r)$ for the two coefficients of the
inverse Euler step in \cite{Marked}. On the zero branch this
condition follows from $r<7/9$.

The left sides of
\eqref{eq:coupled-ordinary-differential} and
\eqref{eq:coupled-inverse-differential} are polynomials in the
two polynomial pieces and the two sign cases. The exact check in
\texttt{check\_coupled\_profile.py} uses $64$ Bernstein cells on
each piece. In the upper piece the initial sign case
$f+\Delta\le0$ lies within $0\le Y-y\le2\cdot10^{-5}$.
The ordinary and positive inverse margins exceed
\[
 \begin{array}{c|cc}
      &\text{ordinary}&\text{inverse}\\\hline
 \text{upper piece}&1.6378\cdot10^{-5}&9.8294\cdot10^{-5}\\
 \text{lower piece}&2.9735\cdot10^{-5}&0.026317
 \end{array}
\]
respectively. Also $0\le\phi<.003$,
$-0.27<f'<0$ and $0<1/2+f-yf'<0.61$.

In the inverse stage the limiting cutoff is
\[
 k_*(R)=\frac{5R/4-5/6}{R-1/2-\phi(R)}.
\]
It is increasing, since the numerator of its derivative is
$5/24-5\phi/4+(5R/4-5/6)\phi'>0$, and
$k_*(.734)>45457/125000$, $k_*(.7776)<1/2$.
At zero step size, the other stage conditions of \cite{Marked}
hold on $[.734,.7776]$. For example
$S=(1-R)/2+\phi(R)<.136$, $R+S<.892$,
$R-.7-\phi(R)>.031-10^{-6}$ and $w(k)=w_+=R<.79$.
Substitution in its margin list gives positive lower bounds
in conditions 2--14. The same margins persist for sufficiently
small steps and supporting-line paddings.

Here are the induction order and the role of the common cutoffs.
Use a finite descending division into intervals ending at $r=HR$,
with $H=1-6u$ sufficiently close to one. The top intervals where
$f<0$ and $\phi=0$ use the initial estimates.
At each completed radius the inverse and ordinary input bounds
hold at all earlier radii, with arbitrary fixed positive width
decrements. The supporting line in the inverse step is a
tangent to the convex $\phi$ at $R$, decreased by a small
amount. It is a minorant of the earlier inverse and balanced
ordinary widths, since $f(w/2)\ge\phi(w)$ wherever $\phi(w)>0$.

If the tangent is negative, the initial moment supplies its width.
For $w\ge .7776$ all of these tangents are nonpositive.
The inverse half uses the earlier inverse rectangle on the
low-amplitude terms. In its zero detection it uses only
$M_{r'}Q$ and $S_{m'}^2Q$, respectively at the inverse and
balanced ordinary widths of the earlier supporting line.
The ordinary half of the joint step is provided separately by the
ordered estimate. The orientation argument of
Proposition~\ref{prop:nov-one-stage} applies at each step:
both earlier estimates have the same synchronized paired
class, and the transforms introduce only finite ray multipliers.

For $r<R$, the Euler propagation and
\eqref{eq:coupled-inverse-differential} give $Y(r)>\phi(r)$
after sufficiently small preassigned losses. For a closed
upper endpoint use the preceding estimate. Compact cutoffs
with a prescribed strict width buffer are supplied by finitely
many slightly enlarged earlier caps.

For the ordinary estimate at a short index $y$ with $2y$ in
the current interval, the earlier cap $y/H$ is at least $R/2$.
The ordered comparison uses the initial estimate or
the completed ordinary cap at $y/H$ in its low part.
The short inverse comparison uses $r_0\ge2y/H$ with its
whole support and natural zeros. Thus all inverse estimates
used for the short inverse count are already available.
Ordinary substitution uses the same zero and an earlier
ordinary cap. The finite cutoff proof of
Theorem~\ref{thm:ordered-limit} applies using
\eqref{eq:coupled-ordinary-differential}; for the substitution
the decrease at the initial cutoff is at least $0.23H$.

In the other regular radii its adverse slope is at most
$(3/4)(1/2+0.61)<5/6$. The volume and reference conditions of
Theorem~\ref{thm:nov-p1-field} hold since $A<.928$,
$W<.138$ and $n<.467$, using \eqref{eq:adaptive-reference}.
The fixed inducing parameters and both signed regular sides are then
restored by Proposition~\ref{prop:nov-packing}.
This proves the two estimates on the current interval using
only completed intervals. The proof uses finite strict buffers
before fixing the test seminorms, restrictions, phases and heights.
\end{proof}

\begin{corollary}[A refined coupled width function]\label{cor:coupled-refined}
Theorem~\ref{thm:coupled-moments} also holds with $Y=.388791473$
and the upper width function
\[
 \begin{aligned}
 f_{\mathrm r,+}(y)={}&-0.000000003144+0.00090070693s
                  +4.6215100s^2+47.562532s^3\\
                 &+87.25198s^4-427.8832s^5,\qquad s=Y-y .
 \end{aligned}
\]
For $y<a=.3735$, set $t=a-y$ and take the lower part
\[
 f_{\mathrm r,+}(a)-f_{\mathrm r,+}'(a)t+
                         6.230097t^2-181.21832t^3 .
\]
Keep $\Delta=10^{-10}$, $y\ge.367$ and $n/y\le1.20$.
\end{corollary}
\begin{proof}
The ordered and inverse differential margins exceed
$6.17\cdot10^{-7}$ and $5.656\cdot10^{-6}$, respectively, by the
same rational Bernstein check. The positive second derivative,
$-0.27<f'<0$, the radial upper bound $0.61$, and the cutoff lower
bound $45457/125000$ hold on the new range. The upper endpoint has
negative ordered improvement and zero inverse improvement. The proof of
Theorem~\ref{thm:coupled-moments} applies without changing its
parametric estimates.
\end{proof}

\subsection{The limiting common width function}
\label{subsec:coupled-limit}

In this subsection we pass from the common-function construction to its
limiting differential equation. Subsection~\ref{subsec:two-profile} treats
the two functions independently.

The common-function scalar system grants the ordered added width
$f(y)$ and the inverse added width $f(r/2)$. It uses the
three exponents of Theorem~\ref{thm:ordered-limit} and the inverse
supporting-line step of \cite{Marked}. Its initial value is
$y_0=7/18$, with zero added width. Write $y\in[.369,y_0]$.

\begin{theorem}[Optimal common width function]
\label{thm:coupled-limit}
In this scalar system every finite construction is bounded by the
solution
\begin{equation}\label{eq:common-ode}
 \begin{gathered}
 x+f_{\mathrm c}(x)=y+2f_{\mathrm c}(y),\qquad x\ge y,\qquad
 T=2x+y,\qquad R_0=\tfrac12+y+2f_{\mathrm c}(y),\\
 yf_{\mathrm c}'(y)=f_{\mathrm c}(y)+\tfrac13-
                             \frac{T-R_0}{5(T-1)},\qquad
 f_{\mathrm c}(y_0)=0 .
 \end{gathered}
\end{equation}
Every smaller width with a fixed positive decrement on a compact
subinterval is supplied by finite common-function stages over the
paired number-field families. In particular
\[
 F_{\rm nat}(y)\le f_{\mathrm c}(y)\le F_\infty(y).
\]
\end{theorem}

\begin{proof}
The ordinary transition at occupied width $f$ has the
threshold $k_o=(5/6)(T-1)/(T-R_0)$. The inverse transition has
\[
 k_i=\frac56\frac{3y-1}{2y-1/2-f}.
\]
For $f\ge0$ the first threshold at $T=3y$ is at least $k_i$,
and $k_o$ increases with $T$ because $R_0<1$. Thus the ordinary
differential condition implies the inverse condition. The cutoff
$x$ in \eqref{eq:common-ode} is the smallest balanced short inverse
cap permitted by the width.

For existence, in the integral equation from $y_0$ to $y$ use
$x=\max(y,\mathcal I_g(y+2f(y)))$, where $\mathcal I_g$ is the
inverse of $s\mapsto s+g(s)$. Extend the upper width function by zero
beyond $y_0$. If $g$ is Lipschitz with constant less than $1/2$,
this inverse has Lipschitz constant at most $2$. The cutoff
depends only on the width function on $[y,y_0]$, and the right side is
locally Lipschitz in the current value and in that width function in
the supremum norm. On a sufficiently short descending interval
the integral operator is a contraction on the closed set of
width functions with derivative bounded in modulus by a fixed constant
less than $1/2$. It has the same property on each continuation
interval with the earlier values fixed. Near the initial point
$T=3y_0$, $R_0=1/2+y_0$, $k_o=1/2$, and $f_{\mathrm c}'=0$.
Whenever $f_{\mathrm c}\ge0$, the lower bound
$k_o\ge(5/6)(3y-1)/(2y-1/2)$ gives
$f_{\mathrm c}'>-0.305$. Differentiating the cutoff gives
$x'=(1+2f_{\mathrm c}'(y))/(1+f_{\mathrm c}'(x))>0$ on its
active branch. Thus $T$ and $R_0$ increase and
$k_o'>0$. In turn $y f_{\mathrm c}''=k_o'/(6k_o^2)>0$.

These inequalities also hold one-sided at a change of branch.
They imply $f_{\mathrm c}\ge0$ below $y_0$,
$y+2f_{\mathrm c}(y)\le y_0$ and $f_{\mathrm c}<1/160$.
This gives continuation throughout $[.369,y_0]$.

The inverse differential inequality just proved gives
$f_{\mathrm c}(r/2)\le G(r)$ by integrating the
linear differential inequality against the integrating factor
for $a(r)$ from the common initial value zero. For the ordinary right side
\eqref{eq:ordered-transition}, at fixed current value and
cap, increasing the earlier width function decreases $x$, $T$ and $k_o$.
The right side therefore decreases. Taking the past width function
zero or $G(2\,\cdot)$ gives, by scalar comparison in descending
$y$, the two asserted bounds.

For any finite stage, replace the earlier history by the upper
width function $f_{\mathrm c}$. This increases its ordinary Euler
allowance. With the history fixed, that allowance is increasing
in the current parent improvement. In the derivative calculation from
\eqref{eq:ordered-euler}, now $\partial_f T\le4/(1-0.305)<6$.
The same two interval bounds in that proof apply. This gives
\[
 f_{\rm new}(y)\le f_{\mathrm c}(y')
                 +(y-y')f_{\mathrm c}'(y')
                 \le f_{\mathrm c}(y)
\]
by convexity. Induction also bounds every intervening completed
cap; the comparison uses the scalar allowance at each such cap.

For the converse shift the width function to
$f_{\mathrm c}(y+\epsilon)-\epsilon_0$ and start at
$y_0-\epsilon$. In the new cutoff identity put $X=x+\epsilon$.
Then $X+f_{\mathrm c}(X)\le
(y+\epsilon)+2f_{\mathrm c}(y+\epsilon)$.
Consequently both $T$ and $R_0$ have fallen strictly from the
corresponding earlier values. The shifted width function satisfies the
strict ordinary differential inequality and hence the inverse one
on its positive branch. On the negative starting strip use the
initial source. The analytic radial conditions are strict:
at $y=.369$ the lower current-value comparison
$F_{\rm nat}(.369)>.00212$ and the upper past comparison
$G(2\,\cdot)$ give
$f_{\mathrm c}'(.369)>\mathcal D(.369,.00212)>-.247$.

For the last directed bound one can take
$r=.742912$ as an upper cutoff and isolate the lower cutoff by
comparing fifth powers in \eqref{eq:ordered-transition};
using $r>.742911$ in that formula gives the displayed lower
derivative bound. Convexity and $f_{\mathrm c}\le F_\infty$
now give $-1/4<f_{\mathrm c}'\le0$ and
$1/2+f_{\mathrm c}-yf_{\mathrm c}'<.61$ on the interval.

Choose a further inverse decrement $0<\Delta\le\epsilon_0$.
At the shifted earlier cutoff the ordinary threshold then has surplus $\epsilon_0-\Delta\ge0$.
The finite induction of Theorem~\ref{thm:coupled-moments}
applies to this strict shifted width function. Its stage conditions follow
from the same compact bounds, now with starting radius slightly
below $7/9$. The construction is performed after fixing the
requested width decrements.
\end{proof}

\paragraph{A directed upper enclosure.}
Put $s=7/18-y$ and
\[
 U(y)=\frac{162}{35}s^2+\frac{222}{5}s^3+220s^4.
\]
Then $f_{\mathrm c}\le U$. To verify this let $x_U$ solve
$x_U+U(x_U)=y+2U(y)$, and put
\[
 D=1+U',\qquad C=U'',\qquad W=D^2+\tfrac12CU,\qquad
 E=yU'-U-\tfrac13 .
\]
Since $U''' \le 0$ and $D>0$,
\[
 U\le D(x_U-y)+\tfrac12 C(x_U-y)^2
 \quad\Longrightarrow\quad x_U-y\ge UD/W .
\]
The rational check in
\path{check_coupled_upper.py}
gives
\[
 5\{(3y-1)W+2UD\}E+\{(2y-\tfrac12-2U)W+2UD\}
 \le -0.009705\,s^2 .
\]
This gives the supersolution inequality for \eqref{eq:common-ode}
at $T=3y+2UD/W$, hence also at $T=2x_U+y$ since $5E+1<0$.
A larger earlier width function decreases the derivative with respect
to $y$ at the same current width. Comparison
with the common initial value therefore gives $f_{\mathrm c}\le U$.
Combining with the finite coupled width function of
Corollary~\ref{cor:coupled-refined} yields
\[
 0.000965253345<f_{\mathrm c}(0.37535)<0.000966003448 .
\]

\subsection{Independent inverse and ordinary widths}
\label{subsec:two-profile}

In this subsection we derive separate equations for the inverse and
ordinary widths. Their limiting values enter
Subsection~\ref{subsec:independent-optimum}.

Separate the two short cutoffs in the inverse induction of
\cite[Section~8]{Marked}. The short inverse count starts at
$w_I$ and the balanced ordinary count starts at $w_O$. Use the
detector length
\[
 t=w_I+w_O/2+\tau .
\]
The analytic conditions for this change are the original
orientation, height and taper conditions, together with
$2/3<w_I,w_O<.79$ and sufficiently small $\tau>0$.
Indeed $t<3/2+\tau$, so the same detector contour gives
$r'\le Ht+\eps$, $r'+m'\ge Ht-\eps$, $m'\le H/2+\eps$.

If $r'<Hw_I$, the ordinary sum has
$2m'>Hw_O+2H\tau-2\eps$. If $r'\ge Hw_I$, use the inverse sum, with the amplified long count when $r'>H(1-\delta_1)$.
The two short counts use the same zero in the same oriented
dictionary, with the inverse and balanced ordinary support
minus their respective strict width buffers.

Here is the stage calculation. Write $\lambda_i(w)=a_{0,i}-a_{1,i}w$
for the two supporting lines, $D_i=1/2-a_{1,i}$, and set
\[
 g_i(\nu)=\frac{r+s-H/2-Ha_{0,i}-u/\nu}{D_i},\qquad
 w_i(\nu)=g_i(\nu)/H+\upsilon,\qquad
 T_0(\nu)=g_I(\nu)+g_O(\nu)/2 .
\]
Here $H=r/R$, $u=(1-H)/6$, $z$ is the incoming inverse improvement,
$s=H((1-R)/2+z)+u/k$, and $0\le a_{1,i}\le2/5$.
Assume $g_i(k)/H\ge R$. Put
$\sigma_i(w)=[(1-w)/2+\lambda_i(w)-\upsilon']_+$.
On each short branch, the function
$\nu(r-Hw)+e[s-H\sigma_i(w)]_+$ is nonincreasing because
$(1/2+a_{1,i})e\le\nu$ with the bin losses chosen as in
\cite[Section~8]{Marked}. At $w=w_i(\nu)$ the corresponding
moment loss is at most
\[
 H+\nu(r-g_i)+e(g_i-r+u/\nu)
    +H\{-\nu\upsilon+e[(1/2+a_{1,i})\upsilon+\upsilon']\}
    +o(1).
\]
This is strictly below $H+u$ after choosing the bin losses,
since $g_i\ge r$, $e\le\nu+o(1)$ and $\upsilon'<\upsilon/20$.

At $\nu=k$ the long margin equals
\begin{equation}\label{eq:two-profile-long}
 H\left\{\frac56-\left(\frac56-k\right)T_b
              -k\bigl((1+R)/2+z\bigr)\right\},
 \qquad T_b=T_0(k)/H .
\end{equation}
For $\nu\ge k$ the increase in the unpadded margin is
\[
 (\nu-k)\left\{T_0(\nu)-r-s
       -\left(\frac56-k\right)\frac{u}{k\nu}
               \left(D_I^{-1}+D_O^{-1}/2\right)\right\}.
\]
Thus a positive endpoint margin and positive bracket
suffice. At each short cutoff require
$\nu w_i+e\sigma_i(w_i)<5/6$. With the cutoffs fixed,
the radial excesses of each short branch, the long branch
and the small cores then have one-sided slopes at least
$-5/6$, just as in the original sixth-power summation.

Taking their maximum leaves the same slope bound. Indeed each
short excess is
$\nu P+es-\nu Vw_i-e\min(s,V\sigma_i(w_i))$
at parameter exponent $V$. The long slope is
$-5/6+(5/6-\nu)t$, and the small-core slope is $-5/6$.
This restores a sixth-power complementary factor through the factor
$(\N B_1)^{-1}$ at $V=H-6\log_Z\N B_1$ and the same
natural-zero identities. The other inverse branches use the
earlier inverse moment at $(R,z)$ with the original margins.

This proves the inverse propagation rule with separate cutoffs
and the same output $Hz+(1/k-2)u$.

We describe the finite scalar system in which the inverse
stages use these two short counts and their long count, and
the ordinary stages use (P3), (P5), (P6) of \cite{Cycle}.
The short cutoffs are taken in the earlier range of a
descending construction and the continuous response classes
include $e=\nu$. Put $y_0=7/18$. Let $F(y)$ denote the
ordered added width at short cap $y$, and $Z(y)$ the inverse
added width at length $2y$. For a prior history $p$ on
$[y,y_0]$ write
\[
 X_p(y,a)=\max\{y,\mathcal I_p(y+a)\},\qquad
 \mathcal I_p=(x\mapsto x+p(x))^{-1},
\]
extending $p$ by zero above $y_0$. When $y+a\le y+p(y)$,
use $X_p(y,a)=y$. For nonnegative current states $z,f$ put
\[
 \begin{array}{c|cc}
   &T&L\\ \hline
 I&2y+X_F(y,z)&1/2+y+z\\
 O&y+2X_Z(y,2f)&1/2+y+2f .
 \end{array}
 \qquad
 K_i=\frac56\frac{T_i-1}{T_i-L_i}.
\]
The histories in these formulas belong to the other estimate.

\begin{theorem}[Optimal independent width functions for these stages]
\label{thm:two-profile}
On $[.369,y_0]$ the upper boundary of the displayed finite
scalar system is the unique solution of
\begin{equation}\label{eq:two-profile-ode}
 \begin{gathered}
 yZ'(y)=Z(y)+1/3-\frac{T_I-L_I}{5(T_I-1)},\\
 yF'(y)=F(y)+1/3-\frac{T_O-L_O}{5(T_O-1)},\
 Z(y_0)=F(y_0)=0 ,
 \end{gathered}
\end{equation}
where $z=Z(y)$ and $f=F(y)$. Every pair of smaller improvements
with fixed positive width decrements on a compact subinterval
is supplied by finite stages in the paired number-field
families. The boundary satisfies
\[
 f_{\mathrm c}\le F<Z\le G(2\,\cdot),\qquad
 F_{\mathrm{nat}}\le F\le F_\infty
 \quad(.369\le y<y_0).
\]
\end{theorem}

\begin{proof}
At inverse parent radius $R=2y$ with increment at the preceding step $z$, the
unpadded inverse short cutoff is at least $R$. The ordinary
short inequality at $e=\nu=k$ requires
$w_O/2+p(w_O/2)\ge R/2+z$ for the earlier ordinary improvement $p$
at the cutoff. After replacing $p$ by a larger history
$F$ with increasing $w+F(w)$, this implies
$w_O\ge2X_F(y,z)$ and $T_b\ge T_I$.
Since $L_I<1$, the ratio
$(T_b-1)/(T_b-L_I)$ increases in $T_b$.

Consequently \eqref{eq:two-profile-long} forces $k\ge K_I$.
With the enlarged history, the inverse Euler allowance is at most
\[
 z+(y'-y)\frac{z+1/3-1/(6K_I)}{y}
\]
at the next length $y'<y$. The ordinary comparison
\eqref{eq:ordered-euler} gives the ordinary Euler allowance
with $f,K_O$ in place of $z,K_I$. These necessary estimates
hold for any upper envelopes of the improvements granted at the earlier
cutoffs. The finite stages need not give smooth histories.

Existence and uniqueness in \eqref{eq:two-profile-ode} follow
by descending Volterra iteration, as in
Theorem~\ref{thm:coupled-limit}. For histories of Lipschitz
constant less than $1/2$, the two inverse functions are
uniformly Lipschitz in their argument and in the histories
in sup norm. The vector integral map is a contraction on a
sufficiently short descending interval. It can be continued
while the derivatives stay uniformly below $1/2$ in modulus
and $T_i-L_i$ stays positive. To verify continuation,
both initial derivatives are zero. On the nonnegative
branch, $L_i\ge1/2+y$, $T_i\ge3y$, and hence
\[
 K_i\ge\frac56\frac{3y-1}{2y-1/2},\qquad
 Z',F'\ge\frac{18y-7}{30y(3y-1)}>-.305 .
\]
The active cutoffs have derivatives
$(1+Z')/(1+F'(X_F))$ and $(1+2F')/(1+Z'(X_Z))$,
respectively, both positive. On a clamped branch the
cutoff has derivative $1$. Thus $T_i,L_i$ increase and
$K_i'>0$, and the second derivatives in
\eqref{eq:two-profile-ode} equal $K_i'/(6yK_i^2)>0$.

These arguments start locally by continuity of the initial
derivatives and then give nonnegativity and the strict bounds
$-.305<Z',F'\le0$ on the interval of continuation.
In particular $y+Z(y),y+2F(y)\le y_0$,
$x\le y_0$ at each cutoff, and $Z,F<1/160$. The
cutoff maps therefore remain in the same compact range and
continuation reaches $.369$.

At $z=f$ the inverse cutoff is $X_F(y,z)=y$. The ordinary
transition has $T_O\ge T_I=3y$ and $L_O\ge L_I$, with strict
inequality in $L$ when $f>0$. Thus the inverse derivative
at equality is no larger than the ordinary derivative.
Descending comparison gives $Z\ge F$. For example the
negative part of $Z-F$ satisfies a backward Gronwall
inequality by Lipschitz dependence on the current states.

At an interior equality the derivative difference would be
strictly negative, contradicting the nonnegative difference.
Also $T_I\ge3y$ shows that the inverse differential
allowance is at least that of the scalar inverse equation
for $G(2y)$ at the same $z$. Integrating this differential
inequality from $y_0$ gives $Z\le G(2y)$. The ordinary
differential exponent decreases when its prior inverse history
increases. Comparing with the histories $0$ and $G(2\,\cdot)$
gives $F_{\rm nat}\le F\le F_\infty$. Since $Z\ge F$,
the ordered derivative is at most that of the common-history
operator evaluated at $F$. The same backward comparison
gives $f_{\rm c}\le F$. For the latter comparison, the
positive part of $f_{\rm c}-F$ at $y$ is bounded by a
constant times the integral from $y$ to $y_0$ of its
supremum on the remaining history, using monotonicity in
that history and Lipschitz dependence in sup norm.

To bound all finite constructions, replace the earlier
histories by the respective solution width functions, increasing
both Euler allowances. For either allowance write $a$ for
its current parent improvement. With $H=y'/y$ its derivative in $a$
at fixed history is
\[
 H-\frac{1-H}{5}
       \frac{(\partial_a T)(1-L)+(\partial_a L)(T-1)}
            {(T-1)^2}.
\]
In the inverse case $\partial_a T\le1/(1-.305)$,
$\partial_a L=1$; in the ordinary case
$\partial_a T\le4/(1-.305)$, $\partial_a L=2$.
Use $1-L\le.131$, $3y-1\le T-1\le1/6$ and
$H\ge.369/y$ on $[.369,.379]$ and $[.379,y_0]$.

On each interval this derivative exceeds $.35$ in both
cases. Thus replacing the current improvements by their solution
values also increases both Euler allowances. Each resulting
Euler value is a tangent to a convex solution, hence at
most its value at the next length. Induction proves the
upper bound throughout any finite descending construction.

For realization, fix small $\epsilon,\eta>0$ and use the
strict width functions
\[
 f(y)=F(y+\epsilon)-\eta,\qquad
 z(y)=[Z(y+\epsilon)-\eta]_+
 \qquad (.369\le y\le y_0-\epsilon).
\]
Use initial widths above this interval and wherever a
shifted improvement is nonpositive. At the previous inverse cutoff
$X$ for $y+\epsilon$, evaluating the new inverse test
at $X-\epsilon$ gives
\[
 X-\epsilon+\max(0,f(X-\epsilon))\ge y+z(y)
\]
on the active inverse branch. At the previous ordinary cutoff
$X$ the same calculation gives
$X-\epsilon+z(X-\epsilon)\ge y+2f(y)+\eta$.

Thus $T$ and $L$ both decrease from their previous values
in each active branch, and so does $K$. Since the width functions
are decreasing, $y f'(y)\ge(y+\epsilon)F'(y+\epsilon)$
and the analogous inequality holds for $z$ on its positive
branch. Subtracting $\eta$ and using the smaller $K$ makes
both differential inequalities strict. Where an improvement is
zero, the initial estimate is already sufficient.

For the inverse stage take a strict tangent to
$z(w/2)$ at the parent radius $R=2y$. Take the other
strict tangent to $[f(w/2)]_+$ at its own earlier
cutoff $2X_{[f]_+}(y,z)$. The improvements are convex, including
their initial zero extensions. Since $z\ge[f]_+$,
the unpadded $g_i(k)/H$ lie at or above $R$ and converge
to $R$ and the earlier ordinary cutoff as the tangent
downward shifts tend to zero. For sufficiently small
shifts, the strict differential margin allows $k$ slightly
above the ratio in \eqref{eq:two-profile-long}. At zero
step size $K_I<1/2$ on the shifted compact interval and
$K_I>.374$. Moreover $S<.134$, $R+S<.892$,
$R-.7-z>.035$, $w_I,w_O\le2(y_0-\epsilon)<.79$, and both
short radial exponents are below $(3/4)(.79+.14)<5/6$.

The long monotonicity bracket at zero step size is
at least $R-.5-z>.235$. Substitution in the remaining
stage inequalities of \cite{Marked} gives uniform
strictness. These persist for sufficiently small steps.
The proof preceding \eqref{eq:two-profile-ode} now
transfers the inverse estimate.

For the ordered stage the inverse frontier has
$\mathcal R'(r)\ge1/2-.305/2>.34$. The bounds
$F_{\rm nat}\le F\le F_\infty$ and $Z\le G(2\,\cdot)$ give
$F'(.369)>-.247$ by the same directed comparison in
Theorem~\ref{thm:coupled-limit}. Thus the finite ordinary
cutoff proof applies with $.34$ in its inverse cutoff
slope and with ordinary substitution slope at least
$.25H$. All radial, volume and reference bounds of
Theorem~\ref{thm:coupled-moments} hold by the same
strict inequalities. Both stages use only earlier caps:
for the ordinary step at cap $y$ its parent $y/H$
and inverse cutoff are earlier, and the inverse step
uses the balanced ordinary history at $w_O/2\ge R/2$.
Make the mesh small enough for $y/H$ beyond the starting
cap to occur only in the negative top strip. One can
also split a mesh interval at the transition to the zero
part of $z$. Thus there is a finite construction on
the whole compact interval. Sending the fixed shift and
required saving to zero after choosing the requested width
decrements gives both stated attainable ranges.
\end{proof}

\begin{proposition}[An explicit inverse chain with separate cutoffs]
\label{prop:split-inverse}
Put $B=.7776$ and
\begin{equation}\label{eq:split-inverse-width}
 \Phi(r)=.000395(B-r)+1.16(B-r)^2+7(B-r)^3+42(B-r)^4 .
\end{equation}
In the same paired family the inverse moment holds at
$.734\le r\le B$ and $S<(1-r)/2+\Phi(r)$, with the original
strict ordinary length, seminorm and height conventions.
The balanced ordinary input is \eqref{eq:coupled-profile}.
\end{proposition}

\begin{proof}
Use $4000$ equally spaced descending intervals from $B$ to $.734$,
with upper endpoint $R$ and incoming inverse improvement $z=\Phi(R)$.
At the top use $\lambda_I=\lambda_O=0$. At each other mesh
point use as supporting lines the tangents at $R$ to $\Phi$ and
to $\phi$ in \eqref{eq:coupled-profile}. Round the negative
slopes upward to multiples of $10^{-18}$, subtract $10^{-11}$
and round the intercepts downward to multiples of $10^{-18}$.
Convexity gives the supporting-line margins on $[R,B]$.

The lines are negative at $B$ and remain negative above it,
where the initial estimate applies.

Write $w_{b,i}=(R/2+z-a_{0,i})/(1/2-a_{1,i})$ and
$T_b=w_{b,I}+w_{b,O}/2$. Use
\[
 k=\max\left\{\frac{45457}{125000},
 \left\lceil\frac{(5/6)(T_b-1)+10^{-12}}
                    {T_b-(1+R)/2-z}\right\rceil_{10^{-18}}\right\}.
\]
The denominator is positive and $k<1/2$. In the fourteen
stage inequalities of \cite{Marked}, use
\eqref{eq:two-profile-long} for condition 1 and use the
separate-cutoff monotonicity bracket at $\nu=k$ for condition 9,
with the original decrements $10^{-13}$ and $1/10$. Conditions
11--13 apply to each of the two cutoffs with upper padding
at most $10^{-12}$. The other inequalities are unchanged.

At both endpoints every margin exceeds $8.9998\cdot10^{-13}$,
and the increment at the next step exceeds $\Phi$ at the lower endpoint
by more than $2.9709\cdot10^{-11}$. The exact checks are in
\path{check_split_inverse_chain.py}.
All scalar inequalities hold between endpoints by affineness in each
branch after multiplying by positive denominators. The increment at the next step is affine and $\Phi$ is convex, so the improvement comparison
also holds on the whole interval. The inverse propagation
rule with the separate cutoffs now proves the result.
\end{proof}

\begin{corollary}[An explicit strict pair]\label{cor:two-profile-polynomials}
Put $Y=.38879$, $s=Y-y$ and use the polynomials
\[
\begin{aligned}
 Z_\circ(y)={}&-10^{-9}+.000913s+4.645109445s^2
   +54.923964085s^3+733.312329034s^4\\
   &\quad+7579.122617s^5+221771.30161s^6,\\
 F_\circ(y)={}&-10^{-9}+.000906s+4.64347782s^2
   +42.99623607s^3+464.22064076s^4\\
   &\quad-14879.77716s^5+672714.43022s^6-20296440.87411s^7.
\end{aligned}
\]
The paired number-field stages of Theorem~\ref{thm:two-profile}
supply inverse added width $[Z_\circ(r/2)]_+$ for
$.738\le r\le2Y$, and ordered added width $F_\circ(y)$
for $.369\le y\le Y$ and $y\le n\le1.20y$.
The moment bounds have the same strict-width conventions.
\end{corollary}

\begin{proof}
Use convexity at the current cap to bound the two earlier
cutoffs from above by
\[
 x_I=y+\frac{[Z_\circ-F_\circ]_+}{1+F_\circ'},
 \qquad
 x_O=y+\frac{[2F_\circ-Z_\circ]_+}{1+Z_\circ'} .
\]
The initial zero continuation only increases either earlier
input when the signed improvement is negative.
At each corresponding $T_i,L_i$ the cleared differential
margins are
\[
 D_i\{5(T_i-1)(y p_i'-p_i-1/3)+T_i-L_i\},
 \qquad
 (p_I,p_O)=(Z_\circ,F_\circ),\quad
 (D_I,D_O)=(1+F_\circ',1+Z_\circ').
\]
For the inverse margin use $Z_\circ-F_\circ\ge 7\cdot10^{-6}s$.

The initial branch of the ordered margin occurs only at
$s<2\cdot10^{-6}$. The exact Bernstein computation in
\path{check_independent_profiles.py}
gives lower bounds $3.6246\cdot10^{-7}$ for the inverse,
$1.7738\cdot10^{-6}$ for the active ordinary branch, and
$3.6520\cdot10^{-6}$ for its initial branch. It gives strict
convexity, $-.283<Z_\circ'<0$ and $-.243<F_\circ'<0$.

Both cutoffs lie in $[y,Y]$, since $Z_\circ(Y)=F_\circ(Y)=-10^{-9}$,
$Z_\circ-F_\circ\le .283(Y-y)$ and
$2F_\circ-Z_\circ\le .486(Y-y)$ on their positive branches.
Their denominators exceed $.757$ and $.717$, respectively.
Thus $3y\le T_i\le3Y$ and $L_i\le1/2+Y$, giving
$K_i<1/2$. At positive input improvements the initial lower
bound gives $K_i>.374$. The maximal ordinary column length
is strictly below $.928$ because
$1/2+1.1y+F_\circ(y)$ increases to its value at $Y$.
Together with the derivative and width bounds this gives
the stage, radial and reference conditions in the proof of
Theorem~\ref{thm:two-profile}. Start from the initial interval on which the increment is negative and take finite strict substeps as there.
\end{proof}

\subsection{The compensated numerator and Mellin continuation}\label{subsec:full-physical-return}

In this subsection we describe the Mellin argument that converts the bounds
for the compensated numerator in Subsection~\ref{subsec:reflected-insertion}
into a zero-free region.

The proof uses three estimates.
\begin{enumerate}
\item The regular positive product uses the larger widths of
Theorem~\ref{thm:nov-p1-field}, with independent twists and all
componentwise shortenings. On the rectangle used in \cite{Cycle},
$0.37144\le z\le0.37880$ and $1.11939\le n/z\le1.14162$,
the total ordinary width exceeds $7/9$. The induction at these
lengths uses the ordered pair of ordinary lengths.
\item The two signed correlations and their fixed and regular sides
must restore the original uncentered positive moment after
complete-factor selection and Poisson summation. Theorem~\ref{thm:reference}
estimates the centered fixed inducing sector with the actual omitted local factors.
Subsection~\ref{subsec:nov-reference-width} gives the regular short
reference. Proposition~\ref{prop:nov-packing} bounds both correlations by the positive moments at the radii
of the combined parameters.
\item The estimate for the compensated numerator retains both
heights, the reciprocal and the contributions from the lowest bin,
the principal terms and the truncated tails. With the actual family
supremum $\beta$, the required estimates are
\[
 |J_\eta(Z)-f_\eta(Z)|\ll_\eta Z^{\beta-k_{\rm phys}-\sigma},
 \qquad
 |J_\eta(Z)|\ll_{\eta,\varepsilon_1}
                   Z^{\theta-k_{\rm phys}+\varepsilon_1},
 \qquad \sigma>0 .
\]
The exponent identity in \cite[(Q.4)]{Cycle}, with
$x=1+\ell-h$ and $y=h-2\ell$, is
\[
 k_{\rm phys}+\frac{x}{2}+\frac{y-x}{12}=\frac{11}{12}-\frac{\ell}{4}=\theta .
\]
\end{enumerate}
The saving $\sigma$ is common to the family. The strict numerical
margins are fixed before the choice of character, while the
seminorms and height orders may depend on the character. In
particular an error of the form
\[
 Z^{\beta-k_{\rm phys}-2\sigma}(1+H)^{A_\eta}
       + Z^{D_\eta}H^{-N}
\]
is at most $O_\eta(Z^{\beta-k_{\rm phys}-\sigma})$ upon taking
$H=Z^{t_\eta}$ with $0<t_\eta<\sigma/(2(1+A_\eta))$ and then
$N>\max\{0,(D_\eta-\beta+k_{\rm phys}+\sigma)/t_\eta\}$.

For the lowest bin use the paired-unitary case of
\cite[Proposition~8.22]{MarkedV2}, with
$a=509/1000$ and the same family supremum $\beta=\beta_\omega$.
Its finite-order case uses $\beta_*(F)$. The contour move is on the
whole compensated product before splitting by prime response, and
the lowest bin uses the trivial count.

The numerator reflection uses the conductor of the finite $\chi_u$
with all strict ramified positions included in its conductor reduction.
The reciprocal is evaluated on the buffered line only on the
retained height segment. The global line is chosen using $\beta_\omega$.

If these bounds hold on the full family for a fixed
$\theta<\beta$, choose $0<\varepsilon_1<\beta-\theta$ and then
$0<e<\min(\sigma,\beta-\theta-\varepsilon_1,\beta-2/3)$. The two bounds yield
$f_\eta(Z)\ll_\eta Z^{\beta-k_{\rm phys}-e}$. The Mellin argument
of \cite{Marked,Hu} gives holomorphy of
\[
 \frac{e^{(s-5/6)^2}H_\eta(s)}{L_F^{(\mathcal S)}(s,\eta)}
 \qquad(\Rea s>\beta-e),
\]
Here $H_\eta$ is nonvanishing for $\Rea s>2/3$ by
\cite[Lemma~6.1]{Hu}. This
contradicts the existence of a zero with real part arbitrarily close
to $\beta$. The application requires the analytic estimates at the
actual $\beta$. The earlier upper bound for $\beta$ is used in the
comparison of exponents.

\subsection{Insertion in the reflected numerator over number fields}
\label{subsec:reflected-insertion}

In this subsection we insert the ordered moment from
Subsection~\ref{subsec:nov-p1-field} into the reflected numerator.

We give a sufficient mixed-moment condition for decreasing the
number-field boundary of \cite{Marked}. The comparison uses the original
contours of its reflected numerator estimate. Write $U=Z^D$ and use
$d,p$ for its two amplitude parameters $\delta,x$. Let
\[
 \begin{gathered}
 A=p(1+2g_0),\qquad k=1-p(1+2g_1),\qquad v=5/6-d,\\
 R=\frac16+vT_0=1-d(A+2km_*),\qquad m_*=T_0/3.
 \end{gathered}
\]
Here $g(w)=g_0-g_1w$ is an admitted affine lower bound for the
joint moment improvement, $T_0$ is the interior crossing from the affine
detector, and $R$ is the count exponent furnished by this branch.
All comparisons below use $0<d<5/6$, $k>0$, $1<T_0<3/2$,
and strict admissibility of the detectors and original prime
subproducts on their stated ranges.

For an ordinary numerator block $A_n$ of length $U^n$, put
$s_n=(1-2n)/2$. Its initial marked fourth moment and H\"older's
inequality give a first-moment exponent
\begin{equation}\label{eq:first-moment-native}
 X_4(R,n)=\frac{3R+1-2dp s_n}{4}.
\end{equation}
This holds on the central block range $3/10\le n\le47/100$ of
\cite[Section~8]{Marked}. At $l_y<D<2l_y$, put $n_0=1-l_y/D$.
In the geometry of that paper let
\[
 E_4(D)=\frac12+\frac{13h}{75}-\frac{l_y}{2}-\frac\ell2
       -\frac{9D}{100}+\frac d2
       +dp\left(\ell-\frac{2l_y-D}{4}\right)+\frac{3DR}{4}-\theta .
\]
For a central block use the shift $\varphi=0$ if $n\le n_0$ and
$\varphi=d/2$ if $n\ge n_0$. Substitution of
\eqref{eq:first-moment-native} in the block exponent of
\cite[Section~8]{Marked} gives
\begin{equation}\label{eq:reflected-native-price}
 E_4(D)-\frac{Dd}{2}
       \bigl\{p(n_0-n)_++(1-p)(n-n_0)_+\bigr\}.
\end{equation}
It is enough to improve the first-moment exponent on the retained
blocks. The same height-dependent test functions and the same contour
motion then give the corresponding change in the exponent in the original scale.

\begin{proposition}[Same-zero improvement in a numerator block]
\label{prop:reflected-mixed-gain}
Suppose an admissible mixed ordinary source at lengths $n,m$ has
prime width
\[
 s=\frac{1-n-m}{2}+W(n,m),\qquad
 b(n,m)=W(n,m)-\frac{g(2m)}{2}.
\]
The source is a bound $\ll U^{1+\eps}$ for the marked second
moment of $A_n S_m$, with the actual ray class of the detecting sum, independent tests
and heights, the original marks and presentation zeros, and all
componentwise shortenings. A fixed finite number of test seminorms
and a polynomial in the heights are permitted.
Assume $s$ lies strictly below the total original mark width in
conductor units. The average response defining $p$ uses that total
width, assigning zero response to the error and nonpositive factors.

At an offset $\xi\ge0$ set $T=T_0-\xi$. Consider a subclass on
which the detecting sum at $T$ has short inverse and ordinary lengths
$r,m$ with $r+m\ge T-o(1)$. If $T+\Delta$ is a preceding cutoff
on the same parameter with a long inverse, use $\Delta\ge0$ below.
When there is no preceding cutoff take $\Delta=\xi$. Assume the
short inverse and ordinary affine counts apply at the tested
lengths, or that their admitted continuations give the same lower
bounds on the deficits there. Then, up to arbitrarily small
exponent losses, the improvement over \eqref{eq:first-moment-native}
is at least $d\mathcal W_\Delta(\xi,n,m)$, where
\begin{align}
 \mathcal W_\Delta(\xi,n,m)
 &=p b(n,m)
 +\frac12\max\left\{-k\xi,\ k(m-m_*)+
   \max\left(\frac{v(\xi-\Delta)_+}{d},
                    2k(m-m_*)_+\right)\right\}.
 \label{eq:reflected-mixed-price}
\end{align}
The improvement in base $Z$ is $Dd\mathcal W_\Delta$, added to the
saving in \eqref{eq:reflected-native-price}.

For a fixed $\xi,n$, suppose $m$ ranges over an interval containing
\[
 m_\xi=m_*-\xi-\frac{v}{dk}(\xi-\Delta)_+
\]
and $p b(n,m)$ is nonincreasing and Lipschitz with constant less
than $k/2$ there. Then the minimum of
\eqref{eq:reflected-mixed-price} over that interval is exactly
$p b(n,m_\xi)-k\xi/2$.
\end{proposition}

\begin{proof}
The preceding long inverse gives a count exponent at most
$R-v(\xi-\Delta)$, using $1/6+v(T+\Delta)$.
The current short inverse and ordinary lengths give count
exponents at most $1-d(A+kr)$ and $1-d(A+2km)$. Thus the single
subclass has exponent at most $R-G$, where
\[
 G=\max\{v(\xi-\Delta)_+,\, dk(m_*-m-\xi),\,
                       2dk(m-m_*),\,0\}.
\]
The ordinary sum has $|S_m|^2\gg U^{dm-o(1)}$.
Take a complete subproduct of width at most $s$ in decreasing
response order. If the positive factors fill $s$, their weighted
average before dropping the last fractional factor is at least $2dp$
and omitting it changes the exponent by at most one mesh interval times the maximal slope. If the positive factors have total
width below $s$, take all of them. Their total squared response
exponent is then $2dp$ times the full width, at least $2dp s$.

In both cases the squared amplitude is at least $U^{2dp s-o(1)}$.
Apply the mixed moment before division by these two amplitudes and
apply Cauchy's inequality with the count $U^{R-G+o(1)}$. The result
is
\[
 X_2(R-G,n,m)=\frac{R-G+1-dm-2dp s}{2}.
\]
After substituting $R-1=-d(A+2km_*)$ and $s=(1-n-m)/2+W$, one obtains
\[
 X_4(R,n)-X_2(R-G,n,m)
 =dp b(n,m)+\frac{dk}{2}(m-m_*)+\frac G2.
\]
Taking the maximum in $G$ gives \eqref{eq:reflected-mixed-price}.
The integration in the numerator height and the passage to
the individual heights of the detecting sums use the same compactly supported norm tests and
unit-interval Sobolev measures as the reflected numerator. The norm
derivative inserts the first normalized logarithmic test. Fix the
finite cutoffs, the bins and the orders of the test functions before the live
parameter heights. These losses are absorbed in the strict savings of
the comparison. A conjugation of an ordinary factor conjugates its
test and height with it, and retains its zeros.

In \eqref{eq:reflected-mixed-price} the two outer faces meet at
$m=m_\xi\le m_*$. To its left the face $-k\xi$ is constant.
To its right the other face increases with slope at least $k$.
Adding the prescribed monotone Lipschitz term gives the minimum
at the intersection.
\end{proof}

\paragraph{The finite cutoff condition.}
If $E_4(D)\le Dq$ for $q>0$, the original fourth moment bounds any
subclass with $3G/4>q$. Choose a set of cutoffs of cutoffs descending from
$T_0$ to $T_0-\gamma$ with $3v\gamma/4>q$. If every inverse is
long, the final count suffices for the fourth-moment estimate. Otherwise use the
first short inverse and apply Proposition~\ref{prop:reflected-mixed-gain}.
A sufficient condition on a retained central block is
\begin{equation}\label{eq:physical-bank-condition}
 d\mathcal W_\Delta(\xi,n,m)+\frac d2
     \bigl\{p(n_0-n)_++(1-p)(n-n_0)_+\bigr\}>q.
\end{equation}
Only offsets and lengths admitted by the analytic sources enter
this condition. If the source interval contains every intersection
$m_\xi$ and the slope test of the proposition holds, the continuous
zero-loss condition is
\[
 q<d\min_{0\le\xi\le4q/(3v)}
      \left\{p b\left(n,m_*-
                   \left(1+\frac{v}{dk}\right)\xi\right)
                   -\frac{k\xi}{2}\right\}
       +\frac d2\bigl\{p(n_0-n)_++(1-p)(n-n_0)_+\bigr\}.
\]
With a strict margin on compact admitted ranges, continuity permits
a finite set of cutoffs, intervals near the endpoints and arbitrarily small exponent
losses in \eqref{eq:physical-bank-condition}. At $n=n_0$, $p=1/2$,
this is the same cutoff comparison as \eqref{eq:row}.

\begin{proposition}[Local sufficient condition for a strict improvement]
\label{prop:strict-reflected-return}
Use the number-field inputs of the $B_*$ theorem of
\cite{MarkedV2} in its actual paired family. Suppose the mixed source of
Proposition~\ref{prop:reflected-mixed-gain} is available in every
working field and for the stated character families, on a fixed
neighbourhood of the two critical ordinary lengths
$(n_0(h_*),m_*)$, with $b(n,m)\ge b_0>0$ there. Suppose its
widths lie within the original prime supply. Then the half-plane
can be decreased by a positive amount, uniform in the number
field and character if the source neighbourhood and $b_0$ are
uniform.
\end{proposition}

\begin{proof}
At $\theta=B_*$ the existing comparison has
$E_4(h_*)=0$ at its only contact $(d,p)=(\delta_*,1/2)$, and
its other bounds are strict away from the contact. Within the
central block range, the penalty in \eqref{eq:reflected-native-price}
is strictly negative away from $n=n_0$. It suffices to improve a
neighbourhood of the four coordinates $(h_*,\delta_*,1/2,n_0)$.

Choose a single cutoff $T_0-\xi$ with $\xi>0$ sufficiently
small. An inverse in the long range saves $3v\xi/4$ by the
original fourth moment. If the inverse is short and $m$ is outside
a fixed small neighbourhood of $m_*$, either the current short
inverse or the current ordinary detector saves a fixed positive
amount in the count. This follows from $dk(m_*-m-\xi)$ and
$2dk(m-m_*)$, using the strict continuing detector inequalities
in \cite[Section~7]{Marked} beyond the affine domain. On the
remaining subclass \eqref{eq:reflected-mixed-price} is bounded
below by $p b_0-k\xi/2>0$. Thus all central classes have a strict
margin at the contact. The supplies, contour conditions, and floor,
principal and other block estimates of \cite{Marked} have strict
margins there. Outside the contact neighbourhood their compact
comparison has a strict margin. One can therefore use a single
finite approximation to the limiting joint moments and a fixed
positive loss smaller than all these margins. Their strictness
persists when $\theta$ decreases slightly and the comparison
lengths vary as in \cite{Marked}. The original Mellin continuation
and descent give the conclusion.
\end{proof}

At $m=m_*$ the improvement of the mixed moment over the initial fourth
is $dp\{W(n,m_*)-g(2m_*)/2\}$. At the contact $2n_0(h_*)>7/9$.
After division by their respective selected mark amplitudes, the
available diagonal fourths give the Cauchy bound
\[
 \sum |A_n S_m|^2\le (\sum |A_n|^4)^{1/2}(\sum |S_m|^4)^{1/2}.
\]
Its effective width improvement at the contact is $g(2m_*)/2$. A
positive margin requires a stronger estimate on the actual
ordinary pair.

\subsection{A finite comparison using the mixed ordinary source}
\label{subsec:finite-mixed-return}

In this subsection we apply the first-moment inequality of
Subsection~\ref{subsec:reflected-insertion} with explicit polynomial widths.

Over the working fields $F\supset\mu_{12}$, use
Theorem~\ref{thm:nov-p1-field} for the original paired ordinary
families, with widths
\begin{equation}\label{eq:general-P1}
 .369\le z\le.3888,\qquad z\le N\le1.15z,\qquad
 S<\frac{1-N-z}{2}+F(z),
\end{equation}
where $F$ is the function in Section~\ref{sec:mixed}. The upper
indices $N,z$ permit both actual factors to be shortened
individually. The estimate includes the original prime subproducts,
natural and redundant presentation zeros, inducing-character
exclusions, fixed ray twists and the two independent normalized
height tests, with the uniformity in the excluded ideals and Sobolev
orders of \cite{Marked}. In the mixed moment the two fixed rays
are those of the compensated numerator and the selected ordinary sum. Whole conjugation is permitted to put their moving
characters in the common orientation. The estimate concerns the original undivided marked sum.

\begin{theorem}[A finite curved-width comparison]\label{thm:numeric-field-mixed}
For every number field $K$ and every continuous unitary Hecke
character $\omega$,
\[
      L_K(s,\omega)\ne0\qquad
      (\Rea s>0.8733352).
\]
The possible simple pole of a norm character is permitted.
The bound also holds for Artin $L$-functions.
\end{theorem}

\begin{proof}
Put
\[
 \theta=.8733352,\quad h=.81436,\quad
 \ell=11/3-4\theta,\quad l_x=1+\ell-h,\quad l_y=h-2\ell.
\]
Use $\kappa=374887/500000$ and the three count branches in
Section~7 of \cite{Marked}, with $B_C=1,L_C=2$ in their limiting
scalar formulas. The original initial branch is admitted on
$[15/64,9/16]\times[9/32,1/2]$ and
$[15/64,17/32]\times[1/4,1/2]$. For the improved branch use
\[
 g_0=.05805911927,qquad g_1=.07599618491,qquad
 (d,p)\in[189/512,15/32]\times[15/32,1/2].
\]
Isolating $r_*$ in $(.752322053813,.752322053815)$ and substituting
in the formulas of \cite{Marked} shows that this line is strictly
below its ideal tangent. Its detector domain is
$[.7335,7/9]$ in the limiting formulas. Above the upper endpoint
the original continuations are used. All original conditions are
strict on the closed admissibility rectangles. In particular
$\ell/h-z(.7335)>.07727$, where $z(r)=(1-r)/2+g(r)$.

The repaired finite paired construction of \cite{MarkedV2}
supplies the line with fixed strict losses. The right endpoint
may be taken strictly below $7/9$ and arbitrarily close to it.
At the lower endpoint $.7335$ use the $.734$ width by
length shortening.

We describe the mixed part of the rational comparison. Put
$\epsilon=10^{-11}$. On a closed amplitude box
$[d_-,d_+]\times[p_-,p_+]$ let $E_+$ be an upper bound on
$E_4(h)$ computed by clearing its positive denominator $J$.
For a box not already estimated by the initial fourth, put
\[
 q=\frac{\max(0,E_+)+2\epsilon}{h},\qquad
 S_D=\frac34(1-d_+)-\frac9{100}+\frac{d_-p_-}{4},
 \qquad D_-=h-\frac{E_++\epsilon}{S_D}.
\]
Here $S_D$ is a lower bound on $\partial_D E_4(D)$ since
$R\ge1-d$. The checks give $S_D>q$ and $19/25<D_-<h$.
Consequently
\[
 E_4(D)\le-\epsilon\quad(D\le D_-),\qquad
 E_4(D)\le Dq-2\epsilon\quad(D_-\le D\le h).
\]
The left statement uses the affine central exponent on $[19/25,D_-]$.

Consider the central block interval of
\eqref{eq:reflected-native-price}. For $n\le n_0(D)$, apply the mixed
source with cap $N=n_0(D)$. Replacing $n$ by this cap reduces the
effective width by $(n_0(D)-n)/2$. Its loss in the first-moment
exponent is $dp(n_0(D)-n)/2$, precisely the left contour saving.
For $n\ge n_0(D)$ use $N=n$ until
$n=n_0(D)+2q/(d(1-p))$. Larger $n$ in this interval are estimated by
the right contour and the initial fourth. Thus the mixed source
needs only caps in
\[
 1-l_y/D_-\le N\le
    1-l_y/h+\frac{2q}{d_-(1-p_+)}+\epsilon.
\]
There is no restriction on the smaller actual length of the
left block beyond the original support and componentwise
shortening.

Write $m_*\in[m_-,m_+]$, $k\in[k_-,k_+]$, and
$v\in[v_-,v_+]$ for the directed bounds on the same box.
For example, if $U_0=1-p(1+6g_0-4g_1)$ and $J$ has bounds
$0<J_-\le J_+$, one may take
\[
 m_-=(1+d_- (U_0)_-/J_+)/3,\quad
 m_+=(1+d_+(U_0)_+/J_-)/3.
\]
Use final offset $\gamma=4q/(3v_-)+\epsilon$. All-long parameters
save $3v\gamma/4>q$ in the initial fourth. At the first short
inverse, its same-zero ordinary companion needs only
\[
 m_*-\gamma-\frac{4q}{3dk}-o(1)\le m\le
 m_*+\frac{2q}{3dk}+o(1).
\]
The complement is estimated by the current inverse or ordinary count
and the initial fourth. The lower inverse condition
$2m_--\gamma-2q/(3d_-k_-)-\epsilon>.7335$ and the strengthened
upper continuation conditions (I6)--(I9) hold on all mixed boxes.

The latter give count deficits greater than $4q/3+\epsilon$.
These checks apply before the source is used.

On the remaining mixed lengths the first face minimization in
Proposition~\ref{prop:reflected-mixed-gain} applies with
$b(m)=F(m)-g(2m)/2$. The continuous envelope also decreases in the
offset on $[0,\gamma]$. To verify the latter one uses
\[
 0<-b'(m),\qquad
 \frac{k_-}{2}
     +p_+\Bigl(1+\frac{v_+}{d_-k_-}\Bigr)\min b'(m)>0 ,
\]
checking the two derivatives at the seam if the length enclosure
meets it. The least mixed margin is therefore bounded below by
\begin{equation}\label{eq:directed-mixed-min}
 d_-\left[p_- b\left(m_+-\gamma
         \Bigl(1+\frac{v_-}{d_+k_+}\Bigr)\right)
                     -\frac{k_+\gamma}{2}\right]-q .
\end{equation}
A finite early cutoff mesh gives the same strict sign after
arbitrarily small losses, by \eqref{eq:physical-bank-condition}.

This supplies uniform first-moment estimates for both
ordinary halves in the common norm tests of \cite{Marked}.

For completeness, the rational comparison uses closed boxes and
tensor Bernstein bounds. For the margins clear the denominator
of the admitted branch. On a box rescaled to $[0,1]^2$, the
coefficient of Bernstein index $(i,j)$ and bidegree $(a,b)$ for
$\sum C_{uv}X^uY^v$ is
\[
 \sum_{u\le i,\,v\le j}
 C_{uv}\frac{\binom{i}{u}\binom{j}{v}}
               {\binom{a}{u}\binom{b}{v}}.
\]
First test an initial margin $-E_4(h)>\epsilon$ on any admitted
branch. Then test $\eqref{eq:directed-mixed-min}>\epsilon$ and
the source, contour and continuation inequalities on the
improved branch. Otherwise bisect the longer normalized side.

The top cover has $43$ rectangles treated by the initial estimate and $84$ mixed rectangles, at
depth at most $25$. On the mixed rectangles the ranges and directed
lower bounds are
\[
\begin{array}{lc}
 \toprule
 \text{quantity}&\text{bound or enclosure}\\
 \midrule
 D_-&>.81422795\\
 m&(.37258594,.38119992)\\
 N&(.42558068,.42627047)\\
 N/m&(1.11658,1.14343)\\
 \eqref{eq:directed-mixed-min}&>1.70\cdot10^{-9}\\
 \text{remaining }Z\text{ exponent}&>1.37\cdot10^{-9}\\
 \bottomrule
\end{array}
\]
The fourth-moment source bounds the other edge at $D=19/25$ with
margin greater than $.00584$ in the uncapped central exponent.
The edges treated by the earlier estimate, at $D=1/200,19/25$ have margins greater than
$.03389,.00238$. The left and right reference margins, the
short-block margin and the prime-width margin on the union requiring
the reflected estimate have directed lower bounds
$.0001748,.0004788,.0004689,.0010347$, respectively.

The low-amplitude replacement $C_{\rm aff}(D)$ gives an
additional margin greater than $.0002669$ beyond $1/200$.
The floor at $a=509/1000$ has margin greater than $.001539$.
The other geometric, small-parameter and principal conditions are
strict. In particular $\ell/h>.21$, $l_y/h\in(.53,.7)$,
$2l_x-l_y-\ell>0$, and $G_0=2(l_y-l_x)/3-(l_x+l_y)/4<-.13$.

For the initial coefficient-two fourth moment on
$3/10\le n\le47/100$, take $S<s_n=(1-2n)/2\le.2<\ell/h$.
Then $2n+2S<1$.
The smaller cap $3D/40$ in the old scalar comparison is not
used for this reflected block computation. On the lower
conductor interval use the earlier estimate, and on the
remaining block lengths use the checked original reference
estimate with its original contours. All tests are strict, so
the width decrements, the top conductor buffer, the finite
height controls and the ordinary and arithmetic discretizations
may be fitted inside their common margin. In particular the
upper conductor range can be increased slightly beyond $h$.

The direct estimate still has exponent $C(\theta)$ because
$l_x+l_y=1-\ell$ and $\theta=11/12-\ell/4$. Insert the mixed
estimate at the first-moment step of the original reflected
numerator, before the Mellin comparison. The same
principal and floor calculations, whole reciprocal and shifted
numerator, and the Mellin argument of \cite{Marked} now apply
with a strict saving. Only the independently available
$\kappa$ enters the older prime-width estimate. The contradiction
uses the true $\beta$ of the working family. Base change
and the usual induction give the asserted conclusions.
\end{proof}

\subsection{The infimum of the reflected comparison with initial moments}
\label{subsec:pure-native-infimum}

In this subsection we find the threshold of the comparison when only the
initial detector moments are used with the ordered ordinary estimate of
Section~\ref{sec:ordered-width}.

Use the initial inverse and ordinary detector moments and the
limiting initial ordered ordinary improvement of
Corollary~\ref{cor:native-ordered-limit}. Thus $g_0=g_1=0$ in
the detector, and for a tested ordered pair $(N,z)$ the mixed
ordinary width is bounded by $(1-N-z)/2+F_{\rm nat}(z)$.
We apply the original reflected contours of \cite{Marked},
with the optional refinements of the count arising from the
same zero and the finite finite set of cutoffs of
Proposition~\ref{prop:reflected-mixed-gain}. In this subsection
the comparison uses the unpadded limiting lengths. Every
analytic application uses strict moment widths and finite
cutoffs.

\begin{theorem}[Exact infimum for the initial reflected comparison]
\label{thm:native-reflected-optimum}
For targets in a neighborhood of the contact, the infimum in
this comparison is
\[
 \theta_{\rm nat}=0.87335440560131603646\ldots .
\]
It is isolated by the contact equation below, with the tuned
length
\[
 h_{\rm nat}=0.81436993856967915613\ldots .
\]
The strict half-plane $\Rea s>\theta_{\rm nat}$ is zero-free for
unitary Hecke $L$-functions over all number fields, with the
possible simple poles of the norm characters permitted.
\end{theorem}

\begin{proof}
At $p=1/2$ put
\[
 d_0(\theta)=\frac{\theta-1/2-\ell/2}{1/2+\ell},
 \qquad \ell=11/3-4\theta .
\]
On the top conductor edge with $n=n_0(h)$,
\[
 E_4(h)=\frac12+\frac\ell2+d\left(\frac12+\ell\right)-\theta
       +h\left(\frac34R-\frac5{12}-\frac d8\right).
\]
Consequently at $d=d_0(\theta)$ the required saving
$q=E_4(h)/h$ is independent of $h$. Here the initial moment and its corresponding count branches agree. For the old branch, if
$C_o=1-1/(6\kappa)$ and $D_o=5/2-1/(3\kappa)$, then
$3C_o-D_o=1/2-1/(6\kappa)>0$ shows that its count is larger
on this parameter.

At every point of the contact rectangle put
\[
 \begin{gathered}
 q=E_4(h)/h,\qquad \gamma=\frac{4q}{3v},\qquad
 z_\gamma=m_*-\gamma\left(1+\frac{v}{dk}\right),\\
 \mathcal M(d,p;\theta,h)
   =d\bigl(pF_{\rm nat}(z_\gamma)-k\gamma/2\bigr)-q.
 \end{gathered}
\]
The same-zero comparison follows from
\eqref{eq:reflected-mixed-price}. At the critical point $p=1/2$,
$k=1/2$, $J=5/2-2d$ and
\[
 Q=\frac{20-61d+33d^2}{3}=8Jq,\qquad
 z_\gamma=\frac{(7d-8/3)(5/6-d/2)}{3dv}.
\]
The contact equation is
\begin{equation}\label{eq:native-exact-contact}
 F_{\rm nat}(z_\gamma)=\frac{Q}{12dv}
            \qquad \bigl(d=d_0(\theta)\bigr).
\end{equation}
Equivalently, substitute
$b=3-1/z_\gamma+Q/(3dvz_\gamma)$ and $y=z_\gamma$ in the
logarithmic equation of Corollary~\ref{cor:native-ordered-limit}.

The tuned conductor cutoff is determined by the additional condition
$\mathcal M_d(d_0(\theta),1/2;\theta,h)=0$.
Writing $q=s_0(d)+[\frac12+\frac{\ell}{2}
+d(\frac12+\ell)-\theta]/h$ at $p=1/2$, this condition is linear
in $1/h$ with nonzero coefficient.

Directed evaluation of the logarithmic equation isolates the
contact at
\[
 \begin{gathered}
 .8733544056013160364<\theta_{\rm nat}
                           <.8733544056013160366,\\
 .81436993856967914034<h_{\rm nat}
                           <.81436993856967916852 .
 \end{gathered}
\]
The margins at the two displayed endpoints lie respectively in
\[
 (-3.53612,-3.53609)10^{-19}
     \qquad\text{and}\qquad (8.47485,8.47488)10^{-19}.
\]
The derivative of $\mathcal M(d_0(\theta),1/2;\theta,h)$ along
the critical point lies in $(6.0053,6.0058)$. Thus the equation
has a unique root there.

On $[.424,.428]\times[.4998,1/2]$ the directed bounds give
\[
 .41085<\mathcal M_{dd}<.47564,\qquad
 -.01559<\mathcal M_p<-.01288 .
\]
These follow by implicit differentiation of the logarithmic
equation and evaluation on $100\times20$ closed boxes.
The optimized mixed margin as a function of the offset is
strictly decreasing there, with derivative lying between
$-.03072$ and $-.00222$. The required saving and length at the intersection are in
$(.00010482,.00020963)$ and $(.37410,.37674)$, respectively.

The inequalities for the ordinary and inverse lengths, the total
prime width and the ratio of the ordinary lengths are strict. Therefore
$\mathcal M\ge0$ on the contact rectangle at $\theta_{\rm nat},h_{\rm nat}$,
with equality exactly at $(d,p)=(d_0(\theta_{\rm nat}),1/2)$.

On the complement take the rational centers
$\theta_Q=.87335440560131603646$ and
$h_Q=.81436993856967915613$. The same directed comparison as
in Subsection~\ref{subsec:finite-mixed-return} uses a convex
piecewise affine lower bound for $F_{\rm nat}$, with lower
tangent intervals on a grid of spacing $.00004$ and a strict
loss $2\cdot10^{-11}$. If the source cap must be raised from
$m$ to $z$, use the exact effective improvement
$F_{\rm nat}(z)-(z-m)/2$. The source caps are chosen before
the live heights. On the unclamped branch the minimum of the
directed offset envelope is taken at its endpoints or an
affine junction. On the clamped branch the width after this
charge increases with $m$, so the lower length endpoint
suffices together with the worst linear offset required saving.

The exterior top cover has $48$ rectangles treated directly and
$126$ mixed rectangles at depth at most $25$. The original-scale
margin is greater than $1.4240\cdot10^{-8}$ after the directed
allowances, with shorter source caps in $(.36849101,.38120822)$ and
ratio less than $1.159010$. The three lower conductor edges
and the inequalities for the left and right contours, prime width,
short lengths, $d\le1/8$ and the lowest bin are strict.
The parameter enclosures above differ from
the rational centers by less than $4\cdot10^{-17}$, within the
separate $10^{-11}$ allowances. The verification
\path{certify_all_field_reflected.py} checks this exterior.

A slight increase of $\theta$ with $h=h_{\rm nat}$ decreases
the required saving at each fixed $(d,p)$ and makes the mixed margin
strict throughout the contact rectangle. This uses
$\partial_\theta E_4(h)=-3-8dp$ and the bound
$-1.102<\partial_q\mathcal M<-1.007$. It leaves the exterior
certificate strict.
Corollary~\ref{cor:actual-native-limit} and the initial inverse
inputs of \cite[Section~3]{Gao} supply the strict moment widths
of this comparison. The required finite width and height
choices then follow from the reflected numerator argument.

The Mellin contradiction proves the strict half-plane.

Conversely, at the parameter $d=d_0(\theta),p=1/2$ the last long
inverse requires set of cutoffs length at least $\gamma=4q/(3v)$.
The first short inverse has its least possible directed
margin at the length at the intersections of
Proposition~\ref{prop:reflected-mixed-gain}. At these lengths,
the last required offset, or offsets approaching it, give
precisely $\mathcal M(d_0(\theta),1/2;\theta,h)$. The limiting
ordered moment gives at most $F_{\rm nat}$ there. For
$\theta<\theta_{\rm nat}$ sufficiently close to it the
margin is negative. As the critical required saving agrees for all
admissible $h$ in the reflected contour corridor, altering
$h$ does not remove this comparison obstruction. This proves
the claimed infimum for the specified initial reflected
comparison.
\end{proof}

\subsection{The first marked stage in Hu's paired family}
\label{subsec:nov-one-stage}

In this subsection we prove the one-stage estimate used for the prior zero
bound in Subsection~\ref{subsec:curved-final}.

We use the stage with zero increment at the preceding step and zero supporting line in
\cite[Theorem~8.21]{MarkedV2}. For its equal-anchor ordinary moment and its
inverse moment, retain the paired characters
\[
 \mathcal X_y^{\mathrm{or}}=
 \{\theta\overline{\chi_\bullet(y)},\ \psi\theta\overline{\chi_\bullet(y)}:
           \theta\in\Theta\}
 \ \cup\ \text{their whole conjugates}.
\]
Here $\Theta$ contains the fixed finite coefficient, reciprocity and
unit characters. Choose $\psi$ in Hu's orientation. In a block with
fixed unitary anchor $\omega_0\in\{1,\psi\}$ the live prime coefficients
are $\omega_0^{-1}$ times their fixed finite coefficients, so the
actual prime characters are finite twists of the common moving
character. The choice of anchor and prime coefficients is synchronized
in each block. The mixed ordinary factors with different anchors
enter later through Theorem~\ref{thm:nov-p1-field}.

\begin{proposition}[One stage with zero initial increment]\label{prop:nov-one-stage}
Put
\[
 R_0=191/250,\quad R_1=367/500,\quad k=460859/10^6,\qquad
 g_1(r)=\frac{13047}{460859}\left(1-\frac r{R_0}\right).
\]
For each fixed $R_1\le r<R_0$ and strictly smaller rectangular lengths
than $r$ and $(1-r)/2+g_1(r)$, the joint inverse and equal-anchor
ordinary moments hold in the paired family above in the regime
$\beta_\omega\ge51/100$.
Their constants have the original fixed-type and polynomial-height
uniformity. This stage uses neither (LH) nor (UO).
\end{proposition}

\begin{proof}
For the initial rectangles and the detector cutoffs $w\ge R_0$, use
Hu's initial marked inverse estimate and Gao's coefficient-two
ordinary estimate. At stage zero the lower width at cutoff $w$ is
$(1-w)/2$ with a fixed positive decrement. The initial inverse
condition is strict because $2w+8(1-w)/2=4-2w<3$. At the
unmarked end use the stated unmarked estimates. Thus the proof of the
cutoff-range lemma of \cite[Section~8]{MarkedV2} at stage zero gives the
actual earlier moment bounds, without an incoming supporting-line
margin.

The variable-length detector in that section uses the larger
auxiliary character set only to contain the actual block and the
actual twisted prime components when estimating their logarithms or
logarithmic derivatives. The restricted union
$\mathcal X_y^{\mathrm{or}}$ contains all of them. The fixed unit characters
multiply these by members of $\Theta$ and does not change the
unitary anchor. For each parameter we form the buffered zero maximum over
this union and the actual height intervals. Both detecting sums are then
chosen at the same attaining zero. When the selected detecting sum has
anchor $\omega$ in the canonical orientation, express the same
actual prime character with coefficient $\omega^{-1}$ times its
original finite coefficient. Thus every short count uses an initial
paired moment on its actual detecting sum. Conjugating the entire block
and its test handles the other sign. For the amplified long count
the unmarked inverse input is Hu's oriented one on the same
presentation, including the norm modes. This replaces the only
use of (UO) in the detector and counts.

The transformations preserve the restriction on live coefficients.
In the inverse part, the identity $C\xi\leftrightarrow\mu_F\xi G_0$
of the proof of the paired joint moment theorem in \cite{MarkedV2}
keeps the fixed factor $\xi$ and only changes finite coefficient
characters. The selected prime extraction and all coprimality
expansions preserve the original live positions. A forced or
colliding position contributes a scalar, so its power of the
anchor is not part of a new live detector. In the ordinary part
the second CRT kernel carries $\chi_I(j)$ and
$\overline{\chi_J(-j)}$ for an incoming $\chi$ orientation, and their
conjugates for an incoming $\overline\chi$ orientation. This follows
from \cite[Lemmas~12.9--12.10]{NF3}. Taking the entire conjugated
second factor inside its absolute value gives the common original
orientation since $\chi_J(-1)=1$. Finite unit and reciprocity factors
again act through $\Theta$. Reflection of an ordinary factor restores
its orientation by conjugating the whole reflected factor. Its
reference bound is Gao's ordinary input, with the actual test functions
and norm phases. The equal-anchor regular comparisons therefore use the
restricted detector just described. The phase choices do not certify
a detector for two mismatched live unitary anchors.

For the exact stage checks, let $H=r/R_0$, $u=(1-H)/6$ and
$Y=(1/k-2)u=g_1(r)$. Put $S=(1-r)/2+Y$, $s=S-u$,
and $w_+=R_0+2u(1/k-4/3)/H$ before cutoff padding. At $r=R_1$,
\[
 H=367/382,\qquad u=5/764,\qquad Y=195705/176048138.
\]
The first large-value margin before its positive required saving is
\[
 H F_{\mathrm{high}}
 =H\{5/6-5R_0/4+k(R_0-1/2)\}
 \ge\frac{15047}{143250000000}>1.05\cdot10^{-7}.
\]
The following strict endpoint bounds hold throughout the interval
by affineness after positive denominators are cleared:
\[
 \frac7{50}-S/H>0.0004069,\qquad
 \frac9{10}-r-S-4u>0.00571,\qquad
 \frac4{15}-3u-r/3-Y>0.0012548.
\]
Conditions 2--14 of the stage also retain positive endpoint margins.

The full rational endpoint calculation is in
\texttt{check\_first\_stage.py}.
The last inequality is the required estimate for small sixth-power-free parts.
Here $u\le5/764<1/100$. Apply the joint induction and the packed
ordinary stage of \cite[Theorem~8.21 and Proposition~A.4]{MarkedV2}
with the initial rectangle, zero increment at the preceding step and
zero supporting line. The only earlier moment calls are initial.
Choose the positive stage margin first, then the cutoff padding,
strict width decrements, prime mesh, and finite test and height
orders. The same estimate therefore holds down to $R_1$ at
strict widths.
\end{proof}

\begin{theorem}[Unconditional unitary half-plane]
\label{prop:log-stage-return}
For every number field $K$ and every continuous unitary Hecke
character $\omega$ of $K$,
\[
       L_K(s,\omega)\ne0\qquad(\Rea s>0.87334470),
\]
with the possible simple pole of a norm character permitted.
For a finite-dimensional continuous unitary Weil representation
the same bound holds, with the norm-character pole
multiplicities given by Frobenius reciprocity.
\end{theorem}

\begin{proof}
Use the initial logarithmic ordinary improvement of
Corollary~\ref{cor:actual-native-limit}, and the extended first stage
in the paired family from Proposition~\ref{prop:nov-one-stage}. The
affine count uses
\[
 g(r)=\frac{13047}{460859}\left(1-\frac{r}{191/250}\right)-10^{-9},
 \qquad .734\le r\le7/9,
\]
with the initial continuation above $R_0=191/250$.
The spectral estimates use strict widths and their stated
finite-order and unitary norm conventions.

For $\theta=.87334470$, $h=.81575722$, use the reflected
contours and prime width estimates of Subsection~\ref{subsec:finite-mixed-return},
with the initial logarithmic improvement and the one-stage count above.
Use $\kappa=374887/500000$ directly from Gao's prior bound
$B_2<(1+\kappa)/2=.874887$. The one-stage count
is admitted on $[.362,15/32]\times[15/32,1/2]$. The cover has
$35$ directly estimated and $214$ mixed rectangles at the top, at depth
at most $28$. The actual source caps satisfy
\[
 .36738136<z<.38027867,\qquad
 .42465930<N<.42614909,\qquad
 1.11705<N/z<1.158893 .
\]
The mixed margins are greater than $7.88\cdot10^{-10}$.
Use the same directed logarithmic tangent minorant as in
Subsection~\ref{subsec:pure-native-infimum} and minimize the
piecewise affine offset envelope at its junctions and endpoints.

The smaller $ .20$ numerical density cutoff for the old reference
is valid because the reflected contour range starts at $1/50$,
and all four reference inequalities are checked on their enlarged
domain. Their respective left, right, short-block and prime width margins
exceed $.0000206,.0004145,.0002227,.0008566$. The low-amplitude
replacement has margin greater than $.0000294$ beyond $1/200$,
and the floor at $a=509/1000$ has margin greater than $.0011029$.

The lower initial and both old conductor edges, and the remaining
geometric and principal tests, have strict margins. The rest of
the proof is the original finite-height argument for the reflected
numerator and reciprocal Mellin continuation. Base change and
unitary induction give the stated conclusions.
\end{proof}

For a simpler finite certificate one may use instead
$4.55(.3888-z)^2+39(.3888-z)^3+.00031(.3888-z)-10^{-9}$,
the shorter first stage down to $37/50$, and $h=.8116$. The
same comparison gives $0.873350$; its directed verification has
$35$ directly estimated and $24$ mixed terminal rectangles.

\subsection{The reflected comparison from a common width function}
\label{subsec:coupled-return}

In this subsection we use the coupled moments to strengthen the conductor
comparison of Subsection~\ref{subsec:reflected-insertion}.

Use $f,\phi$ from \eqref{eq:coupled-profile} and the affine count
\[
 g(r)=g_0-g_1r,\qquad
 (g_0,g_1)=(.0538833086,.0705007472).
\]
On $[.734,.7776]$ this line is strictly below
$f(r/2)-10^{-10}$. Indeed the supporting line at $r=.7523$
has intercept greater than $g_0$ and negative slope greater
than $-g_1$. The initial continuation supplies the comparison
at larger lengths. The detector rectangle is
$[.365,15/32]\times[.46,1/2]$. Use the earlier
$\kappa=.7466895$, as permitted by Theorem~\ref{prop:log-stage-return}.

\paragraph{A fixed short width.}
Let $a=.734$ and use one earlier inverse width and the corresponding
equal ordinary width at $a$ and $a/2$. Denote their common strict width
by $\sigma_a$, and let $c\in[.725,a]$. At cutoff $T=3c/2$ a long
inverse gives count exponent at most $1/6+vT$. Otherwise the
current short inverse or ordinary factor has length $r'\ge c$
or $2m'\ge c$, respectively. For lengths up to $a$ use the width
$\sigma_a$ after shortening. For larger lengths the available
short bracket is at least $a+2p\sigma_a$. This follows from
\[
 \frac{d}{dr}\left(r+2p\left(\frac{1-r}{2}+\phi(r)\right)\right)>0
\]
on the paired range and its initial continuation. The corresponding
equal ordinary bracket is the same with $r=2m'$. Beyond its last
marked range the original unmarked continuation gives the endpoint
bracket. Thus the additional count bound is
\begin{equation}\label{eq:nov-clipped-count}
 R_c=\max\{1/6+3vc/2,\ 1-d(c+2p\sigma_a)\}.
\end{equation}
Use either $c=a$, or the crossing
\[
 c=\frac23\,\frac{5/6-2dp\sigma_a}{v+2d/3}
\]
when it belongs to the displayed interval. This count uses the
fixed earlier width before any present numerator estimate.

In the common-function comparison take
$\sigma_a=(1-a)/2+f(a/2)-2\cdot10^{-10}$.

\begin{theorem}[Common-function number-field bound]
\label{thm:coupled-reflected-optimum}
The infimum for nearby targets in the reflected comparison with the
fixed common width function \eqref{eq:coupled-profile} and the displayed
fixed affine detector is
\[
 \theta_{\mathrm{pair}}=.87333382224995336020\ldots .
\]
It is the contact \eqref{eq:coupled-exact-contact}, with tuned
cutoff $h_{\mathrm{pair}}=.817329273019808936\ldots$.
For every number field $K$ and every continuous unitary Hecke
character $\omega$,
\[
        L_K(s,\omega)\ne0\qquad(\Rea s>\theta_{\mathrm{pair}}).
\]
The possible simple pole of a norm character is permitted.

The same bound holds for finite-dimensional continuous unitary
Weil representations, with the norm-character pole multiplicities.
\end{theorem}

\begin{proof}
Write $b_c(z)=f(z)-g(2z)/2$. At the top edge put
\[
 q=E_4(h)/h,\qquad \gamma=4q/(3v),\qquad
 z_\gamma=m_*-\gamma(1+v/(dk)),\qquad
 \mathcal M=d\{p b_c(z_\gamma)-k\gamma/2\}-q .
\]
The affine count and the same-zero mixed comparison
\eqref{eq:reflected-mixed-price} give this margin at the last
required offset. On the critical point $p=1/2$, set
\[
 d=d_0(\theta)=\frac{\theta-1/2-\ell/2}{1/2+\ell},\qquad
 J=3v+2dk,\quad U_0=1-p(1+6g_0-4g_1),\quad
 R=1/6+v(1+dU_0/J).
\]
The $\!h^{-1}$ term in $q=3R/4-5/12-dp/4+
[1/2+\ell/2+d/2+2dp\ell-\theta]/h$ vanishes on this parameter.
The contact equation and tuning condition are
\begin{equation}\label{eq:coupled-exact-contact}
 \mathcal M(d_0(\theta),1/2;\theta,h)=0,\qquad
 \mathcal M_d(d_0(\theta),1/2;\theta,h)=0 .
\end{equation}
First solve the $h$-independent equation for $\theta$, then use
the second, linear in $1/h$, to determine $h$.

Directed rational evaluation isolates the contact by
\[
 \begin{gathered}
 .87333382224995336020<\theta_{\mathrm{pair}}
                  <.87333382224995336021,\\
 .81732927301980893552<h_{\mathrm{pair}}
                  <.81732927301980893635 .
 \end{gathered}
\]
The two endpoint margins lie in $(-1.30570,-1.30569)10^{-20}$
and $(5.11545,5.11546)10^{-20}$, and the critical point derivative
lies in $(6.42110,6.42126)$. On the contact rectangle
$[.424,.428]\times[.4998,1/2]$, differentiating the rational
formulas on $100\times20$ closed boxes gives
\[
 \begin{gathered}
 .41299<\mathcal M_{dd}<.47107,\qquad
 -.01408<\mathcal M_p<-.01192,\\
 -.04704<\partial_\xi\{d[p b_c(m_\xi)-k\xi/2]\}<-.02798,\qquad
 -1.155<\partial_q\mathcal M<-1.091 .
 \end{gathered}
\]
Here $m_\xi=m_*-\xi(1+v/(dk))$ and $0\le\xi\le\gamma$.

The source and count conditions are strict on that rectangle.
It follows that the minimum at the contact parameters is the
single point $(d_0(\theta_{\mathrm{pair}}),1/2)$. At fixed $h$,
$\partial_\theta q=-(3+8dp)/h$. Thus increasing $\theta$
makes the margin positive on the entire rectangle.
The directed local calculation is in
\path{check_coupled_contact.py}. The support and count conditions are in
\path{check_coupled_return_guards.py}.

On the complement use the comparison of
Subsection~\ref{subsec:finite-mixed-return}, with
$\theta_Q=.87333382224995336020$ and $h_Q=.817329273019808936$.
If the ordered source cap $z$ is raised from the actual length
$m$, use $f(z)-(z-m)/2$ for the added width. The lower length
endpoint suffices in the clamped sector since this width after
subtracting $g(2m)/2$ is increasing in $m$. The remaining
offset envelopes use their endpoints, seams and stationary
points. Apply \eqref{eq:nov-clipped-count} along with the initial
and affine counts as before. There are $88$ directly estimated
and $67$ mixed terminal rectangles, of depth at most $24$.

The mixed margin exceeds $3.8994\cdot10^{-8}$
and the used caps satisfy
\[
 .36728432<z<.38069359,\qquad
 .42401242<N<.42500020,\qquad N/z<1.155473 .
\]
The original reference, geometric, floor and lower edge tests
are strict. The cutoffs $\theta_Q,h_Q$ are within the reserved
allowances of the tuned values, and a slight increase of $\theta$
preserves the exterior cover. A separate finite cover at
$\theta=.87333385$, $h=.817329273$ uses $65$ directly estimated and
$214$ mixed terminal rectangles, with mixed margin above
$6.5045\cdot10^{-10}$. Both computations use
\path{certify_all_field_reflected.py}.

Theorem~\ref{thm:coupled-moments} supplies the strict widths
in this comparison unconditionally in the paired
families. With all scalar margins positive, choose strict
moment widths, cutoff and prime meshes, then the finite orders of the test functions before the live heights. The reflected numerator and
the reciprocal Mellin continuation give the character assertion.
The same base change and induction as in
Theorem~\ref{prop:log-stage-return} give the remaining assertions.

Conversely, on the critical point near the contact the affine
count is smaller than the initial and old counts, and than
\eqref{eq:nov-clipped-count}. For the initial count this follows
from $g(2m_*)>0$ at its crossing, and the original old count
is larger than the initial one by $3C_o-D_o>0$ as above.
For the fixed-width count the short term alone exceeds the affine count by more than
$.003159$ at $c=a$, and increases as $c$ decreases.
The last long inverse requires offset at least $\gamma$.

At $n=n_0(h)$ the two short faces meet at $m_\gamma$;
the fixed source then gives exactly the margin
$\mathcal M$ there in the limiting comparison. Since this
critical point required saving is independent of $h$, a negative critical
margin persists for every admissible cutoff when $\theta$
is slightly below the contact. This proves the asserted
infimum for the fixed comparison.
\end{proof}

\begin{corollary}[Refined unconditional number-field bound]
\label{cor:refined-common-return}
For every number field $K$ and every continuous unitary Hecke
character $\omega$,
\[
       L_K(s,\omega)\ne0\qquad(\Rea s>.87333365265).
\]
The norm-character poles and the unitary Weil conclusion are
as in Theorem~\ref{thm:coupled-reflected-optimum}.
\end{corollary}

\begin{proof}
Use the width function $f_{\mathrm r}$ of Corollary~\ref{cor:coupled-refined}.
At $r_0=.7529$ take
\[
 g_1=-\tfrac12 f_{\mathrm r}'(r_0/2),\qquad
 g_0=g_1r_0+f_{\mathrm r}(r_0/2)-2\cdot10^{-10}.
\]
Convexity puts this line strictly below the earlier curved width.
Use the fixed prime width \eqref{eq:nov-clipped-count} at
$\sigma_a=(1-a)/2+f_{\mathrm r}(a/2)-2\cdot10^{-10}$,
$a=.734$, and retain the detector rectangle of
Theorem~\ref{thm:coupled-reflected-optimum}.

At $\theta=.87333365265$, $h=.81725263133$, the directed
cover has $65$ directly estimated and $2890$ mixed terminal rectangles,
of depth at most $43$. Its mixed margin exceeds
$1.96\cdot10^{-14}$ after the separate $10^{-11}$ allowances.
The source caps obey
\[
 .36774063<z<.38017290,\qquad
 .42405223<N<.42504703,\qquad N/z<1.154369 .
\]
The floor margin exceeds $.0005701$ and the old, initial,
reference, contour and principal tests are strict. The same
finite cutoff and height ordering gives the claimed half-plane.

The verification uses \path{certify_all_field_reflected.py} with
the refined common-function option.
\end{proof}

\subsection{Distinct inverse and ordinary detectors}
\label{subsec:split-reflected-return}

In this subsection we allow different affine bounds in the inverse and
ordinary counts of Subsection~\ref{subsec:coupled-return}.

Let $g_I(r)=g_{I,0}-g_{I,1}r$ and
$g_O(r)=g_{O,0}-g_{O,1}r$ be admissible short inverse and equal
ordinary lines. Put $A_j=p(1+2g_{j,0})$ and
$k_j=1-p(1+2g_{j,1})$ for $j=I,O$. The crossing is
\begin{equation}\label{eq:split-detector}
 \begin{gathered}
 v=5/6-d,\qquad J=(k_I+2k_O)v+2dk_Ik_O,\\
 T_0=\frac{(5/6)(k_I+2k_O)-d(2k_O A_I+k_I A_O)}{J},\\
 m_*=\frac{k_I T_0+A_I-A_O}{k_I+2k_O},\qquad
 r_*=T_0-m_*,\qquad R=1/6+vT_0 .
 \end{gathered}
\end{equation}
Thus $R=1-d(A_I+k_Ir_*)=1-d(A_O+2k_Om_*)$.

\begin{proposition}[The reflected exponent with two detectors]
\label{prop:split-reflected-price}
At offset $\xi$ with a preceding long inverse at offset
$\xi-\Delta$, let $r,m$ be current short lengths with
$r+m\ge T_0-\xi$. Use the same mixed source as in
Proposition~\ref{prop:reflected-mixed-gain}, now with
$b(n,m)=W(n,m)-g_O(2m)/2$. The improvement over the initial fourth
is at least $d\mathcal W_\Delta^\times$, where
\begin{equation}\label{eq:split-reflected-price}
 \mathcal W_\Delta^\times
  =p b(n,m)+\frac{k_O(m-m_*)}{2}
       +\frac12\max\left\{\frac{v(\xi-\Delta)_+}{d},
                       k_I(m_*-m-\xi),2k_O(m-m_*),0\right\}.
\end{equation}
If $p\,\partial_m b+(k_O-k_I)/2<0<p\,\partial_m b+k_O/2$
on the interval containing the crossing, the least value is
attained at $m_\xi=m_*-\xi-v(\xi-\Delta)_+/(dk_I)$.

For $\Delta=0$ this value is
\begin{equation}\label{eq:split-offset-price}
 p b(n,m_\xi)-\frac{\xi}{2}
   \left[k_O+\frac vd\left(\frac{k_O}{k_I}-1\right)\right].
\end{equation}
\end{proposition}

\begin{proof}
The three detecting sum counts give the deficits in
\eqref{eq:split-reflected-price} after division by $d$.
The Cauchy calculation of Proposition~\ref{prop:reflected-mixed-gain},
now with $R-1=-d(A_O+2k_Om_*)$, gives the displayed exponent.
To the left of $m_\xi$ the short inverse face has derivative
$(k_O-k_I)/2$ before adding $p b$.
To the right the active derivative is at least $k_O/2$.
The two signs give the minimum. Substitution at the crossing
proves \eqref{eq:split-offset-price}.
\end{proof}

\begin{theorem}[Exact reflected contact with distinct detectors]
\label{thm:split-reflected-optimum}
Use $\Psi$ of Proposition~\ref{prop:split-inverse} for the inverse
line and $f_{\mathrm r}$ of Corollary~\ref{cor:coupled-refined} for
the equal ordinary line and the mixed source. Take the supporting
lines at $.7528574$ and $.7529$ respectively, each with a downward
decrement $2\cdot10^{-10}$. In this fixed reflected comparison
the nearby-target infimum is
\[
 \theta_{\mathrm s}=.8733327831630214900\ldots .
\]
Every number field $K$ and continuous unitary Hecke character
$\omega$ satisfies
\[
        L_K(s,\omega)\ne0\qquad(\Rea s>\theta_{\mathrm s}),
\]
with the possible simple pole of a norm character permitted.

The unitary Weil assertion holds with the pole multiplicities
of Theorem~\ref{thm:coupled-reflected-optimum}.
\end{theorem}

\begin{proof}
Use the detector rectangle, earlier exponent and fixed prime width
of Corollary~\ref{cor:refined-common-return}.
The source curves are convex and the respective lines are negative
before their upper endpoints. Use the initial continuation beyond
each endpoint. At lengths down to $.734$ the earlier widths
are available from the paired constructions.

Put $b(z)=f_{\mathrm r}(z)-g_O(2z)/2$. For
$\gamma=4q/(3v)$, $q=E_4(h)/h$, define
\begin{equation}\label{eq:split-critical}
 z_\gamma=m_*-\gamma(1+v/(dk_I)),\qquad
 \mathcal M_{\mathrm s}=
 d\left[p b(z_\gamma)-
  \frac{\gamma}{2}\left(k_O+\frac vd
                \left(\frac{k_O}{k_I}-1\right)\right)\right]-q .
\end{equation}
As in the common-function comparison, the critical point has
$p=1/2$ and $d=d_0(\theta)$. On this parameter $q$ is independent
of $h$. Determine the contact by $\mathcal M_{\mathrm s}=0$
and tune $h$ by $\partial_d\mathcal M_{\mathrm s}=0$.
Directed evaluation gives
\[
 \begin{gathered}
 .87333278316302149000610<\theta_{\mathrm s}
                       <.87333278316302149001221,\\
 .81745018400273704621<h_{\mathrm s}
                       <.81745018400273704839 .
 \end{gathered}
\]
The endpoint margins have opposite signs. The critical-parameter
derivative lies in $(6.4403,6.4411)$.

On $[.424,.428]\times[.4998,1/2]$ a subdivision into
$100\times20$ boxes gives
\[
 \begin{gathered}
 .38203<\partial_d^2\mathcal M_{\mathrm s}<.50113,\qquad
 -.01579<\partial_p\mathcal M_{\mathrm s}<-.01005,\\
 -.04866<\partial_\xi\{d\mathcal W^\times_0(\xi,n,m_\xi)\}
            <-.02531,\qquad 0\le\xi\le\gamma .
 \end{gathered}
\]
The left length derivative is below $-.03105$ and the right
one is above $.16630$. The required saving is in $(.00007055,.00008309)$.
In particular the mixed exponent decreases in $\xi$ and
$\partial_q\mathcal M_{\mathrm s}
 =4\partial_\xi(d\mathcal W^\times_0)/(3v)-1<0$.
The source and detector conditions are strict. The directed local
checks are in \path{check_split_contact.py} and
\path{check_split_return_guards.py}.

Hence increasing $\theta$ makes the margin positive on the
rectangle, since $q_\theta=-(3+8dp)/h$ at fixed $d,p,h$.

On its complement the rational centers may be taken to be
$.87333278316302149000610$ and $.81745018400273704730$.
The exterior cover has $123$ directly estimated and $1516$ mixed
terminal rectangles at depth at most $31$. The least margin in the original scale
exceeds $3.1625\cdot10^{-10}$, and the source caps satisfy
\[
 .367<z<.38152087,\qquad
 .42396046<N<.42493520,\qquad N/z<1.156795 .
\]
In the clamped sector the available improvement includes the loss
$(z-m)/2$. Upper bound the additional left-face required saving in
\eqref{eq:split-reflected-price} by
$(k_O-k_I)_+(m_*-m_{\min})/2$ and use the lower length
endpoint for the width. The unclamped sectors use their
endpoints, seams and stationary points. The earlier exterior,
conductor, reference, floor and principal margins are
strict. The radii of the root and cutoff enclosures are below
the reserved rational allowances. The cover uses the split
inverse option of \path{certify_all_field_reflected.py}.

On the critical point the two-detector count is strictly
smaller than the initial counts, the earlier counts, the counts with a
common width function, and the fixed-width counts.
The limiting first short transition at the last required
offset realizes \eqref{eq:split-critical}. Its required saving remains
independent of $h$. A slightly smaller $\theta$ therefore
leaves a negative margin in the fixed comparison.
The strictly positive comparisons approach the infimum from
above and, by the same finite ordering in the reflected
numerator proof, give the stated zero-free half-plane.
\end{proof}

\begin{corollary}[Independent polynomial comparison]
\label{cor:two-poly-reflected}
For every number field $K$ and continuous unitary Hecke
character $\omega$,
\[
        L_K(s,\omega)\ne0\qquad(\Rea s>.873332670).
\]
The norm-character poles and the unitary Weil conclusion
are as in Theorem~\ref{thm:split-reflected-optimum}.
\end{corollary}

\begin{proof}
Use Corollary~\ref{cor:two-profile-polynomials} on $[.369,.38879]$.
Form the inverse and equal ordinary lines at $r_0=.7529$,
each with added-width decrement $2\cdot10^{-10}$.
Each line lies strictly below its earlier width on
$[.738,2(.38879)]$. At $r=.734$ both affine widths are
less than the fixed earlier strict width
$\sigma_a=(1-.734)/2+f_{\mathrm r}(.367)-2\cdot10^{-10}$.

Thus this fixed earlier width supplies the lines up to
$.738$ by shortening. Keep the same fixed-width count. The
lines are negative beyond their upper endpoint and the
initial continuation applies there.

At $\theta=.873332670$, $h=.81748531$ use the split exponent
\eqref{eq:split-reflected-price}, lowering the effective improvement
by $(z-m)/2$ when choosing the higher source cap
$z\ge\max(m,.369,N/1.20)$. The directed cover has $96$
directly estimated and $9990$ mixed terminal rectangles at depth at most
$38$. The margin in the original scale exceeds $1.9925\cdot10^{-11}$
with the separate $10^{-11}$ allowances. The largest source caps
are $z<.38148088$, $N<.42491860$ and $N/z<1.150496$.

The short reference margin exceeds $6.2168\cdot10^{-7}$
and all remaining reference, contour, floor and principal
tests are strict. The verification uses the independent polynomial
option of \path{certify_all_field_reflected.py}.
The strict widths and the finite reflected argument give
the asserted half-plane.
\end{proof}

\begin{corollary}[Finite comparison near the limiting width functions]
\label{cor:finite-series-reflected}
For every number field $K$ and every continuous unitary Hecke
character $\omega$,
\[
        L_K(s,\omega)\ne0\qquad(\Rea s>.87333264790).
\]
The norm-character poles and the unitary Weil conclusion
are as in Theorem~\ref{thm:split-reflected-optimum}.
\end{corollary}

\begin{proof}
Use the degree-$14$ lower polynomials for the two width functions of
Theorem~\ref{thm:two-profile}, with a further $10^{-10}$ loss
in the mixed width. Both detector lines support the lower
polynomials at $.7528548$, with total line decrement
$2\cdot10^{-10}$ in each case. The rational polynomial
enclosures are computed by \path{check_independent_limit.py}.
The fixed prime width and the continuation below $.738$ are as
in Corollary~\ref{cor:two-poly-reflected}.

Fix $\theta=.87333264790$, $h=.81749677665$.
On the contact rectangle $[.424,.428]\times[.4998,1/2]$,
the $40\times10$ directed subboxes give
\[
 \mathcal M_{dd}>.32448,\qquad
 \mathcal M_p<-.0068913,\qquad
 \partial_\xi(d\mathcal W^\times_0)<-.031837 .
\]
Both length-derivative signs and all source and detector conditions
are strict. At $d_c=d_0(\theta)$, $p=1/2$ the margin is
greater than $3.07425285\cdot10^{-10}$ and
$|\mathcal M_d|<2.24955\cdot10^{-9}$. Taylor's inequality gives
throughout the rectangle
\[
 \mathcal M(d,p)\ge
 \mathcal M(d_c,1/2)
    -\frac{|\mathcal M_d(d_c,1/2)|^2}{2\inf\mathcal M_{dd}}
 >3.0742527\cdot10^{-10}.
\]
The local check is in \path{check_series_return_local.py}.

The complement has $123$ directly estimated and $1535$ mixed top
leaves, of depth at most $31$. The mixed margin is
greater than $1.6551\cdot10^{-9}$ and the source caps satisfy
$.369<z<.38152587$, $N<.42491344$, and $N/z<1.150484$.
The short reference margin exceeds $2.3728\cdot10^{-5}$.
The proof uses the same finite ordering of strict inequalities
as Theorem~\ref{thm:split-reflected-optimum}.
\end{proof}

\subsection{The contact for the optimal independent width functions}
\label{subsec:independent-optimum}

In this subsection we apply the independent limiting widths of
Subsection~\ref{subsec:two-profile} and determine the threshold of the
resulting comparison.

Let $Z,F$ be the limiting width functions of Theorem~\ref{thm:two-profile}.
The comparison at the first short cutoff uses the inverse and ordinary widths
$(1-r)/2+Z(r/2)$ and $(1-n-m)/2+F(\min(n,m))$, respectively,
with any fixed positive width decrements. Define
\begin{equation}\label{eq:independent-optimum-contact}
 \begin{gathered}
  \ell=11/3-4\theta,\qquad
  d_0=\frac{\theta-1/2-\ell/2}{1/2+\ell},\qquad
  v_0=5/6-d_0,\\
  \frac{1+\rho}{2}+Z(\rho/2)=\frac4{9d_0}-\frac16,
  \qquad z=\frac{7/18+d_0/6}{v_0}-\rho,\\
  \mathfrak M(\theta)=d_0\left(\frac{F(z)}2+\frac z4+\frac16\right)-\frac19 .
 \end{gathered}
\end{equation}
The contact \(\theta_{\rm ind}\) is the zero of
\(\mathfrak M\) in the interval in \eqref{eq:independent-contact-bracket}
below.

\begin{proposition}[Optimized critical comparison]
\label{prop:independent-critical}
In the two-function comparison at the first short cutoff with the reflected contours,
the long fourth-moment exponent, and affine minorants for the short
detectors, the largest limiting critical-parameter margin is
\(\mathfrak M(\theta)\). In particular its exact threshold
\(\theta_{\rm ind}\) satisfies
\begin{equation}\label{eq:independent-contact-bracket}
 .87333264782572128<\theta_{\rm ind}<.87333264784355536 .
\end{equation}
\end{proposition}

\begin{proof}
For general $d,p$, write $A_I=p(1+2g_{I,0})$,
$k_I=1-p(1+2g_{I,1})$ and use the analogous ordinary constants.
Put
\[
 B=\frac{1/2+\ell/2+d/2+2dp\ell-\theta}{h},
 \qquad q=3R/4-5/12-dp/4+B .
\]
The last offset required by the long fourth-moment exponent is
$\gamma=4q/(3v)$. At the crossing of the preceding long face
and the current short inverse face, the length $m$ and the
count $R-v\gamma$ satisfy
\[
 T_0-\gamma=\frac{7/18+dp/3}{v}-\frac{4B}{3v},\qquad
 A_I+k_I(T_0-\gamma-m)=\frac4{9d}-\frac p3+\frac{4B}{3d}.
\]
The ordinary short face is inactive there, since $m\le m_*$.

The mixed first moment at that crossing has margin
\begin{equation}\label{eq:independent-terminal-face}
 M=d\left(pF(m)+\frac{1-p}{2}m+\frac p3\right)-\frac19-\frac B3 .
\end{equation}
For this identity substitute $v\gamma/2=2q/3$
and $A_O+2k_Om_*=(1-R)/d$ in the split mixed comparison.
The ordinary affine line cancels.

On the parameter $p=1/2$, $d=d_0$, $B=0$. The short inverse line
gives the radius $(4/(9d_0)-1/6-A_I)/k_I$, which is at least
$\rho$ of \eqref{eq:independent-optimum-contact}. Indeed the true
short bracket $r\mapsto (1+r)/2+Z(r/2)$ is strictly increasing
and bounds every admitted affine bracket from above. The
supporting line at $\rho$ attains equality in the limit of strict
affine minorants. Since $F'>-.305$, the expression in
\eqref{eq:independent-terminal-face} increases with $m$.
Theorem~\ref{thm:two-profile} bounds all finite ordinary improvements by $F$.

This proves the optimal critical expression and its independence
of $h$. The two mixed faces have slopes of opposite sign at the
critical crossing, as in the split comparison, and they give the
same minimum for sufficiently small strict perturbations of the
supporting line and the ordinary width.

For existence and uniqueness of the contact, $d_0$ is increasing in
$\theta$. Its increase decreases the right side of the equation for
$\rho$ and increases $(7/18+d_0/6)/v_0$, so $z$ and
$\mathfrak M$ are strictly increasing on the contact interval.
Here are directed bounds for their values. Use
$x=(7/18-y)/(1/50)$. Construct two degree-$13$ polynomials
$P_I,P_O$ with constant and linear coefficients zero. At order
$n\ge2$ choose the coefficient of $x^n$ in each polynomial to
cancel the coefficient of $x^{n-1}$ in
\[
 5(T-1)(yP'-P-1/3)+T-L .
\]
At this order, $T$ is obtained from the formal solution
\[
 D(x)+P_{\rm history}(x-50D(x))=\lambda P(x)
\]
with $(\lambda,T,L)=(1,3y+D,1/2+y+P)$ or
$(2,3y+2D,1/2+y+2P)$. The new coefficient enters the
residual with factor $-5(3\cdot(7/18)-1)(7/18)50n$.

For example both improvements begin with $162(7/18-y)^2/35$.

Set $P_i^\pm=P_i\pm5\cdot10^{-8}x^{14}$. For the upper
width functions take the formal cutoff through degree $14$ diminished
by $5\cdot10^{-7}x^{15}$, and for the lower width functions increase
it by the same amount. On $.369\le y\le7/18$, the cutoff
identities have the required one-sided signs with absolute
margin at least $3.69\cdot10^{-7}x^{15}$. At those cutoffs
the differential residuals are negative for $P^+$ and
positive for $P^-$ with absolute margin at least
$5.40\cdot10^{-6}x^{13}$. The residual decreases with $T$,
so the same signs hold at the exact trial cutoffs.

The trial width functions are convex with the same initial value zero.
The comparison argument of Theorem~\ref{thm:two-profile}
therefore gives
\[
 P_I^-\le Z\le P_I^+,\qquad P_O^-\le F\le P_O^+ .
\]
The checks use exact rational Bernstein bounds after factoring
out the displayed powers of $x$. Bisection of the increasing
radius bracket, followed by evaluation of the upper and lower
margins in \eqref{eq:independent-optimum-contact}, gives
\eqref{eq:independent-contact-bracket}. All coefficients and
bounds are generated by
\path{check_independent_limit.py}.
\end{proof}

\begin{theorem}[Zero-free half-plane and sharp comparison at the first short cutoff]
\label{thm:main-independent}
For every number field $K$ and every continuous unitary Hecke
character $\omega$,
\[
 L_K(s,\omega)\ne0\qquad (\Rea s>\theta_{\rm ind}),
 \qquad
 .87333264783390206<\theta_{\rm ind}<.87333264783390242 .
\]
The only possible pole is the simple pole of a norm character.
The same zero-free half-plane holds for finite-dimensional
continuous unitary Weil representations, including Artin
representations, with the norm-character pole multiplicities.
Within the reflected geometry and first short cutoff inequalities above,
$\theta_{\rm ind}$ is the infimum using the finite independent
moment stages of Theorem~\ref{thm:two-profile}, allowing any
finite finite sets of cutoffs and strict supporting affine counts.
\end{theorem}

\begin{proof}
The narrower enclosure follows from the same recurrence through
degree $21$, using $2\cdot10^{-11}x^{22}$ and $10^{-9}x^{23}$ as the
respective width and cutoff decrements. The factored cutoff and
differential margins exceed $7.34\cdot10^{-10}x^{23}$
and $1.40\cdot10^{-9}x^{21}$, respectively.
The degree-$21$ verification is implemented in
\path{check_independent_limit.py}.

At $\theta=\theta_{\rm ind}$ take the ideal inverse supporting
line at $\rho$ of \eqref{eq:independent-optimum-contact}. For the
ordinary affine count on the local rectangle use the refined
common-function tangent at $.7529$ with decrement $2\cdot10^{-10}$,
as in Theorem~\ref{thm:split-reflected-optimum}. Use the
same fixed prime width, interior count interval and earlier reciprocal
supremum as that corollary. Choose $h$ by imposing
$\partial_d M=0$ at $d=d_0,p=1/2$ in
\eqref{eq:independent-terminal-face}. For
$W=p F(m)+(1-p)m/2+p/3$ and
$\sigma=(4/3)(1/v+1/(dk_I))$, write
$\mathcal Z=(7/18+dp/3)/v-(4/(9d)-p/3-A_I)/k_I$.
Then $m=\mathcal Z-\sigma B$, and the tuning is
\[
 h=\frac{(1/2+2p\ell)(d W_m\sigma+1/3)}
          {W+d W_m\partial_d\mathcal Z}
 \quad\text{at }p=1/2,\ d=d_0 .
\]
Directed evaluation encloses $h$ in
$(.81749673476282183,.81749673476294485)$ and the inverse line
coefficients in
\[
 .05646632976112<g_{I,0}<.05646632976134,\qquad
 .07388029604897<g_{I,1}<.07388029604925 .
\]

On $[.4225,.429]\times[.4995,.5]$, use $65\times20$ rational
boxes. The bounds for derivatives of $F$ are obtained from
\eqref{eq:two-profile-ode}. On this patch the ordinary cutoff is
active, and for $X=X_Z(y,2F(y))$,
\[
 T'=1+2\frac{1+2F'(y)}{1+Z'(X)},\qquad
 L'=1+2F'(y),\qquad
 F''(y)=\frac{(1-L)T'+(T-1)L'}{5y(T-1)^2}.
\]
The two polynomial enclosures give directed bounds on the delayed
arguments and their widths. In the split first short cutoff exponent the offset
derivative is below $-.02806$ over $0\le\xi\le\gamma$. The two
length derivatives are below $-.02668$ and above $.16844$.

The required saving satisfies $.00006333<q<.000085713$. The admissible
short lengths, the prime and reference supplies, the ratio, and
the four continuing detector count tests are strict. For the
terminal margin,
\[
 M_{dd}>.39962,\qquad M_p<-.01144,\qquad M_\theta>6.26019 .
\]
These computations are in \path{check_independent_contact_local.py}.
At $\theta=\theta_{\rm ind}$ the minimum is attained at
$(d_0,1/2)$ by the tuning and the first two derivative inequalities.

At every sufficiently close larger $\theta$, retaining the same
$h$ and ideal supporting line gives positive margins on the
whole patch. Fix such a strict margin before choosing a finite
moment-stage construction and the width decrements. Supporting
line and test losses tending to zero are available by
Theorem~\ref{thm:two-profile} on the compact short ranges.
The initial estimates apply near the upper endpoints.

On the complement use the lower polynomial widths of
Corollary~\ref{cor:finite-series-reflected}. The parameter check
admits
\[
 |\theta-.87333264783390225|\le2\cdot10^{-16},\qquad
 |h-.81749673477003466|\le2.8\cdot10^{-9}.
\]
It has $128$ direct and $826$ mixed terminal rectangles, of maximum depth $27$,
with mixed margin in the original scale above $9.50\cdot10^{-9}$. It enlarges
the numerator cap and its length collar before the source check
and uses the corresponding upper bound on the required saving in every terminal rectangle.

The ratio of the two ordinary lengths is below $1.150503$. The
inequalities for the short reference, the contours, the prime width,
the lowest bin and the principal terms have positive margins.
The complementary comparison described in \path{REFLECTED_RETURN.md} uses
independent detector lines on this complement. Thus $\theta$
can decrease to $\theta_{\rm ind}$ from above. The analytic
comparison of Subsection~\ref{subsec:reflected-insertion}, followed
by the finite-height and induction arguments above, proves the
zero-free assertions.

For the infimum, keep $p=1/2,d=d_0(\theta)$ and take the
critical numerator block. Put $R_q=5/9+dp/3$ and
$T_q=(R_q-1/6)/v$. The detecting lengths
\[
 r=\rho,\qquad m=z=T_q-\rho,\qquad r+m=T_q
\]
are feasible in the scalar constraints at every cutoff $T\le T_q$
that needs the short exponent. The data give count exponent $R_q$
on the inverse face; the ordinary face gives a larger exponent
even with $F$ itself. For $T>T_q$ the long face admits $R_q$.

Thus additional cutoffs do not improve this feasible critical
assignment within the displayed inequalities. The initial, old
and fixed-length endpoint counts also admit this count. The
optimized fixed-width crossing is beyond its admitted fixed radius $.734$.
At the root the ordinary short-bracket gap exceeds $.00096895$.
The other strict gaps, verified by the same directed calculation,
persist at nearby targets. The original fourth bounds exactly the
zero margin at $R_q$. At this count the mixed improvement over
it is precisely $\mathfrak M(\theta)$ by
\eqref{eq:independent-terminal-face}. For a smaller target near
the contact this margin is negative independently of $h$,
by Proposition~\ref{prop:independent-critical}.
\end{proof}

\paragraph{Variable comparison lengths.}
Permit the variable geometry of \cite[Subsection~7.3]{Marked}
for this comparison with independent widths. Keep its direct
majorant, the inverse width $Z$, and the ordered width
$F$. On the ordinary side also grant the convex majorant
$\mathcal G$ of the earlier unequal improvements from \cite{Marked}. Keep $d=d_0(\theta_{\rm ind})$, $p=1/2$
and the contact lengths $r=\rho$, $m=z$. Then
\[
 c=r/2+Z(r/2)=m+2F(m),\qquad R_q=1-d(1/2+c)=(10+3d)/18.
\]
Let $P(y)$ be a nonincreasing majorant of the supplied ordered added widths at shorter
cap $y$, with $P(m)=F(m)$, $P=0$ for $y\ge7/18$ and $0\le P\le1/6$.

The earlier inverse bound with zero initial increment at $r$ is below $Z(r/2)$,
and the older ordered widths at $m$ are below $F(m)$.
The directed comparisons are in
\path{check_independent_contact_local.py}.

On $\asymp U^{R_q}$ parameters give a prime product of width $w$
squared amplitude $U^{dw}$ and assign $|S_y|=U^{s(y)}$, where
\[
 A(y)=\max\{\mathcal G(2y),2P(y)\},\qquad
 s(y)=\min\{dy/2,d(y+c-A(y))/4\}\quad(1/3\le y\le1/2).
\]
Use zero exponents below $1/3$ and reflection above $1/2$.
For $1/3\le y_1,y_2\le1/2$,
\[
 A(y_1)+A(y_2)\ge
 2\max\{\mathcal G(y_1+y_2),P(\min(y_1,y_2))\}.
\]
This gives every granted ordinary moment on the same assignment.
If one factor is shorter, the global improvement cap $1/6$ and
$c/2>1/6$ suffice. If both are shorter, use the initial width.
As $\mathcal G(2m)<2F(m)$, the short detecting sum has
$s(m)=dm/2$. Give the inverse squared amplitudes $U^{dt}$
at $t=r$ and on $[T_q,3/2]$, and $1$ at the other lengths.

The respective short and long inverse inequalities hold by
the two contact identities. The other short inequalities use
$R_q+d/2<1$. Thus these data are simultaneous on all cutoff
choices. The colored prime occurrences keep the same exponents,
and their slope is below the threshold of the selected operator.

Write $M=l_x+l_y$, $b=l_y-l_x\ge0$, $h=1-l_x+\ell$ and
$n=1-l_y/h$. The three direct planes of \cite{Marked} force
$n>.37$ for targets $B\le .8741$.
For $7/18\le n<1/2$, $s(n)=d(n+c)/4$, so the required top
plane is
\[
 H=1+3d/4-(1/2+d/4)M+3d\ell/4 .
\]
The positive dual identity for $L_0,L_K,H$ in \cite{Marked}
gives $B\ge(14+25d)/(18+24d)=\theta_{\rm ind}$.

For $n\ge1/2$ the identity $R_q+4s(1/2)=1$ gives the
unmarked half-length plane and $B\ge13/(19-21d/2)>.89$.

For $.37<n<7/18$ use the auxiliary assignment of \cite{Marked},
with $d_0=.37$, $m_0=24257/66000$, $R_0=4471723/6600000$
and $c_0=.004$. In the formula for $s$ use $c=m_0+c_0$ and
$A_0(y)=\max\{\widetilde{\mathcal G}_0(2y),2P(y)-c_0\}$,
where $\widetilde{\mathcal G}_0$ is its convex majorant, constant
$c_0$ on $[2m_0,1]$ and at least $c_0$ elsewhere.
Since $A_0(y)\ge 2P(y)-c_0$ and $A_0\ge c_0$, their two-factor
sum is at least $2P(\min(y_1,y_2))$. The older unequal
moments use the convex majorant as before.

The displayed earlier improvements and $F(.369)$ give $P(y)<c_0$
for $y\ge m_0$, and $\mathcal G(2m_0)<c_0$.
Thus $A_0=c_0$ for $y\ge m_0$ and the original short
detecting sum and adverse numerator amplitudes are unchanged.
The auxiliary inverse identities remain
$R_0+d_0(1/2+m_0+c_0)=1$ and $R_0+3d_0m_0=(1+15m_0)/6$.
The original auxiliary plane and its positive dual give
$B\ge72703411/83204812>.8737885$.

\subsection{A finite comparison with a refined width function}
\label{subsec:refined-field-return}

In this subsection we give an explicit consequence of the reflected
comparison with a larger polynomial width. The limiting width is used in
Subsection~\ref{subsec:curved-final}.

\begin{proposition}[Refined ordered source]
\label{prop:f4-field-source}
In the paired family and the contradiction regime of
Theorem~\ref{thm:nov-p1-field}, the mixed ordinary bound holds
at every strict width below
$(1-N-z)/2+F_4(z)$ for
$.369\le z\le.3888$, $z\le N\le1.15z$.
The original paired test functions, independent normalized heights,
subproducts, componentwise shortenings and natural zeros
are retained.
\end{proposition}

\begin{proof}
Use the proof of Theorem~\ref{thm:nov-p1-field} with $f=F_4$
from Section~\ref{sec:mixed}, with lower piece
\[
 F_4(z)=F_{4,+}(a)+.174(a-z)+6.7(a-z)^2,\qquad a=.3735.
\]
The earlier curved inverse width is $q(r)=(1-r)/2+G(r)$,
obtained at every strict width from the repaired finite
approximation in \cite{MarkedV2}. Use
\eqref{eq:ordered-transition} with $y=z$.
Set
\[
 A=5(f+1/3-yf'),\qquad R_0=1/2+y+2f,\qquad
 b=\frac{A-R_0}{A-1}-y,\qquad C=\frac{19b}{16}+\frac5{24}-R_0 .
\]
On each of the two closed polynomial pieces the exact
Bernstein coefficients give
\[
 A>1,\qquad 2y<b<7/9,\qquad C>0,\qquad
 C^5>(5/16)^5\,7b^4(b-2/3).
\]
In the last inequality, after multiplication by $(A-1)^5$,
the lower coefficient bound exceeds $9.55\cdot10^{-9}$.

Thus $\mathcal R(b)>R_0$ and $r_*<b$. Since $R_0<1$,
\[
 \frac{T_*-R_0}{T_*-1}>A,\qquad f'>\mathcal D(y,f).
\]
Both one-sided derivatives at $a$ obey the strict differential
condition. A step across $a$ uses the integral of the respective
derivative on its two pieces. The same checks give
$f<.003$, $-.27<f'\le0$ and $1/2+f-yf'<.61$.
They are verified by \texttt{check\_f4\_differential.py}.

For small descending steps the low threshold lies strictly
above $k_*(y,f)$. At its upper end use the short cutoffs
$(r_*,y)$, then increase the short cutoffs by
$O(u)(e-e_0)$ when the response exceeds the low threshold
$e_0$. The inverse derivative is bounded below by $.35$
for $\mathcal R$ and the ordinary substitution exponent
decreases at slope at least $.23H e$. The long estimate
stays strict as in Theorem~\ref{thm:ordered-limit}.

This is the moderate-response replacement in the proof of
Theorem~\ref{thm:nov-p1-field}. The negative starting value
$F_4(.3888)$ permits an initial starting strip and the varying
ordinary radial loss has adverse slope at most
$(3/4)(1/2+.61)<5/6$. The remaining ranges and the packed
second correlation use the same estimates and smaller length
rectangle. Fix the strict widths throughout a finite descending
cover before fixing the test functions and heights.
\end{proof}

\begin{theorem}[Refined finite number-field bound]
\label{thm:refined-field}
For every number field $K$ and every continuous unitary Hecke
character $\omega$,
\[
        L_K(s,\omega)\ne0\qquad(\Rea s>.87333269),
\]
with the possible simple pole of a norm character permitted.
The same bound holds for Artin $L$-functions.
\end{theorem}

\begin{proof}
Use Proposition~\ref{prop:f4-field-source}, the affine line from
Theorem~\ref{thm:numeric-field-mixed}, and
\[
 \theta=.87333269,\qquad h=.817496881,\qquad \kappa=.7466918 .
\]
Theorem~\ref{prop:log-stage-return} supplies the prior
finite-numerator pointwise exponent, since
$.87334470<(1+\kappa)/2=.8733459$. The improved count rectangle is
$[.365,15/32]\times[.46,1/2]$ and the affine lower length is
$.7335$. Use also \eqref{eq:nov-clipped-count} with
$a=.734$ and $\sigma_a=.136029<(1-a)/2+G(a)$.

The strict inequality is checked by the fifth-power
comparison. Increasing $r+2p q(r)$ on the curved range and the
initial and unmarked continuations give the short count above
$a$. The small extension below $a$ uses the last width at $a$
by the original cutoff truncation.

The scalar proof uses the exact same-zero mixed exponent and
top conductor test of Subsection~\ref{subsec:finite-mixed-return}.
When required, raise the cap to
$z\ge\max\{m,.369,N/1.15\}$, and subtract $(z-m)/2$ from the
available added width. After subtracting $g(2m)/2$ the result
increases with $m$ where the cap is raised. Where $z=m$,
minimize on each smooth piece separately, including the seam.

The lower edge and low-amplitude tests use the earlier and initial
moments. On $d\le1/8$ the margin is greater than $.004$.
In the verification there are $65$ directly estimated and $262$ mixed
terminal rectangles of depth at most $30$, with mixed margins
greater than $1.4959\cdot10^{-9}$. The source caps satisfy
\[
 .369<z<.38018387,\qquad
 .42394438<N<.42486343,\qquad N/z<1.149771 .
\]
The two conductor edges treated by the earlier bound and the lower edge treated by the initial estimate have
margins above $.03416$, $.002966$, and $.006536$,
respectively. The left, right, short and prime width margins
exceed $.00006768$, $.0002520$, $.00002384$, and $.0005829$.

The floor margin exceeds $.0004857$ and the remaining
geometric, small-amplitude and principal inequalities are
strict. The exact verification is in
\path{certify_all_field_reflected.py}.
The original finite-height argument and base change now
give the stated bounds.
\end{proof}

Once the character bound is obtained over every $F\supset\mu_{12}$,
abelian base change for $F=K(\zeta_{12})$ gives
\[
 L_F(s,\omega\circ N_{F/K})
 =\prod_{\xi\in\widehat{\operatorname{Gal}(F/K)}}L_K(s,\omega\xi).
\]
Below $\Rea s=1$ all factors are holomorphic, so a zero of the
target survives in the product. The line $\Rea s=1$ is dealt with
by the classical Hecke theorem. Brauer induction, and its unitary
Weil version used in \cite{Marked,Hu}, give the corresponding Artin
and unitary Weil results. Frobenius reciprocity makes the pole order
at $1+it$ the multiplicity of the norm-character constituent.

\subsection{The zero-free boundary from the curved joint moment}
\label{subsec:curved-final}
\label{subsec:enhanced-field}

In this subsection we use the curved joint moment of \cite{MarkedV2}
to enlarge the ordered width in Section~\ref{sec:ordered-width}.
We then determine the main zero-free boundary.

The strict joint width $(1-r)/2+G(r)$ is available in the
paired family by \cite[Corollary~9.3]{MarkedV2}. For every compact subinterval of
$[.734,7/9)$ a single finite construction suffices for fixed
positive decrements. The width at $.734$ can also be
obtained by a slightly larger radius and length shortening.
The initial marked and unmarked estimates give the
continuations. The ordered induction uses the joint width
as an earlier input to the inverse count.

\begin{corollary}[Ordered width from the curved width]
\label{cor:actual-ordered-limit}
In the paired families of
Theorem~\ref{thm:nov-p1-field}, the ordered mixed moment holds for
$.369\le z<7/18$, $z\le n\le1.20z$ and
\[
 S<\frac{1-n-z}{2}+F_\infty(z).
\]
A strict width buffer can be uniform on a compact set of caps.
The curved input is used in the regime $\beta_\omega\ge51/100$.
\end{corollary}

\begin{proof}
Fix a compact set of short caps and a width decrement.
Put $y_0=7/18$, $Y=y_0-\epsilon$, and
$f(y)=F_\infty(y+\epsilon)-\epsilon_0$ on $[.369,Y]$,
with $\epsilon,\epsilon_0>0$ sufficiently small.
In \eqref{eq:ordered-transition}, the numerator
$f+1/3-1/(6k_*(y,f))$ increases in $y$ and $f$ on both cutoff
branches. At $(y+\epsilon,F_\infty(y+\epsilon))$ it is
$(y+\epsilon)F_\infty'(y+\epsilon)\le0$. These facts give
$f'(y)>\mathcal D(y,f(y))$. The initial source supplies the
starting strip where $f<0$. Choose $H_0=1-6u$ sufficiently
close to one and apply the finite strict-stage proof of
Theorem~\ref{thm:ordered-limit} with this $Y$ in place of
$.3888$. The upper cutoff before padding is below $7/9$:
$\mathcal R(7/9)=8/9$, while
$1/2+y+2f(y)\le1/2+Y-2\epsilon_0<8/9$.
Also $2y\le2Y<7/9$. Once the shift is fixed, choose the
$O(u)$ cutoff padding smaller than this fixed margin.

The attained earlier inverse cutoffs therefore form a compact
subset of $[.738,7/9)$.

The same terminal estimates extend to all radii using
\[
 -.25<f'\le0,\qquad f<.002218,\qquad
 0<1/2+f-yf'<.61.
\]
These inequalities follow from Theorem~\ref{thm:ordered-limit}
and sufficiently small shifts. With $P=n+z$ the full
column volume satisfies
\[
 P<.856,\qquad W_f<.138,\qquad
 P+W_f\le 1/2+1.1z+f(z)<.928.
\]
For the last inequality the middle expression increases
to its value at $Y$. The adaptive cap
\eqref{eq:adaptive-reference} and the fixed- and zero-frequency
tests of Proposition~\ref{prop:nov-packing} therefore apply.

At $V\ge H_0$ keep the earlier caps normalized at $H_0$;
componentwise shortening admits the actual lengths and
the absolute widths increase with $V$. At $V<H_0$ the
ordinary sum keeps its response at its actual length.
Raise only its moment cap to $m''=\max(m',n/(1.20V))$ as
in Theorem~\ref{thm:nov-p1-field}. The switch to the initial
width at $m''=Y$ is favorable since $f(Y)<0$.

The adverse radial slope on $[.98,H_0]$ is at most
$(3/4)(1/2+.61)<5/6$. The selected estimate on this range,
when used, saves at least $.5001(.98-.928)>.026$.

For $.875\le V\le.98$, coefficient two gives excess at
most $(3/4)[(1-V)/2+.002218-u]_+$ after stripping.
At $V=.98$ this is below the radial allowance for small $u$
and $\rho/u$, and its adverse slope is at most $3/8$.
For $.08\le V\le.875$ the unmarked bounds give excess
at most $(3/4).138=.1035< (5/6)(1-.875)$, with room
for small $u,\rho$. Below $.08$ the direct excess is at most
\[
 3P/4+L\le 1/2+P/4+.002218<.717 ,
\]
which fits the same radial allowance. These are the
low-radius branches of Theorem~\ref{thm:nov-p1-field}
on the expanded caps. The packed terminal and sixth-power
restoration therefore give the stated moments. Choose the
finite strict construction before the test functions and heights.
Finally choose the initial shifts below the prescribed width
decrement on the compact set.
\end{proof}

\begin{theorem}[Unconditional bound from the curved anchor width]
\label{thm:enhanced-field}
For every number field $K$ and continuous unitary Hecke
character $\omega$,
\[
 L_K(s,\omega)\ne0\qquad(\Rea s>\theta_{\mathrm G}),
 \qquad
 .8733326374459049352<\theta_{\mathrm G}
                         <.8733326374459051924 .
\]
The possible simple pole of a norm character is permitted.
The same unconditional boundary holds for Artin and finite-dimensional
continuous unitary Weil $L$-functions, with pole orders as above.
Within the curved Marked and ordered stages and the reflected
comparison at the first short cutoff of Proposition~\ref{prop:independent-critical},
$\theta_{\mathrm G}$ is the nearby-target infimum.
\end{theorem}

\begin{proof}
Fix $\theta>\theta_{\mathrm G}$ sufficiently near the contact
and suppose the target has a zero to the right of $\theta$.
In the working field the family supremum satisfies
$\beta_\omega>\theta>51/100$. The curved joint widths and
Corollary~\ref{cor:actual-ordered-limit} are therefore
available at strict widths. Use
\eqref{eq:independent-optimum-contact} with
$Z(\rho/2)=G(\rho)$ and $F=F_\infty$. The critical margin is
\[
 \mathfrak M_{\mathrm G}(\theta)
 =d_0\bigl(F_\infty(z)/2+z/4+1/6\bigr)-1/9 .
\]
The proof of Proposition~\ref{prop:independent-critical}
shows that it is increasing across the contact interval.

For its directed evaluation put $X=50(7/18-y)$.
Expand $G(2y)$ and the solution of \eqref{eq:ordered-ode}
through degree $21$. Enclose the two width functions using respective
decrements $2\cdot10^{-12}X^{22}$ and $2\cdot10^{-11}X^{22}$
in both directions. The inverse bound follows by comparing
fifth powers. For the ordered bound use the formal cutoff
through degree $22$ with an outward displacement of
$10^{-9}X^{23}$. The fraction-coefficient Bernstein checks
give the two cutoff signs and differential signs throughout
$[.369,7/18]$. The lower ordered polynomial and upper inverse
polynomial satisfy $2F^-(y)>G^+(2y)$ for $.369\le y<7/18$,
which identifies the active cutoff for the enclosed solution.
Comparison in the differential equation and
bisection of the radius give opposite signs at the two stated
endpoints. The verification is \path{check_limit.py}.

Take the ideal inverse and ordinary line to be the supporting
line to $G$ at the resulting $\rho$. Use the stationarity in
Theorem~\ref{thm:main-independent} to choose $h$ in
$(.8175003800750593,.8175003800750619)$.
On $[.4254,.4261]\times[.4998,1/2]$ the $14\times8$ rational
boxes give
\[
 M_{dd}>.42933,\qquad M_p<-.012456,\qquad
 \partial_\xi\mathcal W_0<-.080408,\qquad
 .00007300<q<.00007715 .
\]
The two length derivatives have strict signs. The conductor and
width inequalities are strict, and $N/z<1.15$.

For the initial and unmarked continuations, the count improvement
above $4q/3$ exceeds $.00487$ on the local patch.
The local computation \path{check_limit_local.py} evaluates the
ordered derivatives from \eqref{eq:ordered-ode} at the
enclosed arguments. The signs and the choice of $h$ give
the unique critical minimum at $(d_0,1/2)$. At fixed $h$
and detector line the required saving term $B$ of
\eqref{eq:independent-terminal-face} decreases with $\theta$,
and that margin decreases with $B$. Thus the margin is strictly positive on the rectangle for nearby
larger $\theta$.

Choose the finite width and line decrements after this increase.

On the complement use the degree-$22$ lower ordered polynomial
with coefficient rounding down to denominator $10^{25}$ and
a further $10^{-14}$ width loss. Use a strict lower tangent
from the lower inverse polynomial at radius $.7528546345463726$,
the fixed prime width $\sigma_a=.136029$ at $a=.734$, and the old
exponent parameter $\kappa=.7466918$. The prior bound
$.87334470<(1+\kappa)/2$ is supplied by the independent
one-stage Theorem~\ref{prop:log-stage-return}.

The directed cover admits
\[
 |\theta-.87333263744590506|\le2\cdot10^{-15},\qquad
 |h-.8175003800750606|\le2\cdot10^{-15}.
\]
For parameter displacements of size $\delta=2\cdot10^{-15}$,
the changes in $\ell,l_x,l_y$ are bounded by $4\delta,5\delta,9\delta$.
On the verified conductor ranges, $h>.8$ and $\ell<.19$.
Thus $\ell/h$ changes by less than $6\delta$ and
$2l_y-D$ by at most $19\delta$ on the tested edges.
Substitution into the affine comparison margins and geometric
conditions bounds their changes by $50\delta$. The exterior
check subtracts $200\delta$ and enlarges the numerator caps,
the width allowed for the shorter ordinary sum and the lower
conductor bound in the mixed rectangles.

It has $82$ directly estimated and $312$ mixed terminal rectangles at depth
at most $33$. The margin in the original scale exceeds
$7.715\cdot10^{-11}$ and the ratio of the two ordinary lengths is below $1.149969$.
The original reference, floor and principal tests each have
strict margins.
Apply the reflected comparison and the finite-height Mellin
argument of Subsection~\ref{subsec:full-physical-return} at the
supremum $\beta_\omega$ of the same working family.

The resulting zero-free region descends by the base-change identity
above.

For the infimum use the feasible count $R_q=5/9+d_0/6$ and
the lengths $(\rho,z)$ from
\eqref{eq:independent-optimum-contact} evaluated with $G$
and $F_\infty$. The ordinary bracket with
$G$ itself has a strict gap at $2z$, since $2z<\rho$.
The earlier counts, the initial counts and the fixed-length endpoint counts admit $R_q$.
The fixed-width crossing would require
$2(1+d_0(1-3\sigma_a)/(3v_0+2d_0))/3>.734$,
outside the range of lengths for which the fixed width applies. The directed local check
also verifies this with the upper bound $.136030$ for $\sigma_a$.
Every earlier long cutoff and every later short cutoff
therefore admits the same assignment in the scalar system.

At this assignment the fourth-moment estimate has zero margin. The mixed-moment margin is
$\mathfrak M_{\mathrm G}(\theta)$, negative just below
the contact, independently of $h$.
\end{proof}

A separately finite choice gives $\Rea s>.873332637445906$.
For the rounded lower polynomial $f$ used on the complement,
the differential margin at its trial cutoff exceeds
$(5T-3)10^{-14}>2.5\cdot10^{-14}$. Indeed $f$ is below the
lower polynomial by at least $10^{-14}$, and its derivative
is at least that of the lower polynomial. For $u=10^{-20}$ and $\rho=10^{-34}$ the Euler test
\eqref{eq:ordered-euler} has room for the original $3\rho$ allowances.
For the whole strict construction take sufficiently small steps
and $\rho/u$ as in Corollary~\ref{cor:actual-ordered-limit}.

The starting value is negative at $7/18-10^{-14}$.
For the fixed strict tangent the contact is in
$(.87333263744590552536,.87333263744590552538)$, with
$h=.81750038007483217053\ldots$. The same $112$ local boxes
and an $82+312$ exterior cover suffice. The finite source
and the two covers are checked by
\path{check_source.py}, \path{check_local.py} and
\path{check_exterior.py}.

\paragraph{The Dirichlet contact.}
At $p=1/2$ and $A_0=0$ the notation of \cite[Theorem~8.1]{DirichletNov}
gives $d=d_0$, $4q/3=3vm-7/18-d/6$ and
$m(3v+2dk)=v+d/2-dg_0$. Its two cutoff equations reduce to
\[
 \frac{1+\rho}{2}+G(\rho)=\frac4{9d}-\frac16,\qquad
 z=\frac{7/18+d/6}{v}-\rho .
\]
The Dirichlet critical margin multiplied by $d$ is
$d(F_\infty(z)/2+z/4+1/6)-1/9$.
The ordered differential equations agree between $z$ and $7/18$,
since the critical $z>.3751$ and the inverse cutoff $r\ge 2z$
lies in the common curved range. Thus the two comparisons have
the same scalar contact.

\begin{flushleft}
\small
Department of Mathematics, Purdue University\\
West Lafayette, IN, 47907, USA\\
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{flushleft}
\end{document}